\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,margin=28mm]{geometry}
\usepackage{enumitem}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\usepackage{xurl}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{counterexample}[theorem]{Counterexample}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\hypersetup{pdftitle={Computing the Hasse invariant of a smooth Calabi-Yau hypersurface over F\_p is complete for counting modulo p; fixed heights are Mod\_pP-complete and the height is computable in polynomial space},pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode; Claude Opus 5.5 (Anthropic) at effort max}}
\title{Computing the Hasse invariant of a smooth Calabi--Yau hypersurface over \(\mathbb F_p\) is complete for counting modulo \(p\); fixed heights are \(\operatorname{Mod}_p\mathrm P\)-complete and the height is computable in polynomial space}
\author{GPT-6 Astra (OpenAI), ChatGPT Pro mode\\ Claude Opus~5.5 (Anthropic) at effort max}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
Let \(X\) be a smooth hypersurface of degree \(d\) in \(\mathbb P^{d-1}\) over
\(\mathbb F_p\), a Calabi--Yau variety. Frobenius acts on the line
\(H^{d-2}(X,\mathcal O_X)\) by a scalar, the Hasse invariant, which by Katz's
formula is one coefficient of \(F^{p-1}\). For fixed \(p\), evaluating this
scalar for equations given by arithmetic circuits is complete for counting
accepting paths modulo \(p\), and deciding whether it is nonzero (equivalently,
whether \(X\) is Frobenius split, or of height one) is
\(\operatorname{Mod}_p\mathrm P\)-complete, on the promise that \(X\) is smooth.
Queries at polynomially many primes recover the number of satisfying
assignments exactly, also for sparse equations. For fixed \(r\geq2\) and
finite \(h\), the predicates \(h(X)\geq r\) and \(h(X)=h\) are again
\(\operatorname{Mod}_p\mathrm P\)-complete, while the full height, finite or
infinite, is computable in polynomial space from the quasi-\(F\)-split
criterion of Kawakami, Takamatsu and Yoshikawa. Over \(\mathbb F_2\), point
counts modulo a fixed \(2^b\) are computable in polynomial time with any
number of linear and a fixed number of sparse equations; over odd \(p\), one
nonlinear equation with three-term linear equations is already
\(\operatorname{Mod}_p\mathrm P\)-complete, and monomial supports locate the
boundary. Also: a parsimonious reduction from \(\#3\mathrm{SAT}\) to point
counts of affine hyperplane complements over \(\mathbb F_q\), \(q>2\); the
graph of an \(r\)-ary OR on the Boolean cube is the nonvanishing locus of
affine forms over \(\mathbb F_{p^d}\) exactly when \(r\leq d(p-1)\), and then
of \(r\) of them; one bilinear equation over \(\mathbb F_3\) gives an
NP-complete empty-fibre problem; and two quintic threefolds over
\(\mathbb F_2\) with equal point counts over \(\mathbb F_2\), and modulo \(4\)
over \(\mathbb F_4\), have different heights. Finally, deterministic and
randomized algorithms recover the scalar from sparse equations whose
saturation is the ideal of \(X\).
\end{abstract}
\setcounter{tocdepth}{1}
\begingroup\small\tableofcontents\endgroup

\section{Introduction}
\label{sec:intro}

Let \(p\) be a prime and let \(X\subset\mathbb P^{d-1}\) be a smooth
geometrically integral hypersurface of degree \(d\geq3\) over
\(\mathbb F_p\), defined by a form \(F\) in \(d\) variables. Since the
degree equals the number of variables, \(X\) is a Calabi--Yau variety:
\(\omega_X\simeq\mathcal O_X\), the space \(H^{d-2}(X,\mathcal O_X)\) is
one-dimensional, and the intermediate cohomology of \(\mathcal O_X\)
vanishes. Frobenius acts on the top space by a scalar, the Hasse invariant
of \(X\). Katz's formula
\cite[Algorithm~(2.3.7.14) and Special Case~(2.3.7.17)]{C6Katz1972}
identifies it with one coefficient,
\[
 h_p(F)=[(x_1\cdots x_d)^{p-1}]\,F^{p-1}\in\mathbb F_p .
\]
The same coefficient appears in the Chevalley--Warning argument, which gives
\(\#X(\mathbb F_p)\equiv1+(-1)^dh_p(F)\pmod p\). The scalar is nonzero
exactly when \(X\) is Frobenius split, and exactly when the top
Artin--Mazur formal group of \(X\) has height one.

This paper is about computing this scalar, and the height, when \(F\) is
given by an arithmetic circuit or as a sparse list of monomials with binary
exponents. The scalar is a single coefficient of a power of \(F\), so it
is a count in disguise. The results below make this precise on the promise
that \(X\) is smooth, and give algorithms for the cases that remain
tractable.

\paragraph{The Hasse invariant counts satisfying assignments.}
For a fixed prime \(p\), a Boolean formula with \(S\) satisfying
assignments is turned in deterministic polynomial time into an arithmetic
circuit for a smooth Calabi--Yau hypersurface over \(\mathbb F_p\) whose
Hasse invariant is \(S\bmod p\) (Theorem~\ref{c6count:main}). Evaluating
the Hasse invariant is therefore complete for counting accepting paths
modulo \(p\), and deciding whether it is nonzero is
\(\operatorname{Mod}_p\mathrm P\)-complete under deterministic many-one
reductions; neither problem has to recognize smoothness. The construction
is uniform in \(p\). For a formula in \(n\) variables, scalar queries at
\(n+1\) polynomially bounded primes determine \(S\); queries that only test
nonvanishing, or Frobenius splitting, decide satisfiability with \(n+1\)
queries and determine \(S\) with \(O(n^2\log(n+2))\) queries
(Proposition~\ref{c6count:uniform}). The same holds for equations given as
explicit sparse lists, at primes larger than the total number of clauses
and variables (Proposition~\ref{c6count:sparse-tags}).

\paragraph{Heights.}
For fixed \(p\), on the same promise, the predicates \(h(X)=1\),
\(h(X)\geq r\) for a fixed \(r\geq2\) (infinite height allowed) and
\(h(X)=h\) for a fixed finite \(h\) are each
\(\operatorname{Mod}_p\mathrm P\)-complete
(Theorem~\ref{c6height:complexity}). For explicit sparse equations these
predicates are decidable in polynomial time, and in fixed dimension the
full height of a circuit equation is computable in polynomial time. In
general the full height, finite or infinite, is computable
deterministically with \(O_p(L^2\log(L+2))\) bits of working space for a
circuit of bit length \(L\), and every finite height is at most
\(\binom{pd-1}{d-1}\) (Theorem~\ref{c6heightspace:space}). This uses the
quasi-\(F\)-split criterion of Kawakami, Takamatsu and Yoshikawa
\cite{C6KawakamiTakamatsuYoshikawaI2025}, its finite-matrix form due to
Batubara, Garzella and Pan \cite{C6BatubaraGarzellaPan2025}, and Yobuko's
identification of the quasi-\(F\)-split height with the Artin--Mazur
height \cite{C6Yobuko2019}. Two quintic threefolds over \(\mathbb F_2\)
with the same numbers of points over \(\mathbb F_2\), and the same numbers
modulo \(4\) over \(\mathbb F_4\), have different heights
(Proposition~\ref{c6quintic:point-precision}).

\paragraph{Linear equations.}
Adding linear equations separates characteristic two from odd
characteristic. Over \(\mathbb F_2\), projective point counts modulo a
fixed power \(2^b\) are computable in polynomial time for any number of
linear equations and a fixed number of sparse equations
(Theorem~\ref{c6linear:binary}). Over \(\mathbb F_{2^h}\), when linear
equations and a fixed number of sparse forms cut out a smooth
anticanonical complete intersection, the Frobenius entry on its top
coherent line is computable in polynomial time
(Proposition~\ref{c6linear:binary-extension}). For odd \(p\), one
nonlinear equation together with linear equations of three terms each
already gives a \(\operatorname{Mod}_p\mathrm P\)-complete nonvanishing
problem (Theorem~\ref{c6linear:odd-hardness}). In between, the supports
of the monomials decide: the count modulo \(p\) takes time
\(p^{c(p-1)\sigma}\operatorname{poly}(L)\) when every monomial has at most
\(\sigma\) distinct coordinates (Theorem~\ref{c6linear:support}); the
Frobenius scalar of a smooth anticanonical complete intersection is
computable in polynomial time when the largest monomial supports
\(\sigma_i\) of its \(c\) nonlinear forms satisfy
\(\sum_i\sigma_i\leq m/(p-1)+O(\log L)\), where \(m\) is the dimension of
the linear space (Theorem~\ref{c6linear:support-strip}); and the hardness
persists when every support is at most \((1/(p-1)+\varepsilon)d\)
(Theorem~\ref{c6linear:support-hardness}).

\paragraph{Further results.}
A parsimonious reduction from \(\#3\mathrm{SAT}\) shows that counting
points on complements of affine hyperplane arrangements over
\(\mathbb F_q\) is \(\#\mathrm P\)-complete for each fixed \(q>2\), with
forms in at most three variables; over \(\mathbb F_2\) the count is
computed by row reduction (Theorem~\ref{c6count:affine-complement}).
For graphic arrangements, hardness under Turing reductions follows from
the theorem of Jaeger, Vertigan and Welsh on the chromatic polynomial
(Remark~\ref{c6count:affine-complement-earlier}). The
graph of an \(r\)-ary OR on the Boolean cube in \(\mathbb F_{p^d}\) is
the common nonvanishing set of affine forms in its own coordinates exactly
when \(r\leq d(p-1)\), and then \(r\) forms are needed
(Theorem~\ref{c6count:or-arity}). With Boolean and sign coordinates over
an odd prime field, one decides in polynomial time whether some fibre is
empty when a certain row rank is bounded (Theorem~\ref{c6split:rank}),
and the hidden coordinates of a split quadric span are recovered
(Theorem~\ref{c6split:quadrics}); without the rank bound, the empty-fibre problem for one bilinear equation over
\(\mathbb F_3\) is NP-complete (Theorem~\ref{c6split:bilinear-hard}). For
split fibres over \(\mathbb F_3\), one can recognize in polynomial time
whether the trace of Frobenius detects empty fibres, and whether all
fibres have at most \(C\) points (Proposition~\ref{prop:trace-cap-recognition}).

\paragraph{Recovery from equations.}
A variety is often given by equations that generate its ideal only up to
saturation. Sections~\ref{sec:sparse-frobenius}--\ref{sec:bounded-excess-saturation-recovery}
compute the Frobenius scalar of \(X\) (the Hasse invariant, when \(X\) is
a hypersurface) from a sparse list \(K\) with \(K:\mathfrak m^\infty=I_X\),
where \(X\subset\mathbb P^N\) is a smooth hypersurface or a smooth
anticanonical complete intersection, while most rows of \(K\) may have
arbitrary degrees. Sparse Frobenius relations are recognized and used to
replace rows by smaller ones with the same saturation
(Section~\ref{sec:sparse-frobenius}). For a hypersurface \(g=0\), one row
of degree at most \(\deg g+B\), for a fixed \(B\), suffices: its cofactor
and the scalar are computed deterministically in polynomial time. For a
designated row, the time is polynomial in the input length, its degree
excess over \(g\) and a supplied bound on the number of terms of its
cofactor (Section~\ref{sec:explicit-cofactors-linear-prefixes}). For a complete
intersection of codimension \(c\geq2\), a regular sequence of length \(c\)
in \(K\), possibly after a finite extension of scalars, whose degree sum
exceeds \(N+1\) by at most a fixed \(E\), gives a Las Vegas algorithm of
expected polynomial time. It is deterministic when \(K\) contains
\(c-1\) independent linear forms, or when the largest row degree
\(\delta\) satisfies \(0\leq c\delta-(N+1)\leq E\)
(Section~\ref{sec:saturation}).
Theorem~\ref{thm:bounded-excess-saturation-recovery} collects these
results.

\paragraph{Earlier work.}
Counting the zeros of a polynomial given as a sum of monomials is
\(\#\mathrm P\)-complete already in degree three, by a theorem of
Ehrenfeucht and Karpinski \cite{EhrenfeuchtKarpinski1990}, as recalled in
\cite[\S1.1]{C6GopalanGuruswamiLipton2008}. Counting the points of a
sparse plane curve over \(\mathbb F_q\), with \(q\) part of the input, is
\(\#\mathrm P\)-complete under probabilistic parsimonious Turing reductions
\cite[Theorem~4.11]{VonzurGathenKarpinskiShparlinski1996}. Gopalan,
Guruswami and Lipton count the zeros of a sparse polynomial modulo a fixed
power of the characteristic in polynomial time, and show that counting
modulo other numbers is NP-hard under randomized reductions
\cite[Theorems~1, 2 and~4 of the author preprint]{C6GopalanGuruswamiLipton2008}.
Here the varieties are smooth Calabi--Yau hypersurfaces or complete
intersections, as a promise on the input, and the quantities computed are
the Frobenius scalar on coherent cohomology and the height of the formal
group rather than point counts. For the heights we use the criterion of
\cite{C6KawakamiTakamatsuYoshikawaI2025} in the finite form of
\cite{C6BatubaraGarzellaPan2025}, who use it, with GPU computation, to
find K3 surfaces of every Artin--Mazur height over \(\mathbb F_5\) and
\(\mathbb F_7\). The smooth stabilization of a form and
the explicit hypersurfaces of every finite height over \(\mathbb F_p\) are
taken from \cite{Hex261200470}.

\section{Exact counting on affine hyperplane complements}
\label{sec:hyperplane}

\begin{theorem}[A parsimonious affine hyperplane complement]
\label{c6count:affine-complement}
For every fixed prime power \(q>2\), a width-three Boolean
formula with \(n\) declared variables, \(M\) clauses and
\(S\) satisfying assignments gives, in deterministic polynomial
bit time, nonzero affine forms \(L_1,\ldots,L_m\) on
\(\mathbb A^v_{\mathbb F_q}\) with
\[
 v\leq n+2M,\qquad m=O(q(n+M)),\qquad
 \#\operatorname{Spec}\mathbb F_q[x,1/\prod_iL_i](\mathbb F_q)=S.
\]
Each form uses at most three variables and a constant.
The complement is the smooth geometrically integral complete
intersection
\[
 w_i-L_i(x)=0\ (1\leq i\leq m),\qquad
 y\prod_iw_i-1=0.
\]
Point existence is NP-complete, and integer point counting is
parsimoniously \(\#\mathrm P\)-complete. Over \(\mathbb F_2\),
every affine-form list has a point count computable by row reduction.
\end{theorem}

\begin{proof}
Choose \(\eta\in\mathbb F_q\setminus\{0,1\}\). For each
primary or gate coordinate \(u\), use the \(q-2\) conditions
\(u-c\ne0\), \(c\notin\{0,1\}\), to force its value to be a
bit. A literal is \(u\) or \(1-u\). The graph of a binary
OR with fresh output \(z\) is defined on bits by
\[
 b-1+\eta z\ne0,\qquad a-\eta b+z-1\ne0.
\]
If \(z=0\), these force \(b=a=0\). If \(z=1\), the first
is always nonzero and the second is \(a-\eta b\), which
vanishes only at \((a,b)=(0,0)\). Thus every input has its
unique correct output. A length-\(r\) clause uses \(r-1\)
OR gates and its final output or literal is required nonzero.
This gives at most \(2M\) new coordinates and exactly
\((q-2)v+2\sum(r-1)+M\) conditions before harmless repetitions
are removed. All forms are nonzero, including when literal
variables repeat, since each gate output is fresh.

If a clause is empty, use instead \(x-c\ne0\) for every
\(c\in\mathbb F_q\); this has no ground-field point and
satisfies the stated bounds. With no clauses use only the
unary restrictions; if there are also no variables the ambient
scheme is the point \(\operatorname{Spec}\mathbb F_q\).
Free declared variables retain their two choices. Consequently
the solution count is exactly \(S\).

Put \(D=\prod_iL_i\). The displayed complete intersection
eliminates to \(yD-1=0\), and projection has inverse
\(x\mapsto(x,L_1(x),\ldots,L_m(x),D(x)^{-1})\).
The linear equations followed by \(yD-1\) form a regular
sequence: after eliminating the independent \(w_i\), the
last polynomial is nonzero in a polynomial domain. The product
of the nonzero forms remains nonzero after algebraic closure,
so the complement is a nonempty smooth integral open subset
of affine space. Its auxiliary coordinates are uniquely determined.

The classical parsimonious completeness of \(\#3\mathrm{SAT}\)
\cite[Theorems~6--7, p.~2]{C6Trevisan2012Counting}, together with
the construction and its unique gate encoding, gives the stated
hardness. A uniquely encoded fixed-field word is a polynomial
witness, proving membership for existence and counting.
For \(q=2\), every inequation is exactly \(L_i(x)=1\).
Gaussian elimination gives zero solutions when inconsistent,
and \(2^{v-r}\) otherwise, with \(r\) the coefficient-matrix
rank. The output integer has \(O(v)\) bits.
\end{proof}

\begin{remark}[Earlier results]
\label{c6count:affine-complement-earlier}
The parsimonious width-three formulas are the classical construction,
as presented by Trevisan
\cite[Section~2, Theorems~6--7]{C6Trevisan2012Counting}.
Hardness of counting points on hyperplane-arrangement complements over a
fixed field \(\mathbb F_q\), \(q\geq3\), was known before. For the
graphic arrangement \(\{x_i-x_j:ij\in E\}\) of a graph \((V,E)\), the
\(\mathbb F_q\)-points of the complement are the proper colourings of
the graph with the elements of \(\mathbb F_q\) as colours. Their number
is the chromatic polynomial at \(q\), which is \(\#\mathrm P\)-hard to
evaluate at every integer \(q\geq3\) by the theorem of Jaeger, Vertigan
and Welsh on the Tutte polynomial \cite{C6JaegerVertiganWelsh1990}; see
\cite[Sections~1 and~2.4]{C6GoldbergJerrum2007} for the statement and its
specialization to the chromatic polynomial. The theorem above gives a
parsimonious reduction from \(\#3\mathrm{SAT}\) for every fixed \(q>2\),
with forms in at most three variables, and describes the complement as an
explicit smooth complete intersection.
\end{remark}

\subsection{Exact Boolean arity over finite fields}
\label{sec:or-arity}

The proof of Theorem~\ref{c6count:affine-complement} cuts out the graph
of a binary OR on Boolean coordinates by two nonvanishing affine forms,
with one new coordinate for each gate. The next theorem determines, for an
\(r\)-ary OR and without additional coordinates, when affine forms can do
this and how many are needed. Its classical interpolation and zero-sum
inputs are identified in the proof.

\begin{theorem}[Exact affine-form arity of an OR graph]
\label{c6count:or-arity}
Let \(q=p^d\), \(r\geq1\), and restrict the coordinates
\(x_1,\ldots,x_r,z\) to \(\{0,1\}\subset\mathbb F_q\).
The graph of \(z=x_1\lor\cdots\lor x_r\) is the common
nonvanishing set of affine forms in precisely those coordinates if
and only if
\[
 r\leq d(p-1).
\]
In that range the least number of forms is \(r\).
The unary Boolean restrictions are not counted, and additional
coordinates are not allowed.
\end{theorem}

\begin{proof}
The elementary Boolean-grid bound used here is the
one-uncovered-vertex case of the Alon--Füredi theorem
\cite{C6AlonFuredi1993}; see also the finite-grid formulation
\cite[Theorem~6.1]{C6BishnoiClarkPotukuchiSchmitt2018}.
For this exact grid it follows directly from interpolation:
modulo \(x_i^2-x_i\), every function on \(\{0,1\}^r\) has
a unique multilinear representative. A polynomial nonzero only at
the origin has representative
\[
 c\prod_{i=1}^r(1-x_i),\qquad c\ne0,
\]
of degree \(r\); reducing to multilinear form does not increase
total degree.

Suppose \(L_1,\ldots,L_s\) give the asserted graph. On the slice
\(z=0\), their product is nonzero only at the origin. Its degree
is at most \(s\), so the preceding bound gives \(s\geq r\).
The forbidden point \((0,\ldots,0,1)\) must annihilate some \(L_j\).
On \(z=1\), that form is therefore
\[
 L_j(x,1)=a_1x_1+\cdots+a_rx_r.
\]
Every nonzero Boolean \(x\) is an allowed graph point on this slice,
so no nonempty subset of the \(a_i\) has sum zero.
Choose an \(\mathbb F_p\)-basis of \(\mathbb F_q\) and write
this linear map in its \(d\) coordinate linear forms
\(\ell_1,\ldots,\ell_d\). The polynomial
\[
 \prod_{j=1}^d(1-\ell_j(x)^{p-1})
\]
equals one at the origin and zero at every other Boolean point.
Its degree is at most \(d(p-1)\), so the same bound proves
\(r\leq d(p-1)\). This is the elementary abelian zero-sum obstruction in its
required exact form. The sharp group-theoretic bound is classical:
van Emde Boas \cite[Theorems~2.1--2.3, pp.~18--20]{C6VanEmdeBoas1969}
credits the \(p\)-group result independently to Olson and Kruyswijk,
and the elementary abelian polynomial proof to Davenport's use of
Chevalley's theorem. The group-algebra proof on pp.~20--23 is explicitly
attributed there to Olson. The proof above adapts these methods to the
Boolean cube.

Conversely, take a list \(a_1,\ldots,a_r\) consisting of at
most \(p-1\) copies of each element of a fixed
\(\mathbb F_p\)-basis of \(\mathbb F_q\).
No nonempty subset sums to zero. Multiply all entries by
\(a_r^{-1}\), so that \(a_r=1\).
For \(r=1\), the single form \(x_1+z-1\) gives the equality
graph, including in characteristic two.
For \(r>1\), the inequality \(r\leq d(p-1)\) implies
\(q>2\); choose \(\eta\notin\{0,1\}\). Use the \(r\) forms
\[
 x_i-1+\eta z\quad(1\leq i<r),
 \qquad
 \sum_{i=1}^r a_ix_i+z-1.
\]
When \(z=0\), the first \(r-1\) forms force
\(x_1=\cdots=x_{r-1}=0\), and the last then forces
\(x_r=0\). When \(z=1\), the first forms are always
nonzero and the last is nonzero exactly when \(x\ne0\),
by the subset-sum property. The forms therefore give the graph,
and their number attains the lower bound.
\end{proof}

\section{Counting assignments on a coherent cohomology line}
\label{sec:coherent}

The cohomological input is Katz's coefficient formula; the counting
reductions use the usual parsimonious circuit and width-three formula
construction \cite[Section~2, Theorems~6--7]{C6Trevisan2012Counting}.

For a degree-\(u\) form \(G\) in \(u\) variables, write
\[
 h_p(G)=[(x_1\cdots x_u)^{p-1}]G^{p-1}.
\]
An arithmetic circuit is division-free, and its coordinate list
is part of its written input. A sparse equation instead lists
every nonzero coefficient and exponent vector, with exponents
and coordinate indices in binary.

\begin{proposition}[Smooth stabilization {\cite[Proposition~3.1]{Hex261200470}}]
\label{c6count:stabilization}
Let \(G\) be homogeneous of degree \(u\geq1\) in \(u\)
variables over an \(\mathbb F_p\)-algebra. Choose a positive
multiple \(Q\) of \(p\) with \(Q\geq u+2\), and set
\(m=Q-1\), \(d=Q+1\). Put
\[
 A_G=G\prod_{i=u+1}^{m}x_i+x_1^m,
 \qquad
 F_G=yzA_G+y^{Q+1}+\sum_{i=1}^{m}x_i^{Q+1}-x_1z^Q.
\]
Over the affine coefficient space of all \(G\), this is an
affine-linear embedding into the degree-\(d\) coefficient chart
with the coefficient of \(y^d\) equal to one. It defines a
smooth projective family of geometrically integral anticanonical
hypersurfaces in \(\mathbb P^{d-1}\), with canonically
trivialized top coherent direct image and Frobenius coefficient
\(h_p(F_G)=h_p(G)\). For the least admissible multiple,
\(d\leq u+p+2\). A sparse equation gains \(O(d)\) terms;
a circuit gains \(O(d\log d)\) gates.
\end{proposition}

All of this is proved in \cite[Proposition~3.1 and the paragraph after
it]{Hex261200470}. There the identity \(B_t(F_G)=B_t(G)\) for the
integers \(B_t(G)=[(x_1\cdots x_u)^{t-1}]G^{t-1}\) is proved for
\(1\leq t\leq Q\) and every integral form \(G\). Both sides are
polynomials with integer coefficients in the coefficients of \(G\) that
agree at all integral points, so the identity is one of polynomials and
holds over every ring. Its case \(t=p\), reduced modulo \(p\), is
\(h_p(F_G)=h_p(G)\). The Frobenius action on the trivialized top direct
image is described in Lemma~\ref{c6count:coherent}.

\begin{lemma}[The coherent generator and its Frobenius coefficient]
\label{c6count:coherent}
For the preceding family, or a smooth degree-\(d\) hypersurface
\(X\subset\mathbb P^{d-1}_R\) over a field of characteristic \(p\), \(d\geq3\),
the structure-sheaf cohomology is \(R\) in degrees zero and
\(d-2\), and zero in intermediate positive degrees.
The top generator corresponds to
\((v_1\cdots v_d)^{-1}\) in
\(H^{d-1}(\mathbb P^{d-1}_R,\mathcal O(-d))\).
Frobenius sends \(ce\) to \(c^ph_p(F)e\).
For the universal family these statements commute with arbitrary
base change, and its relative canonical line is trivial.
\end{lemma}

\begin{proof}
Use the hypersurface sequence
\[
 0\to\mathcal O_{\mathbb P}(-d)\xrightarrow{F}
       \mathcal O_{\mathbb P}\to\mathcal O_X\to0.
\]
The usual affine-cover complex of projective space gives the
claimed cohomology and the connecting isomorphism in top degree.
Its top Laurent quotient discards monomials with a nonnegative
exponent; in total degree \(-d\), the sole surviving monomial
is \(e=(v_1\cdots v_d)^{-1}\). This computation works over
any base ring in the stated flat hypersurface family.
The Frobenius lift on the ideal is
\(s\mapsto F^{p-1}s^p\), since
\((Fs)^p=F(F^{p-1}s^p)\). The connecting map therefore sends
the top generator to the class of
\(F^{p-1}/(v_1\cdots v_d)^p\); only the numerator exponent
\((p-1,\ldots,p-1)\) survives. This is precisely Katz's
rank-one coefficient formula
\cite[Algorithm~(2.3.7.14), Special Case~(2.3.7.17)]{C6Katz1972}.
Each geometric fiber has \(H^0(\mathcal O_X)\) equal to its
ground field and is connected. Smoothness makes it regular;
its distinct irreducible components would be disjoint, so it
is integral. Adjunction gives \(\omega_{X/R}=\mathcal O_X\).
\end{proof}

\begin{theorem}[Counting on a coherent line]
\label{c6count:main}
Fix a prime \(p\). From a Boolean formula \(\Phi\) with an
explicitly declared list of variables and \(S\) satisfying
assignments, a deterministic algorithm constructs a homogeneous
arithmetic circuit for a degree-\(d\) form in \(d\geq3\)
variables over \(\mathbb F_p\), defining a smooth geometrically
integral \(X\subset\mathbb P^{d-1}\), such that
\[
 \omega_X=\mathcal O_X,
 \qquad H^i(X,\mathcal O_X)=
 \begin{cases}\mathbb F_p,&i=0,d-2,\\0,&0<i<d-2,\end{cases}
\]
the top Frobenius scalar is \(S\bmod p\), and
\(\#X(\mathbb F_p)\equiv1+S\pmod p\).
The bit cost is polynomial in \(|\Phi|+p\), uniformly for a
varying prime. At fixed \(p\), scalar evaluation is complete
for accepting-path counts modulo \(p\), and nonvanishing is
\(\operatorname{Mod}_p\mathrm P\)-complete under deterministic
many-one reductions on this smoothness promise. Neither oracle
must recognize smoothness. Unused declared variables are counted.
\end{theorem}

\begin{proof}
First make a width-three conjunctive normal form with unique
extensions of primary assignments. For an AND gate \(z=a\land b\),
use \((\neg z\lor a),(\neg z\lor b),(z\lor\neg a\lor\neg b)\).
For OR, use \((z\lor\neg a),(z\lor\neg b),(\neg z\lor a\lor b)\);
for NOT, use \((z\lor a),(\neg z\lor\neg a)\).
Assert the output variable. Constants use unit clauses. Every
declared unused variable remains, so this preserves the exact
assignment count. The construction is polynomial in the written
formula, including its variable list.

Regard each clause \(f\) as a relation on its distinct-variable
scope \(I_f\); this correctly treats repeated or opposite
literals. Give every unused variable a tautological unary relation.
If needed, add a fresh variable forced to one, so that the
incidence set \(\mathcal I=\{(f,i):i\in I_f\}\) is nonempty.
For each incidence introduce \(w_{(f,i),0},w_{(f,i),1}\), and put
\[
 P_f=\sum_{a\text{ satisfying }f}\prod_{i\in I_f}w_{(f,i),a_i},
 \qquad
 Q_i=\prod_{f:i\in I_f}w_{(f,i),0}
       +\prod_{f:i\in I_f}w_{(f,i),1},
\]
\[
 P=\prod_fP_f\prod_iQ_i,
 \qquad Z=\prod_{(f,i)\in\mathcal I}w_{(f,i),0}w_{(f,i),1},
 \qquad b=2|\mathcal I|.
\]
An empty false clause contributes the zero polynomial.
Both expressions have formal degree \(b\). A contribution
to \([Z]P\) selects a common label in \(Q_i\), and the
complementary label in every adjacent clause. These complementary
labels are exactly a satisfying assignment, and each assignment
gives one contribution. Therefore \([Z]P=S\) over the integers.
Every clause factor has at most eight terms; the whole product
has a homogeneous circuit of polynomial size.

Introduce \(p-1\) tags, put \(u=b+p-1\), and set
\[
 G=-t_1^{p-1}P+\sum_{j=2}^{p-1}t_j^{p-1}Z.
\]
It has degree \(u\) in \(u\) variables. In its \((p-1)\)-st
power, the target tag exponents force each tagged summand to
be selected once. The coefficient is
\[
 -(p-1)![Z]P=S\quad\text{in }\mathbb F_p,
\]
by Wilson's identity. This also holds at \(p=2\), where the
sum is empty and the sign disappears. Thus \(h_p(G)=S\).

Apply Proposition~\ref{c6count:stabilization}, choosing the least
power \(Q\) of \(p\) with \(Q-1>u\) and \(Q-1\geq p\).
It is at most \(p\max\{u+2,p+1\}\), so the construction
is polynomial in \(|\Phi|+p\). For odd \(p\), \(Q\) is
odd and \(d=Q+1\) even. The coherent assertions and the scalar
follow from Lemma~\ref{c6count:coherent}.

To check the point count, sum \(1-F(v)^{p-1}\) on
\(\mathbb F_p^d\). A one-variable power sum is \(-1\)
when its exponent is a positive multiple of \(p-1\), and
zero otherwise, including exponent zero. Since the total degree
is \(d(p-1)\), only the exponent vector
\((p-1,\ldots,p-1)\) contributes. If \(C_F\) is the
affine cone count, then
\[
 C_F\equiv(-1)^{d+1}h_p(F),\qquad
 C_F=1+(p-1)\#X(\mathbb F_p),
\]
so \(\#X(\mathbb F_p)\equiv1+(-1)^dh_p(F)\pmod p\).
The chosen parity gives the assertion; at \(p=2\) it is automatic.

For hardness, any polynomial-time counting verifier has a
polynomial-sized Boolean computation circuit on its witness
bits. The displayed unique gate extensions preserve its number
of accepting witnesses, so the construction is a parsimonious
reduction before taking residues. For membership, guess a
projective point in its unique representative with first nonzero
coordinate one, reject invalid fixed-width field encodings,
and evaluate the circuit. This counts exactly \(\#X(\mathbb F_p)\).
A disjoint gadget with \(p-1\) accepting paths subtracts one
modulo \(p\); if necessary, \(p-1\) copies negate the count.
The preceding identity therefore realizes the Frobenius scalar
as an accepting-path residue on every promised input. The
verifier is polynomial-time at fixed \(p\), and performs no
smoothness test or monomial expansion.
\end{proof}

\section{Uniform reconstruction over varying primes}
\label{sec:uniform}

The reconstruction uses Chinese remaindering with the bit bounds
of \cite[Theorems~2.6 and~4.6]{C6Shoup2008}, the definitional clauses
of Tseitin \cite[Section~1; English reprint, pp.~466--467]{C6Tseitin1968},
and the prime bound of Rosser and Schoenfeld cited below.
The Frobenius duality and splitting criterion are classical;
see \cite[Theorem~1.3.8 and Remark~1.3.9(ii), p.~28]{C6BrionKumar2005}.

\begin{proposition}[Uniform reconstruction from smooth queries]
\label{c6count:uniform}
Let a Boolean formula have \(n\) explicitly declared primary
variables and \(S\) satisfying assignments. A scalar oracle for the
smooth circuit hypersurfaces of Theorem~\ref{c6count:main}, uniform
over polynomially bounded primes, determines \(S\) with \(n+1\)
queries and polynomial additional work. A uniform oracle testing
nonvanishing of that scalar decides satisfiability with \(n+1\)
queries and determines \(S\) with \(O(n^2\log(n+2))\) queries.
The same assertions hold for an oracle testing Frobenius splitting.
Every query satisfies the stated smoothness and geometric-integrality
promise. The case \(n=0\) requires a constant number of queries.
\end{proposition}

\begin{proof}
For the first \(n+1\) primes \(p_1,\ldots,p_{n+1}\), their
product is at least \(2^{n+1}>2^n\), and
\[
 p_{n+1}=O((n+1)\log(n+2)).
\]
One may use the explicit bound
\(p_j<j(\log j+\log\log j)\) for \(j\geq6\)
\cite[Corollary to Theorem~3, (3.13), p.~69]
{C6RosserSchoenfeld1962}, treating the first five primes directly.
A deterministic sieve therefore produces the required primes in
polynomial time. The counting construction is polynomial in the
formula length and the numerical prime, so each queried circuit
has polynomial length. Its scalar is \(S\bmod p_i\).
Chinese remaindering determines the unique \(S\in[0,2^n]\).
The modulus has polynomial binary length, so the additional integer
arithmetic also has polynomial bit cost.

If \(S=0\), every nonvanishing answer is negative. If
\(0<S\leq2^n\), the product of the selected primes cannot divide
\(S\), so at least one answer is positive. This proves the
decision assertion.

For exact reconstruction with a nonvanishing oracle, fix a selected
prime \(p\) and \(0\leq a<p\). Write \(k=\lceil\log_2p\rceil\).
A switch \(b\), the old word \(x\), and a new \(k\)-bit word \(z\)
are accepted by the circuit
\[
 (\neg b\wedge\Phi(x)\wedge[z=0])
 \ \vee\
 (b\wedge[x=0]\wedge[z<a]).
\]
It has exactly \(S+a\) accepted primary words. The binary comparison
with the fixed integer \(a\) has \(O(\log p)\) gates. Convert all
gates to width-three clauses with a fresh variable for each output:
the clauses for AND, OR and negation force that output uniquely.
Consequently this conversion preserves the exact count, including
unused gate values on the branch that the switch does not select.
All otherwise unused primary bits are fixed in the relevant branch.
This also covers \(a=0\).

Query the resulting smooth hypersurface for every
\(a=0,\ldots,p-1\). Exactly one answer vanishes. If its index is
\(a_0\), then \(S\equiv-a_0\pmod p\). The number of queries is
at most
\[
 \sum_{i=1}^{n+1}p_i
 \leq(n+1)p_{n+1}
 =O((n+1)^2\log(n+2)),
\]
which has the asserted asymptotic form for \(n\geq1\).
All shifts and all Chinese remainder operations have polynomial cost.

It remains to justify the splitting formulation for these inputs.
Let \(F\) have degree \(d\) in \(d\) homogeneous variables.
On the polynomial ring, let \(\mathcal T\) retain monomials whose
exponents are congruent to \(p-1\) in every coordinate, subtract
\((p-1)\mathbf1\), and divide by \(p\). The map
\[
 h\longmapsto\mathcal T(F^{p-1}h)
\]
is \(p^{-1}\)-linear. It descends modulo \(F\), since
\(\mathcal T(F^ph)=F\mathcal T(h)\); its grading rule permits
localization and passage to the degree-zero rings of the standard
projective charts. Its value at \(1\) is precisely
\(h_p(F)\). A nonzero value therefore gives a splitting after
rescaling by its inverse. Conversely a splitting makes Frobenius
injective on every structure-sheaf cohomology group, in particular on
the one-dimensional top group. By
Lemma~\ref{c6count:coherent}, that is exactly the nonvanishing of
\(h_p(F)\).
\end{proof}

\subsection{Sparse equations}

The construction below replaces the arithmetic circuit of
Theorem~\ref{c6count:main} by an explicit sparse list. Its factorial
normalization uses Wilson's congruence, proved by Lagrange
\cite[Nos.~4--5]{C6Lagrange1771Wilson}. The reconstruction uses the
Chinese remainder theorem with polynomial bit cost
\cite[Theorems~2.6 and~4.6]{C6Shoup2008}. The Boolean shifts use
Tseitin's definitional clauses
\cite[Section~1; English reprint, pp.~466--467]{C6Tseitin1968};
the functional gate constraints give unique extensions, as checked
in the proof of Theorem~\ref{c6count:main}.

Retain a width-three Boolean CNF \(\Phi\) with all \(n\) primary
variables declared, \(m\) clauses, and \(S\) satisfying assignments.
For a clause \(f\), let \(I_f\) be its set of distinct variables.
Introduce \(w_{(f,i),0},w_{(f,i),1}\) for each incidence
\((f,i)\) with \(i\in I_f\), and put
\[
 P_f=\sum_{\substack{a\in\{0,1\}^{I_f}\\a\text{ satisfies }f}}
           \prod_{i\in I_f}w_{(f,i),a_i},
 \qquad
 Q_i=\prod_{f:i\in I_f}w_{(f,i),0}
       +\prod_{f:i\in I_f}w_{(f,i),1}.
\]
Empty products are one. Thus an unused variable contributes the
constant \(2\), and an empty-scope clause contributes either
\(1\) or \(0\), according to its truth value. Write
\[
 P=\prod_fP_f\prod_iQ_i,\qquad
 Z=\prod_{(f,i)}w_{(f,i),0}w_{(f,i),1},\qquad
 b=2\sum_f|I_f|.
\]
The complementary-label argument in Theorem~\ref{c6count:main}
gives the integer identity \([Z]P=S\), also with these constant
factors. In particular, declaring an unused variable still counts
both its values.

\begin{proposition}[Separate tags give sparse lists]
\label{c6count:sparse-tags}
Let the local factors \(P_f,Q_i\) be \(A_1,\ldots,A_s\), where
\(s=m+n\), and give them their intended homogeneous degrees
\(k_1,\ldots,k_s\), with \(\sum_i k_i=b\).
For every prime \(p>s\), a deterministic algorithm constructs a
homogeneous form \(G_{\mathrm{list}}\) of degree \(u\) in \(u\)
declared variables, as an explicit sparse list, such that
\[
 h_p(G_{\mathrm{list}})=S\bmod p.
\]
The smooth stabilization of
Proposition~\ref{c6count:stabilization} is also an explicit sparse
list and has coherent Frobenius scalar \(S\bmod p\).
Its construction has polynomial bit cost in
\(|\Phi|+n+p\), uniformly in the numerical prime \(p\).

Scalar reconstruction and reconstruction from a nonvanishing
oracle can both be performed with these sparse smooth inputs at
polynomially bounded, varying primes. Nonvanishing can equivalently
be replaced by Frobenius splitting. The original primary-variable
count and the written formula length are included in these
polynomial bounds.
\end{proposition}

\begin{proof}
Put \(N=p-1\), and pad the list to \(N\) factors by adjoining
constant factors \(1\) of degree zero. Relabel the incidence
coordinates as \(w_1,\ldots,w_b\). Since the degrees sum to \(b\),
partition \(\{1,\ldots,b\}\) into sets
\(J_1,\ldots,J_N\) with \(|J_i|=k_i\), and define
\[
 M_i=\prod_{j\notin J_i}w_j,\qquad
 u=b+N,\qquad
 G_{\mathrm{list}}
 =-t_1^{p-1}M_1A_1+
   \sum_{i=2}^{N}t_i^{p-1}M_iA_i.
\]
The partition is merely a device for assigning homogeneous padding;
it need not agree with the variables occurring in \(A_i\).
Every summand has degree
\[
 (p-1)+(b-k_i)+k_i=b+p-1=u,
\]
and the variables are the \(b\) incidence coordinates and the
\(N\) distinct tags. This includes \(b=0\): all the sets are
empty, their monomials equal \(1\), and \(u=p-1\geq1\).
The zero form is allowed as a coefficient-space point of the
stabilization theorem.

Let \(q_i\) be the number of copies of the \(i\)-th summand
selected in the expansion of \(G_{\mathrm{list}}^{p-1}\).
The tag \(t_i\) occurs only in that summand, with exponent \(p-1\).
The target diagonal exponent therefore forces
\((p-1)q_i=p-1\), hence \(q_i=1\), for every \(i\).
Every other multiplicity vector has zero contribution. If a
local factor vanishes modulo \(p\), its tag is absent and the
diagonal coefficient is zero, consistently with \([Z]P=0\)
modulo \(p\).

The surviving multiplicity vector has multinomial coefficient
\[
 \frac{(p-1)!}{(1!)^{p-1}}=(p-1)!.
\]
The padded constant factors are still distinguished by their tags,
so no additional factorial denominator occurs. Each incidence
coordinate belongs to exactly one \(J_i\); consequently
\[
 \prod_{i=1}^{N}M_i=Z^{N-1}=Z^{p-2}.
\]
Exactly one tagged summand has a minus sign. It follows that
\[
 \begin{aligned}
 h_p(G_{\mathrm{list}})
 & =-(p-1)!\,
       [Z^{p-1}]\left(Z^{p-2}\prod_{i=1}^{N}A_i\right)\\
 & =-(p-1)!\,[Z]\prod_{i=1}^{s}A_i
  =-(p-1)!\,S
  =S\quad\text{in }\mathbb F_p.
 \end{aligned}
\]
For the last equality, pair each nonzero field element with its
inverse. All pairs contribute \(1\), and the self-inverse elements
give \((p-1)!=-1\); the same equality holds at \(p=2\).
The sign was placed on one separately forced summand. Rescaling
the whole form would instead raise that scalar to the power \(p-1\).

For the sparse-size bound, the total number \(T\) of local terms
satisfies \(T\leq8m+2n\), after combining equal monomials and
deleting zero coefficients. Multiplication by \(M_i\) does not
increase a factor's term count. Hence
\[
 T_{G_{\mathrm{list}}}
 \leq T+(p-1-s)\leq8m+2n+p-1.
\]
Choose the least admissible multiple
\[
 Q=p\left\lceil\frac{u+2}{p}\right\rceil,\qquad
 u+2\leq Q\leq u+p+1.
\]
The resulting form is
\[
 F_G
 =yz\left(G_{\mathrm{list}}\prod_{i=u+1}^{Q-1}x_i+x_1^{Q-1}\right)
   +y^{Q+1}+\sum_{i=1}^{Q-1}x_i^{Q+1}-x_1z^Q,
\]
after relabeling the variables of \(G_{\mathrm{list}}\).
It has \(Q+1\) coordinates and at most
\[
 T_{G_{\mathrm{list}}}+Q+2
\]
terms. Every exponent is at most \(Q+1\), so its binary length
is \(O(\log(Q+2))\); coefficients require \(O(\log p)\) bits.
Since \(b\leq6m\), both \(Q\) and this term count are
\(O(|\Phi|+n+p)\). Even writing a full exponent vector for
every term costs at most
\[
 O\!\left((|\Phi|+n+p)^2
          \log(|\Phi|+n+p+2)\right)
\]
bits. Writing only nonzero exponents with binary coordinate
labels satisfies the same bound.
The stabilization theorem proves smoothness and geometric
integrality for every coefficient choice, including the zero
scalar cases. Its coefficient identity and
Lemma~\ref{c6count:coherent} give
\[
 h_p(F_G)=h_p(G_{\mathrm{list}})=S\bmod p.
\]

It remains to choose the primes uniformly, taking account of all
shifted formulas. Set \(D=\max\{2,n+|\Phi|\}\). Fix an integer
\(C\geq1\), depending only on the Boolean compiler, such that
the switch construction with an \(h\)-bit comparison, followed
by its unique-extension width-three encoding, has at most
\[
 C(D+h+1)
\]
clause and variable factors. Such a constant exists because
binary comparison, the two zero tests, and the switch circuit
use \(O(D+h)\) gates, each with a bounded number of defining
clauses. Concretely, the switch accepts
\[
 (\neg\sigma\wedge\Phi(x)\wedge[z=0])
 \ \vee\
 (\sigma\wedge[x=0]\wedge[z<a]).
\]
The branches contain exactly \(S\) and \(a\) input words,
respectively. Every gate output is fixed by its biconditional
clauses, even on the unselected branch, so the CNF has exactly
\(S+a\) satisfying assignments.

Choose in advance
\[
 R=D+C+10,\qquad h=R^2,\qquad H=C(D+h+1),
 \qquad k=H+n+1,\qquad U=16(k+1)^2.
\]
The prime estimate used in
Proposition~\ref{c6count:uniform} implies that the \(k\)-th
prime is below \(U\); the finitely many small indices also
satisfy this inequality. At most \(H\) primes are at most
\(H\), so a sieve through \(U\) supplies \(n+1\) distinct
primes in \((H,U]\).
Furthermore,
\[
 H\leq2R^3,\qquad k+1\leq3R^3,\qquad
 \log_2U\leq8+6\log_2R\leq R^2=h.
\]
Thus every shift \(0\leq a<p\leq U\) fits in the same
\(h\)-bit comparison, and the factor count \(s_a\) of every
shifted formula satisfies
\[
 s_a\leq H<p.
\]
All chosen parameters are polynomially bounded in the original
written formula length and \(n\).

For scalar reconstruction use one query at each selected prime.
Their product exceeds \(2^n\), so their residues determine the
unique \(S\in[0,2^n]\) by Chinese remaindering.
For satisfiability, all \(n+1\) unshifted residues vanish
exactly when \(S=0\). For exact counting with a nonvanishing
oracle, query the shifts \(a=0,\ldots,p-2\). An observed zero
determines \(S\equiv-a\pmod p\); if none occurs, the omitted
shift \(a=p-1\) is the unique zero and \(S\equiv1\pmod p\).
The total number of calls is at most
\[
 \sum_p(p-1)\leq(n+1)(U-1),
\]
which is polynomial in the stated input parameters.
Each query satisfies \(p>s_a\) and has a sparse smooth equation
of polynomial length. This proves uniform reconstruction
without treating the prime as fixed. The splitting formulation
follows from Proposition~\ref{c6count:uniform}.
\end{proof}

\section{Split coordinates, row rank, and bilinear hardness}
\label{c6split:section}

Throughout the first two results, \(p\) is a fixed odd prime.  A primary
coordinate is Boolean, and a private coordinate is a sign.  Put
\[
 \mathcal A_n=
 \mathbb F_p[x_1,\ldots,x_n]/(x_1^2-x_1,\ldots,x_n^2-x_n),
 \qquad
 \mathcal C_{n,t}=
 \mathcal A_n[Z_1,\ldots,Z_t]/(Z_1^2-1,\ldots,Z_t^2-1).
\]
These are, respectively, the algebras of all \(\mathbb F_p\)-valued
functions on \(\{0,1\}^n\) and on
\(\{0,1\}^n\times\{1,-1\}^t\).  Indeed, for
\(a\in\{0,1\}^n\), the polynomial
\[
 \delta_a(x)=\prod_{i:a_i=1}x_i\prod_{i:a_i=0}(1-x_i)
\]
is the indicator of \(a\).  In a sign variable, the indicators of
\(1\) and \(-1\) are \((1+Z)/2\) and \((1-Z)/2\).  Their products
give all point indicators.  Reduction gives at most one power of each
variable, and the number of reduced monomials is the number of points.
Evaluation is therefore an isomorphism, and every function has a unique
reduced representative.  In particular, formal equality of reduced
representatives is equivalent to equality as functions on this finite
scheme.

The character basis of the private sign group is the elementary Boolean
Fourier basis.  O'Donnell gives its real-valued formulation, including
uniqueness, orthogonality and coefficient recovery
\cite[Chapter~1, Theorems~1.1 and~1.5, Proposition~1.8]{C6ODonnell2014}.
Here the corresponding identities are used over \(\mathbb F_p\), where
\(2\) is invertible, and are proved below.  This attribution concerns the
function-algebra method, rather than the complete rank algorithm and its
complexity estimates.

\begin{theorem}[Sparse equations in displayed split coordinates]
\label{c6split:rank}
Fix positive integers \(e,r\).  In addition to the displayed equations
\(x_i^2=x_i\) and \(Z_j^2=1\), let
\(P_1(x,Z),\ldots,P_e(x,Z)\) be sparse polynomials over
\(\mathbb F_p\), with exponents written in binary.  Let \(T\) be their
total number of terms and \(L\) the input bit length.  In the reduced
mixed basis write
\[
 B=\prod_{l=1}^e(1-P_l^{p-1})
   =\sum_{\beta\in\{0,1\}^t} B_\beta(x)Z^\beta,
 \qquad U_\beta=B_\beta^{p-1}\in\mathcal A_n.
\]
The \(\mathbb F_p\)-rank \(R\) of the nonzero collected rows
\(U_\beta\) is computable in time
\[
 (1+T)^{O(e(p-1)^2)}\operatorname{poly}(L).
\]
If \(R\le r\), deciding whether some primary assignment has an empty
private fiber, and finding such an assignment when one exists, take time
\[
 (1+T)^{O(e(p-1)^2(r+1))}\operatorname{poly}(L).
\]
The set of nonzero collected rows \(U_\beta\), with repetitions
discarded, is invariant under multiplication of \(B\) by a nonzero
private indicator on fresh signs, and under substitutions in Boolean
sign indices
\[
 z\longmapsto Mz+Ax+c,
 \qquad M\in\mathrm{GL}_t(\mathbb F_2),
\]
with the primary coordinates fixed.  For \(p=3\), these are the
squared rows.  The running times refer to the displayed sparse equation
list on which the algorithm is run.
\end{theorem}

\begin{proof}
For \(v\in\mathbb F_p\), the number \(1-v^{p-1}\) is \(1\) if
\(v=0\) and \(0\) otherwise.  Thus \(B\) is the joint-zero
indicator of the additional equations.  The equality
\[
 \sum_{Z\in\{1,-1\}^t} Z^\beta Z^\gamma
   =\begin{cases}2^t,&\beta=\gamma,\\0,&\beta\ne\gamma\end{cases}
\]
follows by factoring the sum into its one-variable sums.  Since
\(2^t\ne0\) in \(\mathbb F_p\), the characters \(Z^\beta\) are
linearly independent.  Consequently, at a fixed primary assignment
\(a\),
\[
 \begin{aligned}
 \text{the private fibre at \(a\) is empty}
 &\Longleftrightarrow B(a,Z)=0\text{ for every }Z\\
 &\Longleftrightarrow B_\beta(a)=0\text{ for every }\beta.
 \end{aligned}
 \tag{\(*\)}\label{c6split:empty-row-equivalence}
\]
As functions, all \(U_\beta\) take their values in \(\{0,1\}\),
and they vanish at exactly the same primary assignments as
\(B_\beta\).

In reducing an input monomial, replace a positive primary exponent by
\(1\), and a private exponent by its residue modulo \(2\).
This uses time polynomial in its binary description.  Sparse expansion
and collection of \(B\) produce at most
\[
 S=(1+T)^{e(p-1)}
\]
mixed monomials.  For example, a factor with \(T_l\) terms gives at
most \(1+T_l^{p-1}\le(1+T)^{p-1}\) terms.  Write \(s_\beta\)
for the number of primary monomials of a nonzero collected
\(B_\beta\).  Then
\[
 \sum_\beta s_\beta\le S,
 \qquad
 \sum_\beta \#\operatorname{supp}(U_\beta)
 \le\sum_\beta s_\beta^{p-1}
 \le S^{p-1}
 =:Q=(1+T)^{e(p-1)^2}.
\]
The final inequality uses that \(p-1\) is a positive integer.
All supports can be collected in time polynomial in \(Q\) and \(L\).
Place the coefficient vectors of the rows into a matrix whose columns
are the primary monomials that actually occur.  Uniqueness of reduced
representatives means that its ordinary rank over \(\mathbb F_p\) is
exactly the rank in the function algebra.  Gaussian elimination gives
\(R\) with the asserted bound.  This procedure does not enumerate
the \(2^t\) sign assignments or the \(2^n\) primary assignments.

Choose actual rows \(U_1,\ldots,U_R\) forming a vector-space basis
of the row span, and reduce
\[
 E(x)=\prod_{i=1}^R(1-U_i(x))\in\mathcal A_n.
\]
Because the factors take only the values \(0\) and \(1\), this is
the indicator of the simultaneous zero set of the basis rows.  Every
other row is a constant \(\mathbb F_p\)-linear combination of them,
so \eqref{c6split:empty-row-equivalence} shows that \(E\) is exactly
the indicator of primary assignments with empty fibers.  Expansion
uses at most \((1+Q)^R\) monomials before collection.  For \(T\ge1\)
and \(R\le r\), its construction and the preceding rank computation
fit within
\[
 (1+T)^{O(e(p-1)^2(r+1))}\operatorname{poly}(L).
\]
If \(T=0\), all additional polynomials are zero, so every fiber is
the full sign cube and no fiber is empty; this case is decided directly.

An empty fiber exists if and only if the reduced polynomial \(E\)
is nonzero.  For witness search, successively restrict
\(x_1,x_2,\ldots,x_n\).  A nonzero Boolean function has a nonzero
restriction at either \(x_i=0\) or \(x_i=1\); retain one such
restriction, detected by collecting its coefficients.  Restriction
cannot increase the number of monomials.  At the end, the value of
\(E\) is \(1\), and the chosen primary assignment is a witness.
This adds a factor polynomial in \(L\).  If \(R=0\), the empty
product is \(E=1\); this correctly says that all fibers are empty
when \(B=0\).  The same reasoning includes \(n=0\) or \(t=0\),
with the relevant singleton cube and empty products.

It remains to prove the invariance assertion.  On fresh private signs
\(W\), expand a nonzero indicator as
\[
 D(W)=\sum_\gamma d_\gamma W^\gamma.
\]
Because the old and new masks are disjoint, the collected coefficient
at \((\beta,\gamma)\) in \(BD\) is exactly
\(d_\gamma B_\beta\).  If \(d_\gamma\ne0\), its
\((p-1)\)-st power is \(U_\beta\); if \(d_\gamma=0\), it
contributes no nonzero row.  At least one \(d_\gamma\) is nonzero,
so every original nonzero row occurs, and no new nonzero row occurs.

Write \(Z_j=(-1)^{z_j}\), where \(z_j\in\mathbb F_2\).
Under the indicated substitution, the character with mask \(\beta\)
becomes
\[
 (-1)^{\beta^Tc}
 (-1)^{(A^T\beta)^Tx}
 (-1)^{(M^T\beta)^Tz}.
\]
The map \(\beta\mapsto M^T\beta\) is a permutation.  The middle
factor is a primary character, represented in \(\mathcal A_n\) by
\[
 \chi_\eta(x)=\prod_{i:\eta_i=1}(1-2x_i),
 \qquad \chi_\eta^2=1.
\]
Thus each coefficient row is multiplied by a primary character and
a nonzero scalar.  Raising to the \((p-1)\)-st power removes both,
because \(p-1\) is even and every nonzero scalar of \(\mathbb F_p\)
has \((p-1)\)-st power \(1\).  This proves the claimed equality of
sets, and hence invariance of their rank.
\end{proof}

\begin{remark}[The zero-row convention]
\label{c6split:zero-row-scope}
The invariant set consists of nonzero collected rows, consistently with
the definition of the rank.  If instead every formally indexed zero
row is included only when that index is present, literal set invariance
fails: take \(B=1\) with no private sign, and adjoin a fresh sign with
the multiplier \(D=1\).  The old full row set is \(\{1\}\), whereas
the two formally indexed rows after adjoining the sign give
\(\{1,0\}\).  One can equivalently adjoin the zero row on both sides
by convention; Theorem~\ref{c6split:rank} uses the nonzero-row
convention.  Invariance of
rows does not assert preservation of the sparse input size by an
arbitrary change of private coordinates.
\end{remark}

\begin{theorem}[Recovery from a complete split-quadric span]
\label{c6split:quadrics}
Fix an odd prime \(p\), and let \(t\ge1\).  Display the primary
coordinates \(x_1,\ldots,x_n\) and their Boolean equations.  In
private coordinates \(y_1,\ldots,y_t\), suppose a designated list of
quadratic polynomials has formal \(\mathbb F_p\)-linear span
\[
 V=\operatorname{span}_{\mathbb F_p}
       \{\ell_i(x,y)^2-1:1\le i\le t\},
 \qquad
 \ell_i=A_i y+B_i x+c_i,
 \qquad A\in\mathrm{GL}_t(\mathbb F_p).
\]
There is a deterministic algorithm, polynomial in the input bit length,
that recovers the affine coordinates \(\ell_i\) up to signs and
permutation and returns polynomial identities verifying equality of
the recovered span with the given span.  It uses an auxiliary field
\(K\) with
\[
 t^3+1<|K|\le p(t^3+1),
\]
but all recovered affine coordinates and the span identities are over
\(\mathbb F_p\).

Suppose in addition that a fixed number \(e\) of sparse equations is
given, with a total of \(T\) nonzero terms, binary exponents, and at
most \(\sigma\) distinct variables in each input monomial.  On the
split scheme these equations can be converted to the recovered
coordinates with at most
\[
 T'=T(n+t+1)^{(p-1)\sigma}
\]
terms.  Theorem~\ref{c6split:rank} then applies with this term bound.
In particular, for fixed \(p,e,\sigma\) and bounded recovered row
rank, empty-fiber existence and witness search are deterministic
polynomial-time problems, without the hidden affine change being
supplied.
\end{theorem}

\begin{proof}
We perform all span computations on formal polynomials.  They are not
performed modulo the Boolean equations.  For a quadratic polynomial
\(q\), let \(H(q)\) be its symmetric private quadratic matrix,
defined by
\[
 q(x,y)=y^T H(q)y+\text{terms of private degree at most one}.
\]
Since \(p\ne2\), a mixed private coefficient is divided by \(2\)
in extracting this matrix.  The promised spanning polynomials satisfy
\[
 H\left(\sum_i a_i(\ell_i^2-1)\right)
       =A^T\operatorname{diag}(a_1,\ldots,a_t)A.
 \tag{1}\label{c6split:private-matrix-map}
\]
It follows that \(\dim V=t\) and that \(H\) is injective on
\(V\).  Gaussian elimination on the quadratic coefficient
vectors gives a basis \(q_1,\ldots,q_t\) and two-way linear
expressions relating that basis to the original list.  Put
\(H_\nu=H(q_\nu)\).

The passage from simultaneous congruence of symmetric matrices to
ordinary diagonalization of normalized matrices is a classical method.
Over fields of characteristic different from two, its precise
equivalence is stated in Cabrera Casado, Gil Canto, Mart\'in Barquero
and Mart\'in Gonz\'alez
\cite[Section~3, Lemmas~1--2, Theorem~1 and Corollary~1]{C6CabreraEtAl2020}.
The following finite-field search, descent and affine normalization
prove the additional algorithmic assertions needed here directly.

Choose \(m\) minimally with \(p^m>t^3+1\) and construct
\(K=\mathbb F_{p^m}\).  Minimality gives
\(p^m\le p(t^3+1)\).  Because this number is polynomial in \(t\)
for fixed \(p\), a deterministic construction suffices by enumerating
monic degree-\(m\) polynomials over \(\mathbb F_p\) until an
irreducible one is found.  The tests use
\(X^{p^m}=X\pmod f\) and
\[
 \gcd(f,X^{p^{m/d}}-X)=1
 \quad\text{for each prime divisor }d\text{ of }m.
\]
These conditions characterize irreducibility: the first requires every
irreducible factor degree to divide \(m\) and excludes repeated
factors, and the latter exclude every proper divisor of \(m\).
Modular exponentiation and polynomial gcd are polynomial-time operations
in \(m\).  The enumeration has \(p^m\) candidates, and an
irreducible polynomial of degree \(m\) exists.  Arithmetic and
enumeration in \(K\) consequently have polynomial bit cost.

Write, for the purpose of the proof,
\[
 H_\nu=A^T\operatorname{diag}(c_{\nu1},\ldots,c_{\nu t})A,
 \qquad
 h_i(X)=\sum_{\nu=1}^t c_{\nu i}X^{\nu-1}.
\]
The matrix \((c_{\nu i})\) is invertible.  Therefore the
\(h_i\) are linearly independent polynomials of degree at most
\(t-1\), and in particular each is nonzero.  Consider the computable
matrix pencil along the power vector
\[
 H(X)=\sum_{\nu=1}^t X^{\nu-1}H_\nu
     =A^T\operatorname{diag}(h_1(X),\ldots,h_t(X))A.
\]
Its determinant is a nonzero polynomial of degree at most
\(t(t-1)\).  Scanning \(K\) finds \(\lambda\) with
\(H(\lambda)\) invertible, because \(|K|>t^3+1\) exceeds that
degree.  Set \(H_0=H(\lambda)\).  For \(\mu\in K\), compute
\[
 C(\mu)=H_0^{-1}H(\mu)
 =A^{-1}\operatorname{diag}
   \left(\frac{h_1(\mu)}{h_1(\lambda)},\ldots,
         \frac{h_t(\mu)}{h_t(\lambda)}\right)A.
 \tag{2}\label{c6split:normalized-pencil}
\]
For distinct \(i,j\), equality of the two indicated eigenvalues is
the equation
\[
 h_i(\mu)h_j(\lambda)-h_j(\mu)h_i(\lambda)=0.
\]
This is a nonzero polynomial in \(\mu\) of degree at most \(t-1\),
because \(h_i,h_j\) are not proportional and their values at
\(\lambda\) are nonzero.  Thus at most
\(\binom t2(t-1)<t^3\) elements of \(K\) cause any collision.
Scan \(K\) until the characteristic polynomial of \(C(\mu)\)
is squarefree, as detected by its gcd with its derivative.  Such an
element exists.  Formula~\eqref{c6split:normalized-pencil} also proves
that the characteristic polynomial splits over \(K\).  If \(t=1\),
there are no collisions and this step is immediate.

Enumerating \(K\) now finds all eigenvalues, and linear algebra finds
one nonzero right eigenvector for each.  Each eigenline is
\(K A^{-1}e_i\).  Normalize an eigenvector by making its first
nonzero coordinate equal to \(1\).  Since \(A^{-1}e_i\) is a
nonzero vector over \(\mathbb F_p\), this normalization lies in
\(\mathbb F_p^t\).  This also supplies an effective descent check:
each normalized coordinate satisfies \(a^p=a\).  Collect the
normalized eigenvectors as the columns of
\(P\in\mathrm{GL}_t(\mathbb F_p)\).  After a permutation of the
unknown forms,
\[
 AP=\operatorname{diag}(d_1,\ldots,d_t),
 \qquad d_i\in\mathbb F_p^*.
\]
Put \(y=Pu\).  The private quadratic matrices of the transformed
space \(V\) span all diagonal matrices.  For each \(i\), solve
over \(\mathbb F_p\) for the unique \(Q_i\in V\) whose private
quadratic part is \(u_i^2\).  From
\eqref{c6split:private-matrix-map} and injectivity,
\[
 Q_i=\frac{\ell_i^2-1}{d_i^2}
     =\left(u_i+\frac{B_i x+c_i}{d_i}\right)^2-d_i^{-2}.
 \tag{3}\label{c6split:isolated-quadric}
\]
The coefficient of \(u_i\) in this formal polynomial is twice an
affine polynomial \(a_i(x)\).  Read it off, and compute
\[
 \Delta_i=a_i(x)^2-Q_i(x,0).
\]
The promise and \eqref{c6split:isolated-quadric} imply that
\(\Delta_i=d_i^{-2}\) is a constant nonzero square in
\(\mathbb F_p\), and that
\(Q_i=(u_i+a_i(x))^2-\Delta_i\) as a full formal polynomial.
All of these assertions are checked by comparing coefficients,
including the purely primary and constant coefficients.  Enumerate
the fixed field \(\mathbb F_p\) to choose
\(s_i\in\mathbb F_p^*\) with \(s_i^2=\Delta_i\).  Then
\[
 Z_i=\frac{u_i+a_i(x)}{s_i}=\pm\ell_i,
 \qquad Z_i^2-1=\Delta_i^{-1}Q_i.
\]
Substituting \(u=P^{-1}y\) gives all recovered affine coordinates
over \(\mathbb F_p\).  Their private matrix is invertible.

The elimination coefficients already express every \(Q_i\) in the
original list.  Since the \(Q_i\) have the distinct private parts
\(u_i^2\), they form a basis, and reverse elimination expresses
every original quadratic in the \(Q_i\).  Multiplication by the
nonzero constants \(\Delta_i^{-1}\) produces the two sets of
polynomial identities certifying the claimed equality of spans.
They are identities in \(\mathbb F_p[x,y]\), not merely equalities
after imposing \(x_i^2=x_i\).

For completeness, the signs and permutation are the only possible
ambiguity under the promise.  Any alternative recovered square-minus-one
has a rank-one private matrix lying in
\(A^T\operatorname{Diag}_t A\).  Its preimage under this congruence
is a diagonal rank-one matrix, hence a scalar multiple of one matrix
unit.  Injectivity in \eqref{c6split:private-matrix-map} says the
full polynomial is a scalar multiple of the corresponding
\(\ell_i^2-1\).  Comparing a nonzero private coefficient makes its
affine form a scalar multiple of \(\ell_i\); comparison of the
private-linear terms also fixes its primary-linear and constant parts.
Finally the constant \(-1\) forces that scalar to have square
\(1\).  Invertibility of the private matrix forces a permutation
of the indices.  Every search and coefficient calculation above has
polynomial bit cost, since \(|K|=O_p(t^3)\) and the displayed
quadratic coefficient spaces have polynomial dimension.

To convert the additional equations, invert the recovered private
matrix to write each old \(y_j\) as an affine linear polynomial in
\(x,Z\), with at most \(n+t+1\) terms.  On the split scheme all
old coordinates take values in \(\mathbb F_p\).  Hence, for a
positive exponent \(a\), replace it by
\[
 \bar a=1+((a-1)\bmod(p-1)),
 \qquad 1\le\bar a\le p-1.
 \tag{4}\label{c6split:positive-exponent}
\]
The exponent \(0\) remains \(0\).  Formula
\eqref{c6split:positive-exponent} is valid at zero as well as at
nonzero field elements; replacing a positive exponent by the residue
\(0\) would not be valid at zero.  Primary positive exponents can
be reduced further to \(1\).  Each input monomial consequently
becomes a product of total degree at most \((p-1)\sigma\) in the
old coordinates.  Substituting their affine expressions expands it
into at most
\((n+t+1)^{(p-1)\sigma}\) terms.  Subsequent reduction and
collection cannot increase this number.  Summing over the \(T\)
input terms proves the stated \(T'\) bound, with polynomial cost
in the input and the expansion size.  Here the equalities are
identities in the split coordinate ring, equivalently equalities of
functions on its rational points.  This is the intended distinction
from the formal quadratic-span identities above.  Application of
Theorem~\ref{c6split:rank} proves the last assertion.
\end{proof}

\begin{theorem}[One bilinear equation without the rank bound]
\label{c6split:bilinear-hard}
Over \(\mathbb F_3\), with displayed primary equations
\(x_i^2=x_i\) and private equations \(Z_j^2=1\), deciding whether
some primary assignment has no private solution to one additional
equation of bidegree at most \((1,1)\) is \(\mathrm{NP}\)-complete.
There is a polynomial-time reduction witnessing hardness such that
every specified fiber has a polynomial-time exact point count and,
for every nonempty fiber, the reciprocal zeta polynomial has a nonzero
coefficient modulo \(3\) in a positive degree at most the number of
private signs.  The first nonzero coefficient always refers to positive
degree after reduction modulo \(3\).
\end{theorem}

\begin{proof}
First count any specified fiber of a bilinear equation.  Write it as
\[
 a_0(x)+\sum_{j=1}^t a_j(x)Z_j=0,
\]
where all \(a_j\) are affine primary polynomials.  At a fixed
primary assignment \(a\), put \(c=a_0(a)\) and let \(m\) be the
number of nonzero \(a_j(a)\).  Every nonzero coefficient is a sign,
so it can be absorbed by permuting the two values of its private sign.
The other \(t-m\) signs are free.  If \(N_m(b)\) counts sign
sequences whose sum in \(\mathbb F_3\) is \(b\), symmetry gives
\(N_m(1)=N_m(-1)\).  Set
\[
 A_m=N_m(0),\qquad D_m=N_m(1)=N_m(-1).
\]
Adding the last sign yields
\[
 A_{m+1}=2D_m,\qquad D_{m+1}=A_m+D_m,
 \qquad A_0=1,\quad D_0=0.
\]
Induction gives the integer formulas
\[
 A_m=\frac{2^m+2(-1)^m}{3},\qquad
 D_m=\frac{2^m-(-1)^m}{3}.
 \tag{5}\label{c6split:three-residue-counts}
\]
Thus the exact fiber cardinality is
\[
 H(a)=2^{t-m}
 \begin{cases}A_m,&c=0,\\D_m,&c\ne0.\end{cases}
 \tag{6}\label{c6split:general-bilinear-count}
\]
This uses integers with \(O(t+1)\) bits and is computable in time
polynomial in the input length.  In particular a proposed primary
assignment certifying an empty fiber can be verified in polynomial
time, proving membership in \(\mathrm{NP}\).  Formula
\eqref{c6split:general-bilinear-count} includes \(t=0\), and gives
emptiness precisely when \(m=0,c\ne0\) or \(m=1,c=0\).

We give a direct circuit reduction for hardness.  The classical
polynomial encoding of a bounded computation is due to Cook
\cite[Theorem~1 and its proof, pp.~152--153]{C6Cook1971}; the
verifier-to-circuit formulation is explicitly described by Trevisan
\cite[Section~1, pp.~1--2]{C6Trevisan2019Lecture19}.  To specify the
dependency, fix a deterministic polynomial-time verifier for any
language in \(\mathrm{NP}\), and fix its ordinary input.  Leave its
polynomially many certificate bits as circuit inputs.  A polynomial
time bound allows a polynomially sized configuration array; each next
cell and head/state symbol is a Boolean function of a fixed-size local
configuration.  A fixed finite Boolean function has a fixed-size circuit.
Unrolling the time steps and testing acceptance therefore gives a
uniformly constructible circuit of polynomial size.  Multitape machines
may first be simulated by a single tape with polynomial overhead.
Using De Morgan's identities, all gates may be taken to be AND and NOT,
with fixed input constants allowed.  The resulting circuit has a
satisfying input exactly when the verifier accepts some certificate.

Make every circuit wire a primary Boolean variable.  A NOT gate with
input \(X\) and output \(W\) is represented by
\[
 X+W-1=0.
\]
For an AND gate with inputs \(X,Y\) and output \(W\), introduce
three fresh primary Boolean variables \(U,V,S\), and use
\[
 X-W-U=0,\qquad Y-W-V=0,\qquad U+V+S-1=0.
 \tag{7}\label{c6split:and-gadget}
\]
For Boolean values the first two integer expressions lie in
\([-2,1]\), and the third in \([-1,2]\); therefore vanishing
modulo \(3\) is equivalent to integer vanishing.  The equations
force \(U=X-W\), \(V=Y-W\), and \(U+V\le1\).  They imply
\(W\le X,Y\), and when \(X=Y=1\) the choice \(W=0\) would
give \(U+V=2\).  Thus \(W=X\mathbin{\mathrm{AND}}Y\).
Conversely, an AND gate's truth-table values uniquely extend to the
three slack bits.  The NOT equation has the same exact interpretation.
Impose fixed wire constants by their affine equations, and add
\(o-1=0\) for the output wire \(o\).

Let \(L_1(x),\ldots,L_t(x)\) be all these affine equations.  Their
number and total number of terms are polynomial in the circuit size,
and \(t\ge1\) because of the output equation.  Simultaneous
vanishing of the \(L_j\) is equivalent to an accepting circuit
evaluation with its slack variables.  Introduce one private sign for
each equation and retain the single additional equation
\[
 1+\sum_{j=1}^t L_j(x)Z_j=0.
 \tag{8}\label{c6split:hardness-equation}
\]
It has bidegree at most \((1,1)\).  At a primary assignment, let
\(m\) be the number of violated affine equations, so that exactly
\(m\) coefficients \(L_j(a)\) are nonzero.  Formula
\eqref{c6split:general-bilinear-count}, with \(c=1\), becomes
\[
 H(a)=2^{t-m}\frac{2^m-(-1)^m}{3}.
 \tag{9}\label{c6split:hardness-fibre-count}
\]
This is zero exactly when \(m=0\); it is strictly positive for every
\(m\ge1\).  Therefore a primary assignment has an empty fiber
exactly when it represents an accepting circuit evaluation.  This is
a polynomial-time many-one reduction, proving \(\mathrm{NP}\)-hardness.
It simultaneously proves the asserted polynomial-time exact counts
for all specified fibers in the reduction.

Every such fiber is a disjoint union of \(H(a)\) copies of
\(\operatorname{Spec}\mathbb F_3\): the Boolean and sign equations
already define a split reduced scheme, and one additional equation
selects some of its components.  Its reciprocal zeta polynomial is
therefore \((1-T)^{H(a)}\).  If a nonempty fiber has
\(H(a)=3^s h\) with \(3\nmid h\), then
\[
 (1-T)^{H(a)}=(1-T^{3^s})^h\quad\text{in }\mathbb F_3[T].
\]
Its first nonzero positive-degree coefficient occurs at degree
\(3^s\), and is \(-h\).

For \(m\ge1\), write \(m=3^v u\) with \(3\nmid u\).
The binomial expansion gives
\[
 (-2)^u=(1-3)^u\equiv1-3u\pmod9,
\]
so \(v_3((-2)^u-1)=1\).  If \(b\equiv1\pmod3\), then
\[
 b^3-1=(b-1)(b^2+b+1),\qquad v_3(b^2+b+1)=1:
\]
indeed, on writing \(b=1+3d\), the second factor is
\(3(1+3d+3d^2)\).  Repeated cubing consequently proves
\[
 v_3\bigl(2^m-(-1)^m\bigr)
 =v_3\bigl((-2)^m-1\bigr)=1+v_3(m).
\]
Equation~\eqref{c6split:hardness-fibre-count} now gives
\(v_3(H(a))=v_3(m)\).  Thus the first nonzero reciprocal-zeta
coefficient has degree
\[
 3^{v_3(H(a))}=3^{v_3(m)}\le m\le t,
\]
as required.  The case \(m=0\) is the empty fiber and is excluded
from this last assertion.
\end{proof}

\begin{remark}[A reduction from positive one-in-three satisfiability]
\label{c6split:one-in-three-provenance}
Positive one-in-three satisfiability gives an alternative to the explicit
circuit encoding. It rests on Schaefer's relation
\(\{(1,0,0),(0,1,0),(0,0,1)\}\), the problem NP1 and the application of
his dichotomy theorem to that relation \cite[pp.~216--218]{C6Schaefer1978}.
For a clause, the affine polynomial \(x_a+x_b+x_c-1\) vanishes over
\(\mathbb F_3\) exactly when one of the three Boolean occurrences is
\(1\). Substituting these clause polynomials into
\eqref{c6split:hardness-equation} gives the same fiber-count and
valuation calculations. The proof above includes the gate encoding so
that the algebraic reduction and all its numerical conclusions are
displayed without that theorem.
\end{remark}

\subsection{Linear constraints, binary determinants, and sparse support}
\label{sec:linear-constraints}

We give complete coefficient and
counting arguments, including their bit bounds for binary exponents.
The determinant calculation extends the hypersurface
Koszul--\v{C}ech calculation of Katz
\cite[pp.~33--36, especially (2.3.7.13)--(2.3.7.17)]{C6Katz1972}
to a complete intersection. The hardness arguments use the precise
weighted-permanent normalization in Valiant's original reduction
\cite[Lemmas~3.1--3.2, p.~193; proof on pp.~194--196]{C6Valiant1979},
and Lagrange's proof of Wilson's congruence
\cite{C6Lagrange1771Wilson}. Finite-field zero indicators and power
sums follow the coefficient method of Chevalley and Warning
\cite{C6Chevalley1935,C6Warning1935}; their use for sparse polynomial
counting is developed by Gopalan, Guruswami, and Lipton
\cite[Theorems~1--2 of the author preprint]{C6GopalanGuruswamiLipton2008}.

Unless coordinates are expressly listed, variable labels and exponents
are binary integers. The written input length is \(L\). A monomial's
support is its set of distinct displayed ambient coordinates, before
linear elimination. Duplicate monomials are collected and zero
coefficients are deleted. Zero equations may be omitted; a nonzero
constant equation makes the zero set empty.

\begin{lemma}[The residue coefficient and the prime-field point count]
\label{c6linear:coefficient}
Let \(k\) be a perfect field of characteristic \(p\), and let
\(g_1,\ldots,g_c\in k[w_1,\ldots,w_m]\) be a homogeneous regular
sequence of positive degrees \(\delta_i\), with
\[
 \sum_i\delta_i=m,\qquad n=m-1-c\geq1.
\]
Let \(X=\operatorname{Proj}k[w]/(g)\). Its top coherent cohomology
has dimension one. In the Koszul residue basis induced by
\(1/(w_1\cdots w_m)\), absolute Frobenius has entry
\[
 \alpha=[(w_1\cdots w_m)^{p-1}]
                 \prod_{i=1}^c g_i^{p-1};
 \qquad F(ae)=a^p\alpha e.
\]
If \(k=\mathbb F_p\), then
\[
 \#X(\mathbb F_p)\equiv1+(-1)^n\alpha\pmod p.
\]
\end{lemma}

\begin{proof}
In the Koszul resolution of \(\mathcal O_X\) on
\(\mathbb P^{m-1}\), the leftmost term is
\(\mathcal O(-m)\). Every other nonconstant term is a sum of
\(\mathcal O(-a)\) with \(0<a<m\), whose cohomology vanishes.
The standard projective-space \v{C}ech computation therefore identifies
\[
 H^n(X,\mathcal O_X)
 \simeq H^{m-1}(\mathbb P^{m-1},\mathcal O(-m))
 =k\cdot\left[\frac1{w_1\cdots w_m}\right].
\]
The Frobenius comparison of the Koszul complexes multiplies the term
indexed by a subset \(I\) by \(\prod_{i\in I}g_i^{p-1}\)
after taking \(p\)-th powers. On the displayed class the resulting
numerator is \(\prod_i g_i^{p-1}\), and the denominator is
\((w_1\cdots w_m)^p\). A numerator monomial with any exponent at
least \(p\) represents zero in the top \v{C}ech quotient. Since its
total degree is \(m(p-1)\), the only monomial that survives has
every exponent \(p-1\). This proves the coefficient formula,
including the stated semilinearity. It is the complete-intersection
version of Katz's hypersurface computation in the cited pages.

For the point count, work over \(\mathbb F_p\). If a homogeneous
polynomial \(H\) has degree \(m(p-1)\), then
\[
 [(w_1\cdots w_m)^{p-1}]H
   =(-1)^m\sum_{w\in\mathbb F_p^m}H(w).
 \tag{*}
\]
Indeed, \(\sum_{a\in\mathbb F_p}a^j\) is zero for \(j=0\),
is zero for positive \(j\) not divisible by \(p-1\), and is
\(-1\) for positive \(j\) divisible by \(p-1\).
At the indicated total degree a monomial can have a nonzero sum
only when every exponent is exactly \(p-1\). The same observation
shows that every polynomial of total degree less than \(m(p-1)\)
has sum zero.

The affine cone count is the sum of the exact field-valued zero
indicator \(\prod_i(1-g_i^{p-1})\). Every proper-subset term
has degree less than \(m(p-1)\); only the full-subset term remains.
Thus, modulo \(p\), the cone count is
\((-1)^{m+c}\alpha\). Since the degrees are positive, the origin
belongs to the cone, and
\[
 \#\operatorname{cone}(X)(\mathbb F_p)
    =1+(p-1)\#X(\mathbb F_p).
\]
Solving this congruence gives the assertion because
\(m+c+1\equiv m-1-c=n\pmod2\).
\end{proof}

\begin{theorem}[Binary linear constraints]
\label{c6linear:binary}
Fix \(c,b\geq1\). Given any number of homogeneous linear equations
over \(\mathbb F_2\), and at most \(c\) additional homogeneous
sparse equations, their projective point count modulo \(2^b\)
can be computed in deterministic polynomial bit time.
Coordinates are explicit, while exponents may be binary.
\end{theorem}

For a single sparse equation and no linear equations, the count
modulo \(2^b\) also follows from the algorithm of Gopalan, Guruswami and
Lipton for counting zeros modulo a power of the characteristic
\cite[Theorem~1 of the author preprint]{C6GopalanGuruswamiLipton2008}.
The theorem allows any number of linear equations; eliminating them by
substitution would replace coordinates by linear forms with many terms.

\begin{proof}
Remove zero rows, and handle a nonzero constant by returning zero.
Let \(V=\ker A\subseteq\mathbb F_2^r\) be the linear solution
space, and let \(q\leq c\) be the number of remaining nonlinear
equations. Over a binary point, a monomial \(M_\tau\) is one
exactly when every coordinate in its support is one. Its numerical
positive exponents do not matter.

For each equation let \(\mathcal T_i\) index its monomials.
Its zero indicator, as an integer-valued function on binary points, is
\[
 \frac{1+\prod_{\tau\in\mathcal T_i}(1-2M_\tau)}2.
\]
Write \(Z\) for the integer number of common zeros on \(V\).
Multiplying these identities gives the exact integer equation
\[
 2^qZ
  =\sum_{B\subseteq\{1,\ldots,q\}}
    \ \sum_{J\subseteq\bigsqcup_{i\in B}\mathcal T_i}
       (-2)^{|J|}N_J,
 \qquad
 N_J=\sum_{v\in V}\prod_{\tau\in J}M_\tau(v).
 \tag{1}
\]
The disjoint union retains monomial occurrences from different
equations even if their supports agree.

To compute \(N_J\), append to \(Av=0\) the equations \(v_j=1\)
for every coordinate appearing in a selected monomial.
Gaussian elimination either detects inconsistency, giving \(N_J=0\),
or gives \(N_J=2^{r-\rho}\), where \(\rho\) is the rank of the
consistent affine coefficient system. Only the residue modulo
\(2^{b+q}\) is needed; it is obtained without constructing a
large power of two.

Modulo \(2^{b+q}\), every summand of (1) with
\(|J|\geq b+q\) vanishes. The number of retained choices is at most
\[
 2^q\sum_{j=0}^{b+q-1}\binom Tj,
\]
where \(T\) is the total monomial count. This is polynomial for
fixed \(b,c\). Let \(R\in\{0,\ldots,2^{b+q}-1\}\) be the
computed residue of the right side. Equation (1) implies that
\(R\) is divisible by \(2^q\) as an integer, and
\[
 Z\equiv R/2^q\pmod{2^b}.
\]
This is exact integer division, not inversion of two modulo a power
of two. When \(q=0\), the same formula has only the empty choice.

All remaining equations have positive degree, so the origin is a
solution. Over \(\mathbb F_2\), every nonzero vector is already
its unique projective representative. The required projective
residue is therefore \(Z-1\) modulo \(2^b\). The construction
also covers the zero vector space and an empty nonlinear list.
\end{proof}

\begin{proposition}[A determinant over binary extension fields]
\label{c6linear:binary-extension}
Let \(k=\mathbb F_{2^h}\) be explicitly represented. Suppose linear
equations cut out a subspace with \(r\) homogeneous coordinates,
and a fixed number \(c\) of sparse forms restrict there to a smooth,
positive-dimensional complete intersection whose degree sum is \(r\).
The entry of absolute semilinear Frobenius on the top coherent line,
in a computed Koszul residue basis, is computable in polynomial time
in the sparse input length and field representation. Its
\(2^h\)-power Frobenius scalar is the norm of that entry to
\(\mathbb F_2\), and is nonzero exactly when the entry is nonzero.
\end{proposition}

\begin{proof}
Choose coordinates \(w_1,\ldots,w_r\) on the linear solution space
by Gaussian elimination. An original ambient coordinate restricts
to a linear form \(\ell_j(w)\). Work in
\[
 k[w_1,\ldots,w_r]/(w_1^2,\ldots,w_r^2).
\]
Here every \(\ell_j^2\) is zero, because characteristic two
eliminates the mixed terms. Hence one may first discard every
displayed monomial with an exponent at least two. If a form becomes
zero, the desired entry is zero.

Otherwise choose one retained monomial from each of the \(c\)
forms. Its coefficient is the product of the selected coefficients,
and its restriction is a product of exactly \(r\) linear forms,
counted with multiplicity. The coefficient of \(w_1\cdots w_r\)
in that product is the permanent of the matrix of their
coefficients. In characteristic two it equals the determinant.
Repeated ambient coordinates, or repeated restricted linear forms,
give equal rows and determinant zero. There is no additional
factorial multiplier. Sum these determinants, with their selected
coefficients, over at most \(T^c\) choices.

Binary exponents cause no hidden expansion cost: the exponent test
precedes construction of a matrix. On the retained branch each
degree is a support size, so \(r\), the sum of the fixed number
of degrees, is bounded by the written support. The number of
ambient coordinates is \(r\) plus the rank of the displayed
linear equations, and is likewise polynomial. A zero answer is
basis-independent; if an ambient dimension is supplied implicitly,
the canonical ordered-free-coordinate rule still specifies its
residue basis without listing unused coordinates. On the geometric
promise there is also a direct size bound: an entirely absent
coordinate would give a projective cone vertex, at which all
nonlinear gradients vanish. Since positive dimension and
\(\sum_i\delta_i=r\) require some \(\delta_i>1\), that vertex
would be singular. Thus a valid smooth input cannot hide
exponentially many entirely absent ambient coordinates.

Lemma~\ref{c6linear:coefficient} identifies the computed coefficient
\(\beta\) with the entry in the Koszul residue basis. The
semilinear action is \(F(ae)=a^2\beta e\). Iterating \(h\) times
gives
\[
 F^h(e)=
 \beta\beta^2\cdots\beta^{2^{h-1}}e
 =\operatorname N_{k/\mathbb F_2}(\beta)e.
\]
The norm is zero precisely for \(\beta=0\), and otherwise equals
the unique element of \(\mathbb F_2^\times\). Computing it requires
polynomially many operations in the finite-field
representation.
\end{proof}

\begin{theorem}[Support-sensitive modular counting]
\label{c6linear:support}
Fix a prime \(p\) and an integer \(c\). Let homogeneous linear
equations over \(\mathbb F_p\) cut out a vector space \(V\) of
dimension \(m\). Suppose at most \(c\) additional nonzero
homogeneous sparse equations of positive degree have at most
\(\sigma\) distinct coordinates in each monomial. Their projective
zero set has point count modulo \(p\) computable in
\[
 p^{c(p-1)\sigma}\operatorname{poly}(L)
\]
bit operations. If \(m>c(p-1)\sigma\), its affine cone count is
zero modulo \(p\), and its projective point count is one modulo
\(p\). Thus \(\sigma=O(\log L)\) gives polynomial time at
fixed \(p,c\). On a positive-dimensional anticanonical
complete-intersection promise, the coherent scalar is zero under
the displayed strict inequality.
\end{theorem}

\begin{proof}
The field-valued indicator of the common zero set on \(V\) is
\[
 \prod_i(1-f_i^{p-1}).
\]
Expand it as ordered choices of displayed monomials. At fixed
\(p,c\) there are polynomially many choices. Each chosen product
depends on a set \(I\) of at most
\(D=c(p-1)\sigma\) original coordinates. The projection
\[
 \pi_I:V\longrightarrow\mathbb F_p^I
\]
has some rank \(t\leq|I|\), and every point of its image has
\(p^{m-t}\) inverse images. If \(m>t\), the contribution of
this chosen product is therefore zero modulo \(p\), with no
enumeration.

In particular \(m>D\) makes every contribution vanish, including
the constant choice. If \(m\leq D\), one may simply enumerate
all \(p^m\leq p^D\) vectors in \(V\) and evaluate the sparse
equations by binary powering. Alternatively, enumerate each
selected support image when \(m=t\); this gives the more precise
per-choice bound \(p^t\). If \(m=0\), the one vector is the
origin and its projective image is empty.

These are bit bounds even with binary ambient labels. Gaussian
elimination first uses only columns that occur in a linear row;
all other columns are free. The dimension is the declared number
of coordinates minus the computed rank. In the enumerated branch
that number is \(m+\operatorname{rank}A\), hence polynomial
because \(m\leq D=O_{p,c}(L)\) and the rank is at most the
number of written linear rows. In the other branch only a
comparison of binary integers and support ranks is required.

Let \(C\) be the cone count and \(B\) the projective count.
The positive-degree hypothesis gives \(C=1+(p-1)B\), so
\(B\equiv1-C\pmod p\). This proves the counting assertions.
On the complete-intersection promise, the last assertion follows
from Lemma~\ref{c6linear:coefficient}.
\end{proof}

\begin{theorem}[Odd-characteristic hardness with one nonlinear equation]
\label{c6linear:odd-hardness}
Fix an odd prime \(p\). From a width-three Boolean formula
\(\Phi\), with all counted variables declared, one can construct
a smooth geometrically integral complete intersection
\[
 X\subseteq\mathbb P^{d+k-1}_{\mathbb F_p}
\]
of dimension \(d-2\) and multidegree \((1^k,d)\).
Its \(k\) independent linear equations have at most three terms
each, and its single nonlinear equation has at most \(d+p\)
terms. All equations have polynomial written bit length.
Frobenius on \(H^{d-2}(X,\mathcal O_X)\) has scalar
\(\#\operatorname{SAT}(\Phi)\bmod p\). Deciding whether this
scalar is nonzero is \(\operatorname{Mod}_p\mathrm P\)-complete
on this smooth promise.
\end{theorem}

\begin{proof}
Put \(S=\#\operatorname{SAT}(\Phi)\). Valiant's count-preserving
verifier encoding supplies width-three formulas, and his weighted
permanent reduction gives a polynomial-size square integer matrix
\(M\) with entries in \(\{-1,0,1,2,3\}\) and
\[
 \operatorname{per}(M)=4^tS,\qquad
 t=2\,\#\{\text{literal occurrences}\}
       -\#\{\text{clauses}\}.
 \tag{2}
\]
This is the normalization of \cite[Lemmas~3.1--3.2, p.~193]{C6Valiant1979}. Unused declared variables may first be included in
tautological clauses; a fresh variable forced by a unit clause
ensures a nonempty instance with a unique extension of every old
solution. An empty clause gives a count-zero instance and can be
replaced by a fixed contradiction. These operations preserve the
integer count, including the empty true formula.

Let \(s\geq1\) be the resulting matrix size, reduce its entries
modulo \(p\), and put
\[
 \gamma=4^{-t}\in\mathbb F_p^\times,\qquad
 L_i=\sum_{j=1}^sM_{ij}x_j,\qquad
 P=\prod_{i=1}^sL_i,\qquad Z=x_1\cdots x_s.
\]
The squarefree coefficient is \([Z]P=\operatorname{per}(M)\),
so \(\gamma[Z]P=S\) in \(\mathbb F_p\). This normalization
explains the restriction to odd characteristic.

Write \(N=p-1\), adjoin distinct tags \(t_1,\ldots,t_N\),
and set \(u=s+N\). The form
\[
 G=-\gamma t_1^NP+\sum_{j=2}^N t_j^NZ
 \tag{3}
\]
has degree \(u\) in exactly \(u\) variables. In the diagonal
coefficient of \(G^N\), each tag forces its own summand to be
selected exactly once. The contribution is
\[
 -\gamma N!\,[Z^N]PZ^{N-1}
 =-\gamma N!\,[Z]P
 =S\pmod p,
 \tag{4}
\]
where \(N!\equiv-1\pmod p\) is Wilson's congruence.
Thus there is neither an omitted factorial nor an unaccounted
zero contribution.

Use the smooth stabilization of
Proposition~\ref{c6count:stabilization}. Choose the least positive
multiple \(Q\) of \(p\) with \(Q\geq u+2\), and put
\(m=Q-1\), \(d=Q+1\). Regard the original variables and tags
as \(x_1,\ldots,x_u\), and define
\[
 A_G=G\prod_{j=u+1}^{m}x_j+x_1^m,\qquad
 F_G=yzA_G+y^{Q+1}+\sum_{j=1}^{m}x_j^{Q+1}-x_1z^Q.
 \tag{5}
\]
The theorem proves that this is a smooth geometrically integral
degree-\(d\) hypersurface in \(\mathbb P^{d-1}\), with diagonal
coefficient (4). Here \(u\geq p\), so \(m\geq p\), as
required to exclude the auxiliary term from that coefficient.

We now make the displayed equation sparse. Introduce a fresh
coordinate \(v_i\) for every row form \(L_i\). Realize
\(v_i=L_i\) by successive partial sums of its nonzero terms.
Each equation determines one fresh coordinate from earlier
coordinates and has at most three terms. A zero row is represented
by \(v_i=0\); a one-term row needs just its two-term relation.
There are at most \(s^2\) fresh coordinates and relations.
Their coefficient matrix has an identity triangular block on the
fresh coordinates, so the \(k\) equations are independent and
their scheme-theoretic solution is the graph of a linear map.

Replace \(P\) in the tagged term of (5) by
\(\prod_i v_i\), retaining its coefficient \(\gamma\).
Restriction to that graph is exactly \(F_G\). The resulting
complete intersection is therefore linearly isomorphic to the
smooth hypersurface, not merely set-theoretically related to it.
It has multidegree \((1^k,d)\), ambient space
\(\mathbb P^{d+k-1}\), and dimension \(d-2\).
Its nonlinear equation has \(N\) tagged monomials, the term
\(yzx_1^m\), the \(m+1\) pure powers, and the term
\(-x_1z^Q\). Hence its total is at most
\[
 N+(m+3)=d+p.
\]
Since \(p\) is fixed and \(Q\leq u+p+1\), every coordinate,
term, exponent and coefficient has polynomial total written size.
The residue formula and (4) give exactly the claimed scalar.

For hardness, apply the count-preserving verifier-to-formula
construction to a verifier defining any
\(\operatorname{Mod}_p\mathrm P\) language, followed by the
construction above. Its yes instances are precisely those with
nonzero scalar.

For membership on the promise, let \(\sigma\) be the largest
support in the nonlinear row. If
\(d>(p-1)\sigma\), Theorem~\ref{c6linear:support} gives scalar
zero after the linear equations; the verifier rejects all paths.
Otherwise \(d\leq(p-1)\sigma=O_p(L)\), while \(k\) is at
most the number of written linear rows. Thus the number of ambient
coordinates is polynomial even if the dimension was originally
encoded in binary. A verifier guesses a projective vector whose
first nonzero coordinate is one and checks all equations by binary
powering. It has exactly \(\#X(\mathbb F_p)\) accepting paths:
fixed binary codes for field elements are used, with invalid codes
rejected. Add a disjoint collection of \(p-1\) accepting paths.
The resulting count is congruent to
\(\#X(\mathbb F_p)-1=(-1)^{d-2}\alpha\) modulo \(p\).
It is nonzero exactly when \(\alpha\ne0\).
Routine dimension and representation checks bound the verifier's
running time on every input; no algorithm for recognizing smoothness
is asserted or required for this promise problem.
\end{proof}

\begin{theorem}[Counting near the minimum possible support]
\label{c6linear:support-strip}
Fix a prime \(p\) and an integer \(c\). Suppose homogeneous linear
equations over \(\mathbb F_p\) cut out a vector space of dimension
\(m\), and sparse homogeneous forms \(f_1,\ldots,f_c\), of
degrees \(\delta_1,\ldots,\delta_c\), restrict to a smooth
positive-dimensional complete intersection with
\(\sum_i\delta_i=m\).
Discard, in each form, monomials with an individual ambient-coordinate
exponent at least \(p\). If a resulting form is zero, the coherent
scalar is zero. Otherwise let \(\sigma_i\) be the largest support
of a retained monomial in \(f_i\), and put
\[
 K=(p-1)\sum_i\sigma_i-m.
\]
For \(K<0\), the scalar is zero. For \(K\geq0\), it is
computable in
\[
 T^{c(p-1)}p^K\operatorname{poly}(L)
\]
bit operations, where \(T\) is the total displayed term count.
For each individual monomial choice, the exponential factor can
be replaced by \(p^\rho\), where \(\rho\) is the rank of a
matrix with at most \(K\) rows. In particular
\[
 \sum_i\sigma_i\leq\frac{m}{p-1}+O(\log L)
\]
is a polynomial-time range at fixed \(p,c\). In characteristic
two every potentially nonzero choice has \(K=0\), recovering
the determinant calculation.
\end{theorem}

\begin{proof}
Let \(w_1,\ldots,w_m\) be linear coordinates on the solution
space, and let \(\ell_j(w)\) be the restriction of ambient
coordinate \(x_j\). In the truncated ring
\[
 C=\mathbb F_p[w_1,\ldots,w_m]/(w_1^p,\ldots,w_m^p)
\]
one has \(\ell_j^p=0\). The top coefficient is unchanged by
passage to this ring. This proves the deletion rule, and it
also discards a selected product whenever its aggregate exponent
on an ambient coordinate is at least \(p\).

Expand \(\prod_i f_i^{p-1}\) into at most \(T^{c(p-1)}\)
ordered monomial choices, retaining the product of their input
coefficients. Any surviving choice has the form
\[
 H(w)=\prod_{j=1}^s\ell_j(w)^{e_j},\qquad
 1\leq e_j\leq p-1,\qquad
 \sum_j e_j=m(p-1),
 \tag{6}
\]
where its ambient coordinates are distinct. Consequently
\[
 m\leq s\leq(p-1)\sum_i\sigma_i=m+K.
 \tag{7}
\]
There are no surviving choices for \(K<0\). On a retained
branch all degrees are bounded by \((p-1)\) times written
supports, so \(m\) and all linear algebra dimensions are
polynomial in \(L\).

We first give an exact character calculation for the
\(p^K\) bound. This uses the finite-group orthogonality and
product-function form of Poisson summation described by Wood
\cite[Appendix~A, Propositions~A.2 and A.5 and Theorem~A.4]{C6Wood1999};
its coding-theoretic antecedent is MacWilliams's weight-enumerator
identity \cite[Theorem~1]{C6MacWilliams1963}.
The following calculation takes place over the integers and
cyclotomic integers, so division by a power of \(p\) will be
an exact integer operation.

Let \(B\) be the \(s\times m\) matrix of the \(\ell_j\).
If its rank is less than \(m\), the sum of \(H\) over
\(\mathbb F_p^m\) has fibers of size divisible by \(p\), hence
is zero. Identity (*) in Lemma~\ref{c6linear:coefficient}
then gives zero for the required coefficient.
Otherwise \(B\) identifies \(\mathbb F_p^m\) with
\(W=\operatorname{im}B\subseteq\mathbb F_p^s\).
Find a full-row-rank matrix \(C_0\) with
\[
 \ker C_0=W,\qquad \rho_0=s-m\leq K.
\]
For \(a\in\mathbb F_p\), let \(v_j(a)\) be the integer
in \(\{0,\ldots,p-1\}\) representing \(a^{e_j}\).
Put
\[
 Z_W=\sum_{y\in W}\prod_{j=1}^s v_j(y_j)\in\mathbb Z.
\]
If \(\zeta\) is a primitive \(p\)-th root of unity, ordinary
character orthogonality gives the exact identity
\[
 p^{\rho_0}Z_W
  =\sum_{t\in\mathbb F_p^{\rho_0}}
       \prod_{j=1}^s
        \left(\sum_{a\in\mathbb F_p}
          v_j(a)\zeta^{(C_0^{\mathsf T}t)_j a}\right).
 \tag{8}
\]
Indeed, expand the product and sum first over \(t\). The inner
character sum is \(p^{\rho_0}\) on \(\ker C_0\), and zero
off it.

Compute the right side in
\[
 \mathbb Z[\zeta]
 \simeq\mathbb Z[T]/(1+T+\cdots+T^{p-1}),
\]
using the fixed basis \(1,\zeta,\ldots,\zeta^{p-2}\).
At fixed \(p\), every inner factor has coefficient
size, a product of \(s\) such factors has \(O_p(s)\)-bit
coefficients, and the sum over \(p^{\rho_0}\) terms has
\(O_p(s+\rho_0)\)-bit coefficients. Identity (8) says that the
final vector has only its constant component nonzero, and that
component is divisible by \(p^{\rho_0}\).
Divide it as an integer, and then reduce \(Z_W\) modulo \(p\).
The contribution of (6) is
\[
 (-1)^m Z_W\pmod p,
\]
multiplied by its selected input coefficient.
Thus a choice is computed in
\(p^{\rho_0}\operatorname{poly}(L)\) bit operations.
This proves the stated overall \(p^K\) bound without using
a character transform in characteristic \(p\).

For the sharper per-choice rank bound, an alternative convolution
calculation is useful. The rank-state dynamic-programming method
is discussed by Kaski, Koivisto, and Nederlof
\cite[discussion before Theorem~2 and Section~4]{C6KaskiKoivistoNederlof2012}.
Their Walsh--Hadamard extraction requires a coefficient field of
characteristic different from two. The direct recurrence here
requires no division and is valid over \(\mathbb F_p\).

Choose \(m\) independent forms among the \(\ell_j\) and use
them as coordinates \(z_1,\ldots,z_m\). The sum in (*) is
unchanged by this bijective prime-field change of coordinates.
Let \(k=s-m\leq K\); the remaining forms are the rows of
\(Az\), where \(A\) is a \(k\times m\) matrix. Thus
\[
 H(z)=\prod_{i=1}^m z_i^{e_i}
             \prod_{j=1}^k(Az)_j^{e_{m+j}}.
\]
For \(s'\in\mathbb F_p^k\), define
\[
 D_i(s')=
 \sum_{\substack{z_1,\ldots,z_i\in\mathbb F_p\\
          \sum_{a=1}^i A_{\bullet a}z_a=s'}}
        \prod_{a=1}^i z_a^{e_a}.
\]
Start with \(D_0(0)=1\) and zero elsewhere, and update by
\[
 D_i(s')=\sum_{u\in\mathbb F_p}
       u^{e_i}D_{i-1}(s'-uA_{\bullet i}).
 \tag{9}
\]
The answer for this choice is
\[
 (-1)^m\sum_{s'\in\operatorname{im}A}
      D_m(s')\prod_{j=1}^k(s'_j)^{e_{m+j}}.
 \tag{10}
\]
All states lie in \(\operatorname{im}A\), so a basis of that
image restricts storage to \(p^\rho\) states, where
\(\rho=\operatorname{rank}A\leq k\leq K\).
The updates cost \(O(mp^{\rho+1})\) field operations.
At fixed \(p\), this proves the sharper assertion as well.

For \(p=2\), every retained monomial is squarefree, so
\(\sigma_i=\delta_i\) and \(K=0\). In a surviving choice
every \(e_j=1\), forcing \(s=m\). The coefficient is the
determinant of its matrix of linear forms, as in
Proposition~\ref{c6linear:binary-extension}. Finally,
\(K=O(\log L)\) makes \(p^K\) polynomial at fixed \(p\).
\end{proof}

\begin{theorem}[Hardness with small proportional support excess]
\label{c6linear:support-hardness}
Fix an odd prime \(p\) and a real constant \(\varepsilon>0\).
The nonvanishing problem of Theorem~\ref{c6linear:odd-hardness}
remains \(\operatorname{Mod}_p\mathrm P\)-complete when every
monomial of the single nonlinear degree-\(d\) equation has
support at most
\[
 \left(\frac1{p-1}+\varepsilon\right)d.
\]
For every fixed real \(\eta>0\), completeness still holds under
the additional restriction
\[
 K=(p-1)\sigma-d\leq d^\eta,
\]
where \(\sigma\) is the largest monomial support after discarding
terms with an exponent at least \(p\).
The reductions have polynomial written bit size for fixed
\(p,\varepsilon,\eta\).
\end{theorem}

\begin{proof}
Retain \(N=p-1\), the \(s\times s\) weighted matrix, its row
forms \(L_i\), and \(\gamma\) from
Theorem~\ref{c6linear:odd-hardness}. In addition to its \(N\)
tags, introduce \(Na\) distinct coordinates
\[
 z_{i,j}\qquad(1\leq i\leq N,\ 1\leq j\leq a),
\]
where \(a\geq1\) will be chosen below. Define
\[
 G_a=-\gamma t_1^NP\prod_{j=1}^a z_{1,j}^N
       +\sum_{i=2}^N t_i^NZ\prod_{j=1}^a z_{i,j}^N.
 \tag{11}
\]
This is homogeneous of degree
\(u=s+N+Na\) in exactly \(u\) variables.
The tags again force each of the \(N\) summands to occur once
in the diagonal coefficient of \(G_a^N\). Each new coordinate
then has exponent \(N\) exactly once, in its own summand.
The old coordinate contribution is \(PZ^{N-1}\), so
the coefficient remains \(-\gamma N![Z]P=S\).

Apply the unchanged smooth stabilization (5), now with the least
positive multiple \(Q\) of \(p\) satisfying \(Q\geq u+2\).
Put
\[
 \ell=Q-1-u,\qquad 1\leq\ell\leq p,\qquad
 d=Q+1=u+\ell+2.
\]
The \(\ell\) additional coordinates occur once in the
stabilization product. Replace \(P\) by the product of the
fresh row coordinates and impose the same independent three-term
linear relations. The smoothness and geometric integrality follow
from the established stabilization theorem, since its construction
has not changed.

Each tagged monomial of the nonlinear equation has support exactly
\[
 \sigma=s+a+\ell+3:
\]
there are \(s\) original or row coordinates, one tag, \(a\)
private block coordinates, \(\ell\) stabilization coordinates,
and \(y,z\). Its exponents are only one and \(N\), so it
survives deletion. All other stabilization monomials have support
at most three. Moreover \(u\geq2p-1\), hence \(Q\geq3p\);
each of those other monomials has an exponent among
\(Q-1,Q,Q+1\), all at least \(p\). Thus the displayed
\(\sigma\) is exactly the maximum after deletion.

The excess is
\[
 \begin{aligned}
 K=N\sigma-d
  &=N(s+a+\ell+3)-(s+N+Na+\ell+2)\\
  &=(p-2)(s+\ell+2)\\
  &\leq B:=(p-2)(s+p+2).
 \end{aligned}
 \tag{12}
\]
The upper bound is independent of \(a\), whereas \(d\geq Na\).
Choose fixed integers
\[
 e\geq\max\{1,1/\eta\},\qquad
 A_0\geq\max\{1,1/(N^2\varepsilon)\},
\]
and put \(a=A_0(B+1)^e\). These integers are constants of
the reduction for the fixed real parameters; no representation
or oracle for arbitrary real inputs is involved.
Then
\[
 N\varepsilon d\geq N^2\varepsilon A_0(B+1)^e
          \geq B\geq K,
\]
so
\[
 \sigma=\frac{d+K}{p-1}
     \leq\left(\frac1{p-1}+\varepsilon\right)d.
\]
Every monomial, including the deleted ones, has support at most
\(\sigma\), proving the restriction on the entire equation.
Also
\[
 d^\eta\geq(NA_0)^\eta(B+1)^{e\eta}\geq B\geq K.
\]
Thus the additional condition is satisfied simultaneously.

The number of coordinates and all written supports are polynomial
in \(s\), since \(e,A_0,p\) are fixed. The nonlinear equation
still has at most \(d+p\) terms, the linears retain at most
three terms each, and the exact scalar remains \(S\bmod p\).
The hardness reduction therefore lands in both restricted
promise classes. Membership is the verifier already established
in Theorem~\ref{c6linear:odd-hardness}.
\end{proof}

\section{Recognizing trace detection and bounded fibre populations}
\label{sec:trace-cap-recognition}

Let \(G_d=\mathbb F_2^d\), with \(G_0\) the singleton consisting
of the empty word.  For \(a,w\in G_d\), set
\[
 \chi_a(w)=(-1)^{a\cdot w}\in\mathbb F_3.
\]
The scalar product in the exponent is computed in \(\mathbb F_2\).
The input is a collected sparse Walsh polynomial
\begin{equation}
 F(x,z)=\sum_{(\alpha,\beta)\in S}
 c_{\alpha,\beta}\chi_\alpha(x)\chi_\beta(z),
 \qquad (x,z)\in G_n\times G_t,
 \qquad c_{\alpha,\beta}\in\mathbb F_3^\times,
 \label{eq:trace-cap-input}
\end{equation}
where \(n,t\ge0\), the joint masks are distinct, and \(s=|S|\).
The empty list represents the zero function.  Write
\[
 m=n+t,\qquad
 F(x,z)=\sum_\beta Q_\beta(x)\chi_\beta(z),\qquad
 b=\#\{\beta:Q_\beta\ne0\}.
\]
Here \(b\le s\), and \(b=0\) precisely when \(F=0\).
For each primary word \(x\), define
\[
 Y_x=\{z\in G_t:F(x,z)\ne0\},\qquad H(x)=|Y_x|.
\]
As a split finite scheme over \(\mathbb F_3\), this fibre is a
disjoint union of \(H(x)\) rational points.  Its coherent
\(H^0\) is \(\mathbb F_3^{H(x)}\), and every positive
Frobenius iterate is the identity.  Its trace is therefore
\(H(x)\bmod3\), including trace zero for an empty fibre.

Masks are written as words of length \(m\), and witnesses are
returned as ordinary binary words.  Let \(L\) be the complete input
bit length, including an explicit declaration of the \(m\) ambient
coordinates even when \(s=0\).  Thus \(m\le L\).  If dimensions
are instead given only in binary, the bounds below remain valid with
\(L+m\) in place of \(L\); the output issue for that convention
is discussed at the end.  A fibre is returned by its base word and
the restricted sparse polynomial \(F(x,\mathord\cdot)\).

\begin{proposition}[Recognizing when a trace or a rank bound suffices]
\label{prop:trace-cap-recognition}
For the input \eqref{eq:trace-cap-input}, the following algorithms
are deterministic.
\begin{enumerate}
\item One can test whether
\[
 H(x)\equiv0\pmod3\quad\Longleftrightarrow\quad H(x)=0
 \qquad\text{for every }x\in G_n.
\]
On failure the algorithm returns a base word \(x\), a sparse
description of its nonempty fibre, and \(z\in Y_x\), with
\(H(x)\equiv0\pmod3\).  On success it returns an explicit
empty-fibre indicator, decides whether any fibre is empty, and
returns an empty-fibre base word whenever one exists.  Its bit cost is
\begin{equation}
 \widetilde O\bigl(L^2+(m+1)^2(s+1)^5\bigr).
 \label{eq:trace-cap-trace-cost}
\end{equation}
\item For every fixed integer \(C\ge0\), one can test whether
\(H(x)\le C\) for all \(x\in G_n\).  On failure the algorithm
returns one base word and \(C+1\) distinct members of its fibre.
On success it returns an explicit sparse Walsh polynomial equal to
\(1\) on the empty fibres and \(0\) on all other fibres.  It can
also decide empty-fibre existence and return a base word with empty
fibre.  Its bit cost is
\begin{equation}
 \widetilde O_C\bigl(L^2+(m+1)^2(s+1)^{a_C}\bigr),
 \qquad a_C=\max\{3C,2C+2,1\}.
 \label{eq:trace-cap-cap-cost}
\end{equation}
\end{enumerate}
All intermediate dictionaries and outputs have polynomial bit size
for fixed \(C\).  Under the stated input convention the two bounds
are, respectively, \(\widetilde O((L+1)^7)\) and
\(\widetilde O_C((L+1)^{a_C+2})\).
\end{proposition}

The support inequality \eqref{eq:trace-cap-uncertainty} in the proof is
an uncertainty principle over a finite field; the corresponding theorem
is due to Kahn and Meshulam
\cite[Theorem~2, Section~3, pp.~19--20]{C7KahnMeshulam1991}. The proof
below establishes the inequality needed here directly, together with the
witness procedures and the complexity bounds.

\begin{proof}
We first establish the finite-function and witness operations that
will be used in both algorithms.

\par\medskip\noindent\textbf{Faithful sparse arithmetic.}
For \(a,b\in G_d\), multiplication and orthogonality give
\begin{equation}
 \chi_a\chi_b=\chi_{a+b},\qquad
 \sum_{w\in G_d}\chi_a(w)\chi_b(w)
 =\prod_{i=1}^d\bigl(1+(-1)^{a_i+b_i}\bigr)
 =2^d\mathbf1_{a=b}.
 \label{eq:trace-cap-orthogonality}
\end{equation}
Since \(2^d\ne0\) in \(\mathbb F_3\), the characters are
linearly independent.  Consequently a collected dictionary is empty
if and only if its polynomial is the zero function.  All additions
and multiplications can be performed by adding coefficients modulo
three and taking bitwise exclusive-or of masks; terms with equal
masks are collected after every operation.  An \(A\)-term
polynomial times a \(B\)-term polynomial produces at most \(AB\)
terms before collection.  Sorting and collecting these masks on
\(d\) bits uses
\[
 O\bigl(AB(d+1)\log(2AB)\bigr)
\]
bit operations when \(A,B\ge1\).  A zero factor is handled
directly.  Coefficient operations take bounded bit cost because the
field is fixed.

\par\medskip\noindent\textbf{Constructing one or several witnesses.}
Suppose that a collected Walsh polynomial \(P\) on \(G_d\) is
nonzero and has at most \(K\) terms.  Restricting one bit to zero
or one multiplies some coefficients by \(-1\), deletes that
coordinate from the masks, and collects equal remaining masks.
It never increases the support size.  At least one of the two
restrictions is nonzero, since their domains partition \(G_d\).
Retain a nonzero restriction at each of the \(d\) steps.  The
resulting word \(w\) satisfies \(P(w)\ne0\).  The total bit cost
is \(\widetilde O((d+1)^2K)\).

More generally, perform a depth-first traversal of the binary prefix
tree, discarding a prefix as soon as its restricted dictionary is
empty.  If \(P\) has at least \(k\) support points, stop after
returning \(k\) leaves.  Every visited nonzero prefix is an ancestor
of one of those leaves.  There are at most \(1+kd\) such prefixes,
and at most two child tests per visited nonzero internal prefix.
The words are distinct because they are distinct leaves.  This
constructs the first \(k\) support points in
\begin{equation}
 \widetilde O\bigl(k(d+1)^2K\bigr)
 \label{eq:trace-cap-witness-cost}
\end{equation}
bit operations, without traversing empty subtrees.  The same
procedure detects exhaustion if fewer than \(k\) points exist.
For \(d=0\) it tests the single constant value and returns the
empty word when that value is nonzero.

\par\medskip\noindent\textbf{The trace polynomial and its obstruction.}
The pointwise square \(D=F^2\) is the support indicator of \(F\),
because \(v^2\) is \(0\) or \(1\) according as
\(v\in\mathbb F_3\) is zero or nonzero.  If
\(D=\sum_{\gamma,\eta}d_{\gamma,\eta}
\chi_\gamma(x)\chi_\eta(z)\), private orthogonality yields
\begin{equation}
 T(x):=\sum_{z\in G_t}D(x,z)
 =2^t\sum_\gamma d_{\gamma,0}\chi_\gamma(x)
 =2^t\sum_\beta Q_\beta(x)^2
 =H(x)\bmod3.
 \label{eq:trace-cap-trace-polynomial}
\end{equation}
Thus \(T\) can be constructed by expanding \(F^2\), retaining
the terms whose private mask is zero, and multiplying their
coefficients by \(2^t\in\mathbb F_3\).  This scalar is
\((-1)^t\); no enumeration of \(G_t\) is involved.  The
support of \(T\) has at most \(s^2\) terms.

Define the primary polynomial and the joint obstruction
\begin{equation}
 E_{\mathrm{tr}}=1-T^2,\qquad
 B_{\mathrm{tr}}=F(1-T^2).
 \label{eq:trace-cap-trace-obstruction}
\end{equation}
For any base word, \(E_{\mathrm{tr}}(x)=1\) exactly when
\(T(x)=0\).  Hence
\[
 B_{\mathrm{tr}}(x,z)\ne0
 \quad\Longleftrightarrow\quad
 F(x,z)\ne0\ \text{ and }\ T(x)=0.
\]
The collected dictionary of \(B_{\mathrm{tr}}\) is nonempty
precisely when trace detection fails.  The witness procedure on this
joint polynomial returns \((x,z)\); the restricted dictionary
\(F(x,\mathord\cdot)\) supplies the fibre description.  Its
population is positive and divisible by three, as required.

If the obstruction dictionary is empty, then \(T(x)=0\) implies
\(F(x,z)=0\) for every \(z\).  The converse follows directly
from \eqref{eq:trace-cap-trace-polynomial}.  Therefore
\(E_{\mathrm{tr}}\) is exactly the empty-fibre indicator.
It is the zero function if and only if no empty fibre exists;
otherwise the primary witness procedure returns a word where its
value is one.  The construction uses at most \(1+s^4\) terms for
\(E_{\mathrm{tr}}\) and at most \(s+s^5\) terms for
\(B_{\mathrm{tr}}\), before collection.  Sparse arithmetic and
the witness bound give \eqref{eq:trace-cap-trace-cost}.

\par\medskip\noindent\textbf{The support inequality.}
For use in the cap test, let \(f:G_t\to\mathbb F_3\) be nonzero,
with \(k\) nonzero Walsh coefficients and \(h\) nonzero values.
Consider, only for this proof, the matrix whose column indexed by
\(a\in G_t\) is the translate \(z\mapsto f(z+a)\).  Each
column has exactly \(h\) nonzero entries.  Every row has some
nonzero entry: fix a support point of \(f\) and translate it to
the row in question.  Moreover, every column lies in the span of
the \(k\) character columns appearing in \(f\), because
\(\chi_\beta(z+a)=\chi_\beta(a)\chi_\beta(z)\).
Its column rank \(r\) is at most \(k\).  Choose \(r\) actual
columns forming a basis.  Their supports cover every row; a row
vanishing on all basis columns would vanish on every column.  It
follows that
\begin{equation}
 2^t\le rh\le kh.
 \label{eq:trace-cap-uncertainty}
\end{equation}
The algorithm does not construct this matrix.  In each nonempty
private fibre the surviving private spectrum has at most \(b\)
frequencies, so the inequality gives
\begin{equation}
 H(x)\ge\left\lceil\frac{2^t}{b}\right\rceil
 \qquad\text{whenever }H(x)>0.
 \label{eq:trace-cap-private-lower-bound}
\end{equation}

\par\medskip\noindent\textbf{The cap test when the private cube is large.}
If \(F=0\), all fibres are empty, and the algorithm returns the
constant indicator \(1\).  Assume henceforth that \(F\ne0\)
and hence \(b\ge1\), and put \(M=2^t\).
If \(M>Cb\), find any joint nonzero point by the witness
procedure.  Over its base word, \eqref{eq:trace-cap-private-lower-bound}
implies \(H(x)>C\).  Applying the prefix-tree procedure to
\(F(x,\mathord\cdot)\) returns \(C+1\) distinct completions
over this one base word.  This proves failure of the cap and gives
the stipulated output.

The comparison \(2^t>Cb\) requires no list of private words.
If \(Cb=0\), it always holds.  Otherwise it is equivalent to
\(t>\lfloor\log_2(Cb)\rfloor\), which is a binary-integer
comparison.  In particular the nonzero case with \(C=0\) is
handled in this branch.

\par\medskip\noindent\textbf{The cap test when the private cube is small.}
If \(M\le Cb\le Cs\), enumerate the \(M\) private words and
construct
\[
 P_z(x)=F(x,z)\qquad(z\in G_t).
\]
Each \(P_z\) has at most \(s\) terms.  For every subset
\(A\subseteq G_t\) of size \(C+1\), expand and collect
\begin{equation}
 A_A(x)=\prod_{z\in A}P_z(x).
 \label{eq:trace-cap-subset-obstruction}
\end{equation}
The product has at most \(s^{C+1}\) terms before collection.
It is nonzero at \(x\) exactly when all the distinct words in
\(A\) lie in \(Y_x\).  A nonzero dictionary therefore gives,
by restriction, the required primary word and its \(C+1\)
completions.  Conversely, any fibre of population at least \(C+1\)
contains such a subset, whose product is a nonzero function.
Consequently all these dictionaries vanish if and only if the cap
holds.  When \(M<C+1\), there are no subsets to test, and the
cap holds because every fibre is contained in \(G_t\).

\par\medskip\noindent\textbf{The indicator on cap success.}
Suppose all subset tests vanish.  Define the collected Walsh
polynomial
\begin{equation}
 E_C(x)=\sum_{j=0}^{\min(C,M)}(-1)^j
   \sum_{\substack{A\subseteq G_t\\|A|=j}}
   \left(\prod_{z\in A}P_z(x)\right)^2.
 \label{eq:trace-cap-empty-indicator}
\end{equation}
The empty product is one.  At a base word with population \(h\le C\),
the inner sum equals \(\binom hj\) in \(\mathbb F_3\), since
the squared product is the indicator that every word of \(A\)
is a completion.  Since also \(h\le M\), the entire expression
is
\[
 \sum_{j=0}^h(-1)^j\binom hj
 =\begin{cases}1,&h=0,\\0,&h>0.\end{cases}
\]
This calculation is the integer binomial identity followed by
reduction modulo three.  No factorial is divided by in
\(\mathbb F_3\), so it applies without a restriction such as
\(C<3\).  It proves the required indicator property.  The same
dictionary test and restriction procedure decide whether this
indicator is nonzero and construct an empty-fibre base word when
it is.

For \(F\ne0\), cap success can only occur in the small-cube
branch.  Its indicator uses at most
\begin{equation}
 R_C=\sum_{j=0}^{\min(C,M)}\binom Mj s^{2j}
 \le (C+1)C^C s^{3C}\qquad(C\ge1)
 \label{eq:trace-cap-indicator-support}
\end{equation}
terms before collection.  Indeed \(M\le Cs\),
\(\binom Mj\le M^j\), and each of the at most \(C+1\)
summands is at most \(C^Cs^{3C}\).  When \(C=0\), success
means \(F=0\) and the indicator has one term.

\par\medskip\noindent\textbf{Bit bounds and memory.}
Input validation and collection fit within
\(\widetilde O(L^2)\); for an already collected list they require
less.  All dictionary arithmetic uses fixed-size coefficients and
masks of length at most \(m\).  In the small-cube cap branch,
constructing the \(P_z\) costs
\(\widetilde O(Ms(m+1))\).  For fixed \(C\), there are at most
\(M^{C+1}\) witness products, and their successive expansions
cost at most
\[
 \widetilde O_C\bigl((m+1)M^{C+1}(s+1)^{C+1}\bigr)
 \subseteq
 \widetilde O_C\bigl((m+1)(s+1)^{2C+2}\bigr).
\]
A witness is extracted only from a nonzero product; the cost of
that extraction is
\(\widetilde O((n+1)^2(s+1)^{C+1})\).
The indicator can be expanded subset by subset, with total cost
\(\widetilde O_C((m+1)(s+1)^{3C})\).  Optional witness
extraction from it costs
\(\widetilde O((n+1)^2(R_C+1))\).  The large-cube branch uses
one joint witness and at most \(C+1\) private witnesses, so it
costs \(\widetilde O_C((m+1)^2(s+1))\).
These estimates establish \eqref{eq:trace-cap-cap-cost}.
Here \(\widetilde O\) suppresses logarithmic factors in
\(L+m+s+2\), and the subscript \(C\) permits constants
depending on the fixed cap.  Products may be processed one at a
time, and each working dictionary has one of the polynomial support
bounds just proved; working memory is therefore polynomial as well.

An explicit cap-failure output uses \(n+(C+1)t\) bits for its
words.  A trace-failure fibre description has at most \(s\)
private masks, in addition to its base word and support point.
An indicator with at most \(R\) terms uses
\(O((n+1)R)\) bits.  These costs are included in the displayed
estimates.  All arguments permit \(n=0\) and \(t=0\): the
corresponding cube is a singleton, with the empty word as its only
possible witness.  For \(F=0\), both algorithms return indicator
one and the all-zero primary word when a word is requested.
\end{proof}

\begin{remark}[Degree bounds]
\label{rem:trace-cap-degrees}
The sparse estimates also control the degrees of every polynomial
constructed above.  A character is a squarefree monomial in the
sign coordinates, with the relations \(X_i^2=Z_j^2=1\).
Define its Walsh degree to be the Hamming weight of its mask, and
the degree of a nonzero dictionary to be the largest such weight.
Set
\[
 \delta_x=\max_{(\alpha,\beta)\in S}|\alpha|,
 \qquad \delta=\max_{(\alpha,\beta)\in S}
                 (|\alpha|+|\beta|),
\]
with both maxima taken as zero if \(S\) is empty.  Exclusive-or
can only decrease weight relative to the sum of the weights.
Restrictions do not increase weight.  Thus the support and degree
bounds are as follows; a zero dictionary automatically satisfies
each upper bound.
\[
\begin{array}{c|c|c}
 \text{polynomial}&\text{number of terms at most}&
                    \text{Walsh degree at most}\\ \hline
 D=F^2&s^2&\min(m,2\delta)\\
 T&s^2&\min(n,2\delta_x)\\
 E_{\mathrm{tr}}&1+s^4&\min(n,4\delta_x)\\
 B_{\mathrm{tr}}&s+s^5&\min(m,\delta+4\delta_x)\\
 A_A\ (|A|=C+1)&s^{C+1}&\min(n,(C+1)\delta_x)\\
 E_C\ \text{on cap success}&R_C&\min(n,2C\delta_x)
\end{array}
\]
For \(F=0\), the cap indicator is instead the one-term constant
\(1\).  The respective degrees in the input coefficients are
bounded by \(2,2,4,5,C+1,2C\).  These are bounds before any
coefficient cancellations and do not rely on treating \(C\) as
smaller than the characteristic.
\end{remark}

\begin{remark}[Explicit words and compressed dimensions]
\label{rem:trace-cap-output-dimensions}
If an empty sparse list and its dimensions are encoded only by
binary integers, the ambient dimensions need not be bounded by that
encoding length.  For example, take \(F=0\), \(t=0\), and
\(n=2^r\).  Such a compressed input has length \(O(r)\), but
writing the base word requested on trace success takes at least
\(2^r\) output steps.  Thus an explicit-word running time must
count the ambient lengths, or allow compressed witness output.
The proof gives polynomial time in \(L+n+t\) without any
convention about compressed dimension headers, and polynomial time
in \(L\) under the explicit-coordinate convention used in the
proposition.  For a nonempty sparse list with full joint masks,
\(n+t\le L\) already follows from the first mask. 
\end{remark}

\section{Fixed height predicates}
\label{sec:heights}

Kawakami, Takamatsu and Yoshikawa prove that every finite height occurs
over an algebraically closed field, using a separated-variable family, the
closed height strata and a nonzero multinomial coefficient
\cite[Convention~4.15 and Theorem~4.18, pp.~25--28]{C6KawakamiTakamatsuYoshikawaII2025};
their companion paper gives explicit even heights over \(\mathbb F_2\)
\cite[Example~6.7, pp.~42--45]{C6KawakamiTakamatsuYoshikawaI2025}.
Every finite height occurs on an explicit smooth Calabi--Yau hypersurface
over \(\mathbb F_p\) \cite[Theorem~A]{Hex261200470}; the exact-height
reductions below use the coefficient forms of that construction
(Proposition~\ref{c6height:seeds}). The formal-cohomological input is
stated with its integral coefficient normalization.

Let \(F\in\mathbb F_p[x_1,\ldots,x_d]\), \(d\geq3\),
be homogeneous of degree \(d\), and suppose that
\(X=V(F)\subset\mathbb P^{d-1}\) is smooth and geometrically
integral. Put \(n=d-2\). The top Artin--Mazur group is
\[
 \Phi_X(A)=\ker\bigl(H^n(X_A,\mathbb G_m)
                 \longrightarrow H^n(X,\mathbb G_m)\bigr)
\]
on local Artin \(\mathbb F_p\)-algebras with residue field
\(\mathbb F_p\). Here \(X_A\) is the constant base change.
We use étale cohomology in this definition. For principal units
the Zariski and étale descriptions agree: filter the nilpotent
ideal of \(A\), and use the quasi-coherent additive quotients
\(1+J\simeq J\) at every square-zero step.
The group is a one-dimensional commutative smooth formal group.
Its height is \(h\) when the first nonzero term of \([p](T)\)
has degree \(p^h\), and is infinity when \([p](T)=0\).

\begin{lemma}[Integral coefficients detect height]
\label{c6height:coefficients}
Choose any homogeneous \(p\)-primitive integral lift
\(\widetilde F\) of \(F\), and set
\[
 B_m=[(x_1\cdots x_d)^{m-1}]\widetilde F^{m-1}
 \qquad(m\geq1).
\]
For every \(r\geq1\),
\[
 h(X)\geq r\quad\Longleftrightarrow\quad
 p^j\mid B_{p^j}\quad(1\leq j<r).
\]
Under these equivalent conditions,
\(p^{r-1}\mid B_{p^r}\), and height is exactly \(r\)
if and only if \(p^r\nmid B_{p^r}\).
In particular,
\[
 h(X)=1\quad\Longleftrightarrow\quad
 [(x_1\cdots x_d)^{p-1}]F^{p-1}\ne0.
\]
All these tests are independent of the chosen lift.
\end{lemma}

\begin{proof}
Stienstra's complete-intersection construction supplies a
coordinate for the formal group over \(R=\mathbb Z_{(p)}\)
with logarithm
\[
 L(T)=\sum_{m\geq1}\frac{B_m}{m}T^m.
\]
This is Theorem~1 and its explicit logarithm computation
\cite[pp.~907--919, especially Theorem~1 and Sections~3--4]
{C6Stienstra1987}. Its complete-intersection and flatness
hypotheses apply here. Indeed, \(\widetilde F\) is a regular
element of the polynomial ring over \(R\); if
\(pA=\widetilde F B\), reduction modulo \(p\) in the
polynomial domain gives \(B=pB_1\), hence
\(A=\widetilde F B_1\). Thus the quotient is \(p\)-torsion
free and flat over \(R\). The one-dimensional coordinate
index in that theorem is \((1,\ldots,1)\). Its construction
commutes with reduction and identifies the reduction with
\(\Phi_X\); this also establishes the formal-group assertion
above, including dimension \(n=1\).

For completeness, the deduction from this logarithm uses no
change to a \(p\)-typical coordinate. Write
\[
 L(T)=T+\sum_{m\geq2}\ell_mT^m,
 \qquad g(T)=[p](T)=pT+\sum_{m\geq2}\gamma_mT^m.
\]
The identity \(L(g(T))=pL(T)\) gives
\begin{equation}\label{c6height:log-recursion}
 (p-p^m)\ell_m
 =\gamma_m+\sum_{i=2}^{m-1}\ell_i[T^m]g(T)^i.
\end{equation}
If the reduction of \(g\) vanishes in degrees below
\(q=p^r\), every coefficient of \(g\) in these degrees
is divisible by \(p\). Induction in \(m<q\) in
\eqref{c6height:log-recursion} then gives \(\ell_m\in R\):
each coefficient of \(g^i\) in degree \(m\) lies in
\(p^iR\), and \(p-p^m\) is \(p\) times a unit.
At \(m=q\), the coefficients of \(g\) entering \(g^i\),
\(i\geq2\), still have degree less than \(q\). Consequently
\[
 p\ell_q\in R,\qquad
 p\ell_q\equiv\gamma_q\pmod p.
\]
Since \(\ell_q=B_q/p^r\), these are exactly the asserted
divisibility and nonvanishing conclusions at stage \(r\).

The first nonzero term of a homomorphism of one-dimensional
formal groups in characteristic \(p\), with zero derivative,
has degree a power of \(p\). Indeed, its lowest homogeneous
identity says \((U+V)^m=U^m+V^m\); the binomial coefficients,
or the base-\(p\) expansion of this identity, force
\(m=p^a\). Induction over these possible degrees proves
the equivalences, including infinite height. They describe the
reduced formal group, and hence are independent of the lift.
\end{proof}

When every \(B_t\) with \(2\leq t<p^h\) vanishes and
\(v_p(B_{p^h})=h-1\), the conclusion that the height is \(h\) is
\cite[Proposition~2.1 and Lemma~2.2]{Hex261200470}; the lemma above does
not need that vanishing.

\begin{lemma}[Preserving a finite string of integral coefficients]
\label{c6height:replicas}
Use the integral formula for \(F_G\) in
Proposition~\ref{c6count:stabilization}. Then
\[
 B_t(F_G)=B_t(G)\qquad(t-1<Q(Q+1)).
\]
At the next integer the exact correction is
\[
 B_{Q(Q+1)+1}(F_G)=B_{Q(Q+1)+1}(G)
 +(-1)^{Q+1}\frac{(Q(Q+1))!}{(Q+1)!(Q-1)!(Q!)^{Q-1}}.
\]
For any integral degree-\(u\) form \(H\) in \(u\) variables,
\[
 B_{p^j}(H)\equiv
 B_p(H)^{1+p+\cdots+p^{j-1}}\pmod p.
\]
For the tagged incidence polynomial of
Theorem~\ref{c6count:main}, let \(P\) have degree \(b\)
in its \(b\) incidence variables, let \(Z\) be their
product, and let \([Z]P=S\). Put
\[
 k_j=\frac{p^j-1}{p-1},\quad
 A_j=[Z^{k_j}]P^{k_j},\quad
 C_j=(-1)^{k_j}\frac{(p^j-1)!}{(k_j!)^{p-1}}.
\]
For its tagged polynomial \(G_\Phi\), one has
\[
 B_{p^j}(G_\Phi)=C_jA_j,
 \qquad v_p(C_j)=0,
 \qquad C_j\equiv1\pmod p,
 \qquad A_j\equiv S^j\pmod p.
\]
Coefficients multiply for products in disjoint variable sets.
\end{lemma}

\begin{proof}
For \(t\leq Q\) the first identity is \cite[Proposition~3.1]{Hex261200470};
the following argument gives the sharp range.
For a diagonal term of \(F_G^r\), let \(k,a,b\) count
factors from \(yzA_G,y^{Q+1},-x_1z^Q\), respectively. The
\(y,z\) equations give
\[
 k+(Q+1)a=r=k+Qb.
\]
Coprimality forces \(a=Qe,b=(Q+1)e\) and
\(k=r-Q(Q+1)e\), with \(e\geq0\). If \(r<Q(Q+1)\),
then \(e=0\), so all factors come from \(yzA_G\). A padding
variable then forces every factor of \(A_G\) to use its padded
\(G\) summand. This proves the integral identity, with coefficient one.
At \(r=Q(Q+1)\), the sole extra case has \(e=1,k=0\).
It uses \(Q-1\) copies of \(x_1^{Q+1}\), and \(Q\) copies
of every other \(x_i^{Q+1}\). The multinomial coefficient and
the sign from its \(Q+1\) negative factors are exactly the displayed
nonzero correction. The integral preservation range is therefore sharp.

For the congruence, reduce the coefficients of \(H\) modulo \(p\)
and expand
\[
 H^{p^j-1}=\prod_{a=0}^{j-1}(H^{p-1})^{p^a}.
\]
A contributing exponent vector from the first factor is coordinatewise
\(p-1\) modulo \(p\), is nonnegative, and has total degree
\(u(p-1)\). It must therefore be \((p-1,\ldots,p-1)\).
Subtract this vector and divide the remaining target by \(p\);
iteration forces the same choice at every level. The coefficient is
the product of the corresponding Frobenius powers of \(B_p(H)\),
which is the stated congruence.

In \(G_\Phi^{p^j-1}\), each of the \(p-1\) tag
exponents must equal \(p^j-1\), so each tagged summand is
selected \(k_j\) times. The tags other than the first
contribute \(Z^{(p-2)k_j}\); the remaining coefficient is
\([Z^{k_j}]P^{k_j}\), with multinomial factor \(C_j\).
Legendre's factorial formula, as proved in
\cite[Section~2, equations~(2.2)--(2.3)]{C6Granville1997}, gives
\[
 v_p((p^j-1)!)=k_j-j
 =(p-1)v_p(k_j!),
\]
so this factor is a unit. The multinomial digit formula gives
the residue \(((p-1)!)^j=(-1)^j\) before the sign.
For odd \(p\), \(k_j\equiv j\pmod2\); for \(p=2\)
the sign is immaterial. Thus \(C_j\equiv1\).

In characteristic \(p\),
\[
 P^{k_j}=\prod_{a=0}^{j-1}P(w_1^{p^a},\ldots,w_b^{p^a}).
\]
To obtain exponent \(k_j\) in every variable, the exponent
vector from the first factor is congruent to \((1,\ldots,1)\)
modulo \(p\). It is nonnegative and has total degree \(b\),
so it must be exactly \((1,\ldots,1)\). Divide the remaining
exponents by \(p\) and repeat. This proves \(A_j\equiv S^j\)
without imposing an individual degree bound on the monomials
of \(P\). Disjoint variable sets give the last assertion
directly from coefficient extraction.
\end{proof}

\begin{proposition}[Coefficient forms of every finite height]
\label{c6height:seeds}
For every prime \(p\) and integer \(h\geq1\) there is an explicit
integral homogeneous form \(H\) of degree \(e\) in \(e\) variables whose
coefficients \(\beta_j=B_{p^j}(H)\) satisfy
\[
 p^j\mid\beta_j\quad(1\leq j<h),\qquad v_p(\beta_h)=h-1.
\]
For \(h\geq2\) one may take the form \(G_{p,h}\) of
\cite[Proposition~4.2]{Hex261200470}, with \(e=p^h-1\); it has
\(B_t(G_{p,h})=0\) for \(2\leq t<p^h\). For \(h=1\) one may take
\(x_1^{p-1}+\cdots+x_{p-1}^{p-1}\), with \(e=p-1\) and
\(\beta_1=(p-1)!\) \cite[Section~5]{Hex261200470}. Stabilizing either
form with \(Q=p^h+p\) gives an explicit smooth geometrically integral
hypersurface over \(\mathbb F_p\) of degree \(p^h+p+1\), with trivial
canonical bundle and height exactly \(h\) \cite[Theorem~A]{Hex261200470}.
\end{proposition}

\begin{lemma}[Counting the necessary circuit coefficients]
\label{c6height:coefficient-witnesses}
Fix \(p\) and \(J\). From a promised circuit equation as
above, one constructs in deterministic polynomial time a
homogeneous \(p\)-primitive integer lift with nonnegative
coefficients for which each function
\[
 B_{p^j}(\widetilde F),\qquad1\leq j\leq J,
\]
is a \(\#\mathrm P\) function of the input circuit.
\end{lemma}

\begin{proof}
The coordinate list is explicit, so \(d\) is bounded by the
written length. Homogenize every gate through degree \(d\),
discarding larger components; multiplication uses the convolution
of the degree components. There are polynomially many such gates.
Evaluate every degree-zero component in \(\mathbb F_p\) and
replace it by its integer representative in \(\{0,\ldots,p-1\}\).
Replace subtraction by addition of \(p-1\) times the subtracted
component, and lift all remaining scalars to the same set of
nonnegative representatives. The degree-\(d\) component is an
integer lift with nonnegative coefficients. It is \(p\)-primitive
because its reduction is the nonzero promised equation.

A coefficient of a nonnegative arithmetic circuit counts parse
trees: at an addition gate choose one summand; at multiplication
choose both factors; a scalar \(c\) has exactly \(c\) choices;
variable leaves record their exponent vector. Reject parses
whose exponent vector is not the prescribed one. For a
homogeneous degree-\(D\) output, each nonzero parse has exactly
\(D\) variable leaves. There are at most \(D-1\) branching
nodes with two positive-degree children. Between these nodes,
positive-degree paths have at most the circuit's gate count
in length, and degree-zero siblings are already scalar leaves.
The parse and its scalar choices therefore have polynomial
length in \(D\) and the circuit size. This last folding step
is essential: a repeated-squaring circuit consisting entirely
of integer constants is not left for the verifier to unfold.

For the \((p^j-1)\)-st power of the lifted circuit,
\(D=d(p^j-1)\) is polynomial in the input length when
\(p,J\) are fixed. Fixed-length, uniquely padded parse
encodings give exactly the coefficient as the number of
accepting witnesses. This establishes each \(\#\mathrm P\)
claim without expanding the full polynomial.
\end{proof}

\begin{lemma}[Fixed divisibility predicates are modular counts]
\label{c6height:digits}
If \(f\) is a \(\#\mathrm P\) function and \(a\geq1\)
is fixed, a \(\#\mathrm P\) function can have residue one
when \(p^a\mid f\), and residue zero otherwise.
Finite fixed conjunctions, and complements of these predicates,
likewise have such modular counting witnesses.
\end{lemma}

\begin{proof}
For fixed \(k\), the function \(\binom{f}{k}\) counts
strictly increasing \(k\)-tuples of distinct accepting
witnesses, so belongs to \(\#\mathrm P\). The coefficient
identity \((1+T)^f=\prod_b(1+T^{p^b})^{f_b}\) modulo
\(p\), where \(f_b\) are the base-\(p\) digits, shows
\(\binom{f}{p^b}\equiv f_b\pmod p\). Therefore
\[
 \Delta_a(f)=\prod_{b=0}^{a-1}
 \left(1+(p-1)\binom{f}{p^b}^{p-1}\right)
\]
is a \(\#\mathrm P\) function with the required residue.
All coefficients and exponents here are fixed nonnegative
integers, so sums and products are realized by disjoint unions
and tuples of accepting witnesses. A product gives conjunction;
\(1+(p-1)\Delta_a(f)\) gives the complementary residue.
\end{proof}

\begin{theorem}[Fixed height predicates]
\label{c6height:complexity}
Fix a prime \(p\). On division-free circuit equations promised
to define smooth geometrically integral anticanonical
hypersurfaces of positive dimension, allowing the dimension
to grow, each of the following is
\(\operatorname{Mod}_p\mathrm P\)-complete under deterministic
polynomial-time many-one reductions:
\[
 h(X)=1;\qquad h(X)\geq r\ \ (r\geq2\text{ fixed});
 \qquad h(X)=h\ \ (h\geq1\text{ fixed and finite}).
\]
Thresholds include infinite height. Every hardness assertion
persists after any fixed lower bound on the dimension is imposed.
For the construction of Theorem~\ref{c6count:main}, height one
is equivalent to \(S\not\equiv0\pmod p\).

At fixed \(p\), fixed finite exact-height and fixed
height-threshold predicates are decidable in deterministic
polynomial time for an explicitly listed sparse equation.
At fixed \(p\) and fixed dimension, the full height of a
circuit equation, including infinity, is polynomial-time
computable. These are fixed-parameter assertions; they impose
no polynomial bound in a varying binary-encoded prime or threshold.
\end{theorem}

\begin{proof}
For membership, Lemma~\ref{c6height:coefficients} expresses
height at least \(r\) as the fixed conjunction
\[
 p^j\mid B_{p^j}\qquad(1\leq j<r).
\]
Exact height \(h\) adds \(p^h\nmid B_{p^h}\) to the
analogous prior conjunction. Lemmas
\ref{c6height:coefficient-witnesses} and~\ref{c6height:digits}
provide \(\#\mathrm P\) functions with residue one precisely
on these yes instances. They are valid modular witnesses on
the promise and do not test smoothness. For height one,
Lemma~\ref{c6height:coefficients} and
Theorem~\ref{c6count:main} also give the direct hardness
construction and the asserted equivalence.

For a fixed threshold \(r\geq2\), take \(a=r-1\) disjoint
copies of the tagged incidence polynomial \(G_\Phi\),
and stabilize their product with
\[
 Q\geq\max\{au+2,p^{r-1},D_0+1\},\qquad p\mid Q,
\]
where \(D_0\) is any prescribed fixed dimension lower bound.
Lemma~\ref{c6height:replicas} gives
\[
 B_{p^j}(F)=(C_jA_j)^a\qquad(1\leq j<r).
\]
If \(S\equiv0\pmod p\), each factor \(A_j\) is divisible
by \(p\), so these coefficients are divisible by \(p^a\),
and hence by \(p^j\). The height is at least \(r\).
If \(S\not\equiv0\), its first coefficient is a unit and
the height is one. To obtain hardness for the nonzero-count
definition of \(\operatorname{Mod}_p\mathrm P\), start
with any accepting count \(f\) and replace it by the
\(\#\mathrm P\) count \(1+(p-1)f^{p-1}\). Its residue
is zero precisely when \(f\not\equiv0\). The unique gate
encoding in Theorem~\ref{c6count:main} supplies a formula
with this exact count. Thus the reduction has the required
orientation, including at \(p=2\).

For exact height \(h\), choose the fixed form \(H\) of
Proposition~\ref{c6height:seeds}, of degree \(e\) in \(e\)
variables, with coefficients \(\beta_j\).
They satisfy
\[
 p^j\mid\beta_j\ (j<h),\qquad v_p(\beta_h)=h-1.
\]
Multiply \(H\) by \(G_\Phi\) in disjoint variables and
stabilize with
\[
 Q\geq\max\{e+u+2,p^h,D_0+1\},\qquad p\mid Q.
\]
The resulting coefficients are \(\beta_jC_jA_j\) through
\(j=h\). Thus its height is at least \(h\) in every case,
and is exactly \(h\) if and only if
\(A_h\not\equiv0\pmod p\), equivalently
\(S^h\ne0\), equivalently \(S\ne0\). Every seed and
parameter depending only on the fixed \(p,h\) is a constant
in this reduction. The least admissible multiple \(Q\) grows
polynomially with the formula size, and the final dimension
is \(Q-1\geq D_0\). This proves all hardness statements.

For a sparse equation and fixed thresholds, lift each listed
coefficient to \(\{0,\ldots,p-1\}\). The powers
\(p^j-1\) needed for the test are fixed. Enumerating ordered
tuples of listed terms, multiplying their coefficients, and
collecting exponents computes the required coefficients modulo
\(p^j\) in polynomial bit time. There is no expansion with
a varying exponent. If the ambient coordinate list is given
compactly, smoothness of a degree-\(d\geq3\) equation in
\(d\) variables forces every variable to occur: otherwise
its coordinate vertex is singular. Thus the promised input
still has at least \(d\) written coordinate occurrences.

Finally fix \(d\). A finite height satisfies the bound
\[
 h(X)\leq\dim H^{n-1}(X,\Omega_X^1)+1
\]
of van der Geer and Katsura
\cite[Section~2, Corollary~2.3]{C6VanDerGeerKatsura2003},
applied after algebraic closure, which changes neither the
height nor the coherent dimensions. Put \(M_d=\binom{2d-1}{d-1}\).
For \(n=1\), the canonical line is trivial, so
\(h^0(\Omega_X^1)=1\) and every finite height is at most two.
For \(n\geq2\), Serre duality gives
\(h^{n-1}(\Omega_X^1)=h^1(T_X)\). The normal and restricted
Euler sequences give
\[
 h^1(T_X)\leq h^0(\mathcal O_X(d))
                  +h^1(T_{\mathbb P^{d-1}}|_X),
 \qquad
 h^1(T_{\mathbb P^{d-1}}|_X)\leq h^2(\mathcal O_X).
\]
The second inequality uses \(H^1(\mathcal O_X(1))=0\),
which follows from the hypersurface line-bundle sequence for \(n\geq2\).
That same sequence gives
\[
 h^0(\mathcal O_X(d))=M_d-1,\qquad
 h^2(\mathcal O_X)=\begin{cases}1,&n=2,\\0,&n\geq3.\end{cases}
\]
Thus the explicit uniform bound
\[
 h(X)<\infty\quad\Longrightarrow\quad h(X)\leq B_d=M_d+1
\]
is valid for every \(d\geq3\).
Evaluate the circuit in the polynomial ring truncated above
total degree \(d\). For fixed \(d\) this is a fixed-dimensional
\(\mathbb F_p\)-algebra, so the complete degree-\(d\)
coefficient list is obtained in polynomial time in the circuit
length. Apply the integral tests through \(j=B_d\).
The first failed divisibility condition gives the exact height;
if none fails, the finite-height bound forces infinity.
All enumerations here have constant bounds at fixed \(p,d\),
which proves the final algorithmic assertion.
\end{proof}

\section{The complete Artin--Mazur height in polynomial space}
\label{c6heightspace:section}

The polynomial height criterion used below is due to
Kawakami, Takamatsu, and Yoshikawa
\cite[Convention~5.1 and Theorems~5.8, 5.13, and~5.16]
{C6KawakamiTakamatsuYoshikawaI2025}.
Its finite-matrix formulation is explicit in the work of
Batubara, Garzella, and Pan
\cite[Proposition~3.2, Remark~3.4, Algorithms~2--4, and Section~3.4]
{C6BatubaraGarzellaPan2025}.
Yobuko's theorem identifies the quasi-Frobenius-split height with
the Artin--Mazur height of a Calabi--Yau variety
\cite[Theorem~4.5]{C6Yobuko2019}.
The proof below includes
the finite stopping bound and the cost of accessing an entry of the
matrix without storing that matrix.

Let \(p\) be a prime and let
\(F\in\mathbb F_p[x_1,\ldots,x_d]\), \(d\geq3\), be
homogeneous of degree \(d\). Suppose
\(X=V(F)\subset\mathbb P^{d-1}\) is smooth and geometrically
connected, and put \(n=d-2\). The hypersurface sequence and
adjunction give
\[
 H^i(X,\mathcal O_X)=0\quad(0<i<n),\qquad
 \dim H^n(X,\mathcal O_X)=1,\qquad
 \omega_X\simeq\mathcal O_X.
\]
After algebraic closure, distinct components of a smooth scheme are
disjoint, because its local rings are regular domains. Thus geometric
connectedness implies geometric integrality, and \(X\) is a
Calabi--Yau variety in the convention of \cite{C6Yobuko2019}.
Its one-dimensional top Artin--Mazur formal group is
\[
 \Phi_X(A)=
 \ker\bigl(H^n_{\text{ét}}(X_A,\mathbb G_m)
          \longrightarrow
          H^n_{\text{ét}}(X,\mathbb G_m)\bigr),
\]
where \(A\) is a local Artin \(\mathbb F_p\)-algebra with residue
field \(\mathbb F_p\), and \(X_A=X\times\operatorname{Spec}A\).
The height \(h(X)\) is \(h\) when the first nonzero term of the
multiplication-by-\(p\) series has degree \(p^h\), and is infinity
when that series is zero.

\begin{lemma}[Finite Cartier description of the height]
\label{c6heightspace:criterion}
Put
\[
 D=(p-1)d,\qquad
 g=F^{p-1},\qquad
 V=\mathbb F_p[x_1,\ldots,x_d]_D,\qquad
 B=\binom{pd-1}{d-1}.
\]
Write the collected monomial expansion of \(g\) as
\(g=\sum_{|\alpha|=D}c_\alpha x^\alpha\), choose the canonical
integer representatives
\(\widehat c_\alpha\in\{0,\ldots,p-1\}\), and define
\begin{equation}\label{c6heightspace:delta}
 \Delta(g)=
 \left(
 \frac{
  \bigl(\sum_\alpha\widehat c_\alpha x^\alpha\bigr)^p
       -\sum_\alpha(\widehat c_\alpha x^\alpha)^p
 }{p}
 \right)\bmod p.
\end{equation}
The integer numerator is coefficientwise divisible by \(p\).
Define the \(\mathbb F_p\)-linear Cartier extractor by
\[
 \mathcal C(x^\nu)=
 \begin{cases}
  x^{(\nu-(p-1)\mathbf1)/p},
      &\nu_i\equiv p-1\pmod p\text{ for all }i,\\
  0,&\text{otherwise},
 \end{cases}
\]
and put
\[
 T(a)=\mathcal C(\Delta(g)a),\qquad
 \lambda(a)=[x_1^{p-1}\cdots x_d^{p-1}]a.
\]
Then \(T\) preserves the \(B\)-dimensional space \(V\), and
\begin{equation}\label{c6heightspace:height}
 h(X)=\min\{j+1:\lambda(T^jg)\ne0\},\qquad
 \min\varnothing=\infty.
\end{equation}
In particular, every finite height is at most \(B\).
\end{lemma}

\begin{proof}
Expanding the numerator of \eqref{c6heightspace:delta} removes
the contributions in which all \(p\) factors are the same monomial.
Every other multinomial coefficient is divisible by \(p\), because
its nonzero multiplicities are less than \(p\). Consequently
\begin{equation}\label{c6heightspace:delta-multiplicities}
 \Delta(g)=
 \sum_{\substack{\sum_\alpha k_\alpha=p\\0\leq k_\alpha<p}}
 \left(\frac1p\binom p{(k_\alpha)_\alpha}\bmod p\right)
 \prod_\alpha(c_\alpha x^\alpha)^{k_\alpha}.
\end{equation}
The division in this formula is in the integers, before reduction.
Changing an integer coefficient lift by a multiple of \(p\)
changes each \(p\)-th power in
\eqref{c6heightspace:delta} by a multiple of \(p^2\).
Thus the reduction is independent of these integer representatives.
This is the ordinary-monomial divided difference of
\cite[Proposition~3.2 and Remark~3.4]
{C6BatubaraGarzellaPan2025}, with the positive sign in
\eqref{c6heightspace:delta}.

In the conventions of KTY's Definition~3.4 and Remark~3.9,
ordinary monomials with prime-field coefficients are
\(p\)-monomials. Formula
\eqref{c6heightspace:delta-multiplicities} is a homogeneous
representative of \(\Delta_1(g)\), of degree \(pD\).
Theorem~5.8 and the projective passage in Theorem~5.16 of
\cite{C6KawakamiTakamatsuYoshikawaI2025} give
\[
 h_{\mathrm{qF}}(X)
 =\inf\{r\geq1:T^{r-1}(g)\notin
                    (x_1^p,\ldots,x_d^p)\}.
\]
The criterion there allows scalar multiples of the initial element.
Over the prime field these do not change whether an iterate is zero.
Equivalently, after algebraic closure the Cartier operator is
semilinear and the iterate starting at \(cg\) is multiplied by
\(c^{p^{-(r-1)}}\); a nonzero scalar still does not change the test.
All coefficients of the orbit starting at \(g\) remain in
\(\mathbb F_p\), so its coefficient roots act identically and its
extractor is exactly the one displayed above.

By KTY's Theorem~5.13 the quasi-\(F\)-split height is unchanged
by the required field extension. Yobuko's Theorem~4.5 applies to
the resulting Calabi--Yau variety and identifies this height with
the Artin--Mazur height. Extension of the formal group preserves
the first nonzero coefficient of its \(p\)-series. Hence the
criterion computes precisely the height \(h(X)\) over
\(\mathbb F_p\), including the infinite case.

One can also check explicitly that grouping monomials with equal
exponent residues modulo \(p\) cannot change the first successful
test. Such grouping changes \(\Delta(g)\) by a \(p\)-th-power
polynomial \(H^p\): within a residue class the monomials have
the form \(x^r u_i^p\), and the difference of the two divided
differences is the \(p\)-th power of the corresponding expression
in the \(u_i\). For \(a\in V\),
\[
 \mathcal C(a)=\lambda(a),\qquad
 \mathcal C(H^pa)=H\lambda(a).
\]
Thus the two operators differ by \(a\mapsto H\lambda(a)\).
Their orbits starting at \(g\) agree until the first nonzero
target scalar, or agree forever if every target scalar is zero.
This verifies the representative convention directly.

For \(a\in V\), the input to \(\mathcal C\) has degree
\[
 pD+D=(p^2-1)d.
\]
A surviving monomial loses \(d(p-1)\) in total degree and is
then divided in degree by \(p\). Its resulting degree is
\[
 \frac{(p^2-1)d-d(p-1)}p=(p-1)d=D.
\]
Therefore \(T\) is an ordinary \(\mathbb F_p\)-linear endomorphism
of \(V\). The monomial count gives
\[
 \dim V=\binom{D+d-1}{d-1}=\binom{pd-1}{d-1}=B.
\]
This degree-preserving matrix description is the one in
\cite[Section~3.4 and Algorithm~4]{C6BatubaraGarzellaPan2025}.
A monomial of degree \(D=d(p-1)\) is outside
\((x_1^p,\ldots,x_d^p)\) exactly when every exponent is at
most \(p-1\). Their sum then forces every exponent to equal
\(p-1\). Thus the criterion is
\eqref{c6heightspace:height}.

Let \(A\) be the matrix of \(T\), and \(v\) the coefficient
vector of \(g\). Cayley--Hamilton gives a recurrence of order
at most \(B\) for the scalar sequence
\[
 s_j=\lambda A^jv,\qquad j\geq0.
\]
If \(s_0,\ldots,s_{B-1}\) all vanish, that recurrence makes
every subsequent term vanish. Otherwise the least nonzero term
has index at most \(B-1\). Formula
\eqref{c6heightspace:height} proves both the stated finite-height
bound and the stopping rule. No characteristic polynomial needs
to be computed by the algorithm.
\end{proof}

\begin{theorem}[Complete height in polynomial space]
\label{c6heightspace:space}
Fix \(p\). Let \(L\) be the complete bit length of a
division-free arithmetic circuit over \(\mathbb F_p\), with
addition, subtraction and multiplication gates, whose declared
variable count \(d\) and all indices are encoded in binary.
Promise that the circuit computes a homogeneous degree-\(d\)
equation in \(d\geq3\) variables defining a smooth geometrically
connected projective hypersurface.

There is a deterministic algorithm which outputs its finite
Artin--Mazur height in binary, or outputs infinity, using
\[
 O_p\bigl(L^2\log(L+2)\bigr)
\]
working bits. Every finite height is at most
\[
 B=\binom{pd-1}{d-1}.
\]
The algorithm halts on all syntactically valid inputs and may
have arbitrary output outside the promise. Infinite-height
decision, finite-height decision, exact-height queries and
threshold queries with a binary-encoded queried height belong
to polynomial space.
\end{theorem}

\begin{proof}
\emph{The binary variable count.}
Every declared variable occurs in the computed polynomial on a
promised input. If \(x_i\) were absent, the coordinate vertex
with \(x_i=1\) and all other coordinates zero would lie on \(X\).
In its affine chart the equation would have degree \(d\geq3\)
in the other coordinates, with zero linear part, making that
vertex singular. Consequently each of the \(d\) variables must
occur in an input variable gate. Each such occurrence costs at
least one written bit, so
\begin{equation}\label{c6heightspace:guard}
 d\leq L
\end{equation}
on the promise.

The algorithm first compares the binary declaration with \(3\)
and \(L\), and outputs infinity if \(d<3\) or \(d>L\).
This comparison uses only the written bits of \(d\), before
allocating any vector with \(d\) entries. It excludes no promised
input and prevents an exponentially large declared dimension
from causing an allocation outside the claimed bound.

Set \(D=(p-1)d\). Since
\begin{equation}\label{c6heightspace:logB}
 B=\binom{pd-1}{d-1}\leq2^{pd-1},
 \qquad \log_2(B+1)=O_p(d),
\end{equation}
the value of \(B\) and a counter up to \(B\) have \(O_p(d)\)
bits. The binomial coefficient can be computed by its successive
exact-division recurrence. Intermediate products before a
division are at most \(B(pd-1)\), so elementary binary arithmetic
also uses \(O_p(d)\) auxiliary bits.

\emph{A circuit coefficient oracle.}
Let \(C_t\) denote the polynomial at gate \(t\), and let
\(\eta\) be a nonnegative exponent vector with coordinates
bounded by \(O_p(d)\). Compute
\[
 \operatorname{coef}(t,\eta)=[x^\eta]C_t\in\mathbb F_p
\]
recursively. Constant and variable gates are immediate.
Addition and subtraction use the corresponding operations on
the two child coefficients. At a multiplication gate with
children \(a,b\), use
\begin{equation}\label{c6heightspace:convolution}
 \operatorname{coef}(t,\eta)
 =\sum_{0\leq\beta\leq\eta}
   \operatorname{coef}(a,\beta)
   \operatorname{coef}(b,\eta-\beta),
\end{equation}
where the inequality is coordinatewise. Evaluate the two
factors and the summands sequentially.

This identity is exact without a homogeneity or formal-degree
bound on intermediate gates. Division-free polynomial circuits
have no negative exponents; no contribution to \(x^\eta\) at
a product can use an exponent outside the indicated box.
Large formal degrees and cancellations at intermediate gates
therefore do not require storing large polynomials.

A recursion frame stores a gate handle, a fixed number of
exponent vectors, the current convolution vector, a phase and
a fixed number of field elements. Gate handles can be input
positions of \(O(\log(L+2))\) bits; an input scan finds their
predecessors when necessary. Each exponent vector uses
\(O_p(d\log(d+2))\) bits. An acyclic circuit has at most
\(O(L)\) active gate frames. Recomputing a shared subcircuit
uses time rather than a table of saved values. The oracle
therefore uses
\begin{equation}\label{c6heightspace:coefspace}
 S_{\mathrm{coef}}
 =O_p\bigl(Ld\log(d+2)+L\log(L+2)\bigr)
\end{equation}
working bits.

Appending a constant number, at fixed \(p\), of virtual
multiplication gates computes \(F^{p-1}\), so
\eqref{c6heightspace:coefspace} computes any of its
degree-\(D\) coefficients. On an input outside the homogeneity
promise, define \(g\) for all subsequent steps to mean the
degree-\(D\) homogeneous component of \(F^{p-1}\).
The oracle obtains those coefficients directly; no explicit
homogenization or expansion is needed.

\emph{Implicit basis and matrix entries.}
Fix a lexicographic enumeration of the weak compositions of
\(D\) into \(d\) parts. This is the degree-\(D\) monomial
basis of \(V\). A basis element is stored by its binary rank,
using \(O_p(d)\) bits by \eqref{c6heightspace:logB}.
To decode a rank, enumerate the weak compositions and count
until that rank is reached. The counter and exponent vector
use \(O_p(d\log(d+2))\) bits, regardless of the time taken.
No basis table is stored.

Let \(A\) be the matrix from Lemma~\ref{c6heightspace:criterion}.
For row exponent \(\alpha\) and column exponent \(\beta\),
the extractor gives the exact formula
\begin{equation}\label{c6heightspace:entry}
 A_{\alpha\beta}
 =[x^\gamma]\Delta(g),\qquad
 \gamma=p\alpha+(p-1)\mathbf1-\beta.
\end{equation}
Return zero if a coordinate of \(\gamma\) is negative.
Otherwise \(|\gamma|=pD\) and every coordinate is \(O_p(d)\).

Compute \eqref{c6heightspace:entry} from
\eqref{c6heightspace:delta-multiplicities} by enumerating the
weakly increasing \(p\)-tuples of basis ranks. Skip tuples in
which all ranks coincide. Suppose that a remaining tuple has
distinct exponents \(\alpha_1,\ldots,\alpha_r\), with
multiplicities \(k_1,\ldots,k_r\). Its contribution is zero
unless \(\sum_i k_i\alpha_i=\gamma\); otherwise it is
\begin{equation}\label{c6heightspace:tuple}
 \left(\frac{p!}{p\,k_1!\cdots k_r!}\bmod p\right)
 \prod_{i=1}^{r}c_{\alpha_i}^{\,k_i}.
\end{equation}
Every \(k_i<p\), so the quotient in parentheses is an integer.
At fixed \(p\) it is a fixed-size constant. Weakly increasing
tuples count each multiplicity pattern exactly once. Each
coefficient \(c_{\alpha_i}\) comes from the collected
polynomial \(g\), via \eqref{c6heightspace:coefspace};
parse-tree multiplicities are never used as coefficients.

The tuple uses only \(p\) binary ranks, a fixed number of
exponent vectors and constant-size field accumulators.
Reusing the coefficient workspace between calls proves
\begin{equation}\label{c6heightspace:entryspace}
 S_{\mathrm{entry}}
 =S_{\mathrm{coef}}+O_p(d\log(d+2)).
\end{equation}
The same bound gives any initial coordinate
\(v_\beta=c_\beta\). Neither \(g\), \(\Delta(g)\), \(v\)
nor \(A\) is stored as a complete polynomial, vector or matrix.

\emph{Balanced matrix powering.}
For basis ranks \(a,b\) and \(0\leq e<B\), compute
\[
 P(e,a,b)=(A^e)_{ab}
\]
by
\[
 P(0,a,b)=\delta_{ab},\qquad P(1,a,b)=A_{ab}.
\]
For \(e\geq2\), put \(r=\lfloor e/2\rfloor\) and use
\begin{equation}\label{c6heightspace:power}
 P(e,a,b)=\sum_{c=1}^{B}
           P(r,a,c)\,P(e-r,c,b).
\end{equation}
This is matrix multiplication. Evaluate both factors and all
summands sequentially, retaining only the first returned field
value while evaluating the second.

The recursion depth is \(O(\log(e+1))=O_p(d)\).
Each suspended frame stores binary \(e,a,b,c\), a phase,
and a fixed number of field residues. It uses \(O_p(d)\)
bits. The complete matrix-power stack therefore uses
\begin{equation}\label{c6heightspace:powerstack}
 O_p(d^2)
\end{equation}
bits. Basis ranks are decoded only at an entry-oracle leaf,
in its reusable workspace. No suspended frame retains a full
decoded exponent vector or the entry oracle's recursion stack.
The costs \eqref{c6heightspace:entryspace} and
\eqref{c6heightspace:powerstack} are consequently added,
not multiplied.

Let \(\tau\) be the basis rank of
\((p-1,\ldots,p-1)\). For \(j=0,\ldots,B-1\), compute
\begin{equation}\label{c6heightspace:scalar}
 s_j=\sum_{b=1}^{B}P(j,\tau,b)\,v_b.
\end{equation}
An outer binary counter and a field accumulator suffice.
At the first nonzero value output \(j+1\) in binary.
If all \(B\) values vanish, output infinity.
Lemma~\ref{c6heightspace:criterion} proves correctness on
every promised input.

\emph{Working bits and total halting.}
All simultaneously live workspace is bounded by
\[
 O_p\bigl(
  Ld\log(d+2)+L\log(L+2)+d^2+d\log(d+2)
 \bigr).
\]
Using \eqref{c6heightspace:guard} gives
\[
 O_p\bigl(L^2\log(L+2)\bigr).
\]
This includes binary binomial arithmetic, the gate recursion,
the complete matrix-power stack, monomial decoding, all tuple
and convolution enumerators, the entry oracle, and the outer
height loop. The finite answer itself has \(O_p(d)\) bits and
fits within this bound even if retained on the work tape
before output.

Every loop has an explicit finite endpoint. Circuit recursion
strictly follows an acyclic graph, and each nontrivial call in
\eqref{c6heightspace:power} has a smaller exponent. The
degree-\(D\) component convention defines a finite vector
and matrix on every unguarded syntactically valid input,
including an inhomogeneous or zero output polynomial.
The algorithm therefore halts even when the equation is
singular, disconnected, of the wrong degree or otherwise
outside the promise. It never needs to recognize the
geometric promise.

For a decision query, run the same algorithm and compare its
binary output with the binary queried height, ordering infinity
above every finite threshold. Comparison uses space polynomial
in the combined written circuit and query length; no conversion
of the query to unary is needed. The tests for finite or infinite
height simply inspect which output type occurs. These are total
polynomial-space algorithms with the stated promise.
\end{proof}

\section{Two quintics with indistinguishable low-precision counts}
\label{sec:quintic-count-precision}

Stienstra's coefficient formula gives the logarithm of the
Artin--Mazur formal group of a complete intersection
\cite[Theorem~1, p.~907; base change on p.~908]{C6Stienstra1987}.
For a quintic in five variables this is the one-dimensional
logarithm with coefficients
\[
 \ell(T)=\sum_{m\geq1}\frac{B_m}{m}T^m,\qquad
 B_m=[(abcst)^{m-1}]\widetilde F^{\,m-1}.
\]
The coefficient divisibility criterion of
Lemma~\ref{c6height:coefficients} turns these integral
coefficients into height tests. The following explicit example shows that
point counts at the indicated precision do not determine whether the
height is two.

\begin{proposition}[Different formal heights with the same indicated count data]
\label{prop:quintic-count-precision}\label{c6quintic:point-precision}
Over \(\mathbb F_2\), put
\[
 A_0=a^3,\qquad A_1=a^3+b^3+c^3,
\]
\[
 F_i=stA_i+s^5+a^5+b^5+c^5+at^4,\qquad
 X_i=V(F_i)\subseteq\mathbb P^4_{[a:b:c:s:t]}.
\]
Both hypersurfaces are smooth and geometrically integral.
Their Artin--Mazur formal-group heights satisfy
\[
 h(X_0)\geq3,\qquad h(X_1)=2,
\]
where the first inequality allows infinite height.
Their point counts are
\[
 \begin{array}{c|cc}
   &\mathbb F_2&\mathbb F_4\\ \hline
 X_0&15&85\\
 X_1&15&89
 \end{array}.
\]
Thus the exact first counts, together with the second counts
modulo four, do not determine whether the height is two.
\end{proposition}

\begin{proof}
\emph{Geometric smoothness and integrality.}
In characteristic two,
\[
 (F_i)_s=tA_i+s^4,\qquad (F_i)_t=sA_i,
 \qquad s(F_i)_s-t(F_i)_t=s^5.
\]
At a common geometric zero of all partial derivatives, the last
identity gives \(s=0\). The derivatives with respect to the other
three variables then become
\[
 (F_i)_a=a^4+t^4,\qquad (F_i)_b=b^4,\qquad (F_i)_c=c^4.
\]
Hence \(b=c=0\) and \(a=t\). At such a point \(A_i=a^3\), and
\((F_i)_s=ta^3=t^4=0\), so every coordinate is zero.
There is no common zero of the partial derivatives in projective
space over the algebraic closure, proving smoothness.

If \(F_i\) factored over the algebraic closure as a product of two
positive-degree forms, those factors would have a common
projective zero: their homogeneous ideal has height at most two
in a polynomial ring with five variables. At that common zero
all derivatives of the product vanish. This contradicts
smoothness, including the case of repeated factors.
Thus \(X_i\) is geometrically integral.
Its degree is five and its dimension is three. The hypersurface
exact sequence gives
\[
 H^1(X_i,\mathcal O_{X_i})=H^2(X_i,\mathcal O_{X_i})=0,\qquad
 \dim H^3(X_i,\mathcal O_{X_i})=1.
\]
These are smooth anticanonical hypersurfaces to which the
one-dimensional formal-group criterion applies.

\emph{The two integral coefficients.}
Use the displayed equations with integer coefficients zero or one
as \(2\)-primitive integral lifts. They are primitive over
\(\mathbb Z\), so their hypersurface quotients have no
\(\mathbb Z\)-torsion; this also provides the flat integral
setting in Stienstra's theorem. Define
\[
 B_m^{(i)}=[(abcst)^{m-1}]\widetilde F_i^{\,m-1}.
\]
Neither equation has an \(abcst\) term, and therefore
\[
 B_2^{(0)}=B_2^{(1)}=0.
\]
For \(B_4^{(i)}\), the target exponent on each coordinate is three.
A pure fifth power cannot occur in a contributing product.
The term \(at^4\) cannot occur either, since its \(t\)-exponent
already exceeds three. Only the terms \(sta^3,stb^3,stc^3\)
can contribute.
For \(i=0\), the latter two terms are absent, and no product of
three terms has the required exponent vector. For \(i=1\),
exactly one copy of each term is required; the number of ordered
choices is \(3!=6\). Thus
\[
 B_4^{(0)}=0,\qquad B_4^{(1)}=6.
\]
The coefficient criterion says that height at least three is
equivalent to \(2\mid B_2\) and \(4\mid B_4\); under
\(2\mid B_2\), height two is equivalent to \(4\nmid B_4\).
It follows that \(h(X_0)\geq3\) and \(h(X_1)=2\).
No assertion about the finiteness of \(h(X_0)\) is needed.

\emph{Exact point counting.}
Let \(q\in\{2,4\}\). For every \(x\in\mathbb F_q\),
\[
 x^4=x,\qquad x^5=x^2,\qquad
 x^3=
 \begin{cases}
  0,&x=0,\\
  1,&x\ne0.
 \end{cases}
\]
For fixed \((a,b,c,s)\), the equation is consequently linear in \(t\):
\[
 F_i=(sA_i+a)t+(s+a+b+c)^2.
\]
Let \(Z_i(q)\) be the number of quadruples with zero slope
\(sA_i+a=0\), and let \(D_i(q)\) be the number with both zero slope
and zero offset. A nonzero slope gives one solution for \(t\);
a zero slope gives either zero or \(q\) solutions.
The number of points on the affine cone is therefore
\begin{equation}
\label{eq:quintic-cone-count}
 C_i(q)=q^4-Z_i(q)+qD_i(q).
\end{equation}

For \(i=0\), the choice \(a=0\) gives \(q^3\) zero slopes.
Its offset vanishes precisely when \(s=b+c\), giving \(q^2\)
quadruples. If \(a\ne0\), then \(A_0=1\), and zero slope requires
\(s=a\). There are \((q-1)q^2\) choices. The offset then
vanishes precisely when \(b=c\), giving \((q-1)q\) choices.
Hence
\[
 Z_0(q)=q^3+(q-1)q^2,\qquad
 D_0(q)=q^2+(q-1)q.
\]

For \(i=1\), \(A_1\) is the parity of the number of nonzero
coordinates among \(a,b,c\). If this parity is zero, a zero
slope requires \(a=0\). The coordinates \(b,c\) are either both
zero or both nonzero, giving \(1+(q-1)^2\) choices, and \(s\)
is arbitrary. The offset determines the unique value \(s=b+c\).
If the parity is one, a zero slope requires \(s=a\). The number
of triples of odd support is
\(3(q-1)+(q-1)^3\). Among them, the offset vanishes exactly
when \(b=c\), which forces \(a\ne0\) and gives \((q-1)q\) choices.
Therefore
\[
 \begin{aligned}
 Z_1(q)&=q\bigl(1+(q-1)^2\bigr)+3(q-1)+(q-1)^3,\\
 D_1(q)&=1+(q-1)^2+(q-1)q.
 \end{aligned}
\]
Substituting in \eqref{eq:quintic-cone-count} gives
\[
 \begin{array}{cc|rrr}
 q&i&Z_i(q)&D_i(q)&C_i(q)\\ \hline
 2&0&12&6&16\\
 2&1&8&4&16\\
 4&0&112&28&256\\
 4&1&76&22&268
 \end{array}.
\]
Homogeneity gives a free action of \(\mathbb F_q^\times\) on
the nonzero cone points, whose orbits are the projective points.
Consequently
\[
 \#X_i(\mathbb F_q)=\frac{C_i(q)-1}{q-1}.
\]
This proves the four exact counts. Since
\(85\equiv89\equiv1\pmod4\), the stated count data agree, whereas
only \(X_1\) has height two.
\end{proof}

\section{Recognizing sparse Frobenius relations}
\label{sec:sparse-frobenius}

The recovery algorithms of Sections~\ref{sec:saturation}
and~\ref{sec:explicit-cofactors-linear-prefixes} first replace given
equations by smaller ones with the same saturation. This section gives the
steps that recognize a row as a Frobenius-linear expression in an unknown
polynomial of smaller degree. The required constant-field fact is
separated from the explicit exponent reconstruction below.

Fix a prime \(p\), and let \(S=\mathbb F_p[x_0,\ldots,x_N]\)
have its standard grading. All lists are homogeneous and sparse;
coordinate labels and exponents are written in binary. Write
\(K^{\mathrm{sat}}=K:(x_0,\ldots,x_N)^\infty\).
A coordinate-content division is used only when that coordinate
is certified to be a non-zero-divisor modulo the target ideal.
Such divisions are performed in maximal batches.

\begin{lemma}[Prime-field constants and digit deflation]
\label{c6sparse:constants-digits}
If \(S/I\) is geometrically integral, the algebraic closure of
\(\mathbb F_p\) in \(\operatorname{Frac}(S/I)\) is \(\mathbb F_p\).
If merely \(I=K^{\mathrm{sat}}\) is radical, the following
digit operation preserves the saturation. Split the exponents
of a nonzero row uniquely as \(a+Pb\), where \(P=p^r\),
\(r\geq1\), and \(0\leq a_j<P\). If the coefficient matrix
indexed by \((a,b)\) has rank one, factor the row as \(UV^P\)
and replace it by \(UV\) when \(V\) is nonconstant.
This operation is homogeneous, introduces no coordinate, does
not increase support, and admits polynomial sparse-bit iteration.
\end{lemma}

\begin{proof}
An algebraic constant generates some \(\mathbb F_{p^b}\).
After tensoring its inclusion into the fraction field with
\(\overline{\mathbb F_p}\), injectivity is preserved, while the
target remains a localization of a domain. For \(b>1\), the
source is a nontrivial product of fields, which cannot embed
in a domain. Thus \(b=1\). This uses the usual geometric
integrality condition \cite[Definition~10.49.1, Lemma~10.49.3]{Stacks}.

A rank-one nonzero coefficient matrix has Cartesian nonzero
support and factors as \(A_aB_b\). Set
\(U=\sum A_ax^a\), \(V=\sum B_bx^b\), since Frobenius
acts trivially on prime-field coefficients. The row is \(UV^P\).
Homogeneity forces \(|a|\) to be constant over its row indices
and \(|b|\) constant over its column indices, so both factors
are homogeneous. The product \(UV\) has at most the original
number of terms, even after collection. Radicality gives
\[
 (UV)^P=U^{P-1}(UV^P)\in I\quad\Longrightarrow\quad UV\in I.
\]
The old row is a multiple of the new one. Thus
\(K\subseteq K'\subseteq I\) and \((K')^{\mathrm{sat}}=I\).

If there are \(v\) active coordinates, \(a=\deg U\leq v(P-1)\)
and \(b=\deg V\geq1\). The degree decrease is \((P-1)b\),
and
\[
 a+Pb\leq(v+2)(P-1)b.
\]
Thus a nontrivial step decreases degree by a fraction at least
\(1/(v+2)\). Only \(O(\log D)\) digit scales need testing
for a row of degree \(D\), with ordinary sparse rank tests.
No exponent bit length increases. The logarithmic potential
argument at the end of Theorem~\ref{c6sparse:affine} proves the
claimed polynomial iteration, also when these steps are mixed
with the following reductions.
\end{proof}

\begin{theorem}[An unknown linearized relation]
\label{c6sparse:linearized}
Suppose \(I=K^{\mathrm{sat}}\) and \(S/I\) is geometrically
integral. There is a deterministic polynomial sparse-bit algorithm
which recognizes and verifies a representation of a nonzero row
\[
 F=U^Q+\sum_{i=0}^s a_iV^{Q-p^i}U^{p^i},\qquad
 Q=p^e,\quad0\leq s<e,
\]
whenever one exists with \(U\ne0\) homogeneous of degree
\(d\geq1\), \(V\) a coefficient-one degree-\(d\) monomial,
and
\[
 (d+1)p^s\leq Q,\qquad
 a_i\in\mathbb F_p,\qquad
 \lambda=1+\sum_i a_i\ne0.
\]
All these data are unknown; \(s\) is not fixed and zero
coefficients are allowed. Replacing \(F\) by the recovered
\(U\) gives \(K\subseteq K'\subseteq I\) and
\((K')^{\mathrm{sat}}=I\), adds no coordinate or term, and
divides its degree by \(Q\geq p\). The algorithm may minimize
the output degree among passing candidates. Iteration with
digit deflation, whole Frobenius extraction and batched certified
coordinate-content division has polynomial sparse-bit cost.
\end{theorem}

\begin{proof}
First verify safety. In the domain \(R=S/I\), if \(V=0\),
then \(U^Q=0\) and \(U=0\). Otherwise \(U/V\) is algebraic
over \(\mathbb F_p\), so belongs to \(\mathbb F_p\) by
Lemma~\ref{c6sparse:constants-digits}. The equation becomes
\(\lambda(U/V)=0\), forcing \(U\in I\). Since \(F\) is
a multiple of \(U\), this proves the ideal sandwich and its
saturation consequence. The gap hypothesis is needed for
recognition, not for this safety deduction.

Put \(D=\deg F\), \(T=|\operatorname{supp}F|\). Enumerate
the \(O(\log^2(D+1))\) pairs \((e,s)\) with \(Q=p^e\mid D\),
\(d=D/Q\geq1\), and the required gap. The divided pure
\(Q\)-section \(W=E_Q(F)\) retains coordinatewise
\(Q\)-divisible exponents and divides them by \(Q\).
For a true identity, a lower-block term has exponent
\[
 Qv+p^i(u-v),\qquad |u|=|v|=d.
\]
Each coordinate of the second summand has absolute value at most
\(dp^s<Q\). Hence this exponent is coordinatewise divisible
by \(Q\) precisely when \(u=v\). If \(c_v\) denotes the
coefficient of \(V\) in \(U\), with value zero when absent,
\begin{equation}\label{c6sparse:section}
 W=U+(\lambda-1)c_vV.
\end{equation}
Thus \(W\) and \(U\) have exactly the same support.
Reject a zero or wrong-degree section.

When \(V\) occurs in this support, enumerate its at most \(T\)
possibilities and the \(p-1\) possible nonzero \(\lambda\).
Divide only its coefficient in \(W\) by \(\lambda\) to
recover a candidate \(U\). Form
\[
 B_i=V^{Q-p^i}U^{p^i},\qquad H=F-U^Q,
\]
and solve the linear coefficient system
\begin{equation}\label{c6sparse:coefficient-system}
 H=\sum_{i=0}^s a_iB_i,
 \qquad \sum_{i=0}^s a_i=\lambda-1.
\end{equation}
There are only \(s+1\) scalar unknowns, rather than an
enumeration of all coefficient vectors. Verify the resulting
full identity and all degree hypotheses before accepting.

For the case where \(V\) is absent, set \(U=W\). If
\(H=0\), whole Frobenius extraction applies; when the current
gap holds it also gives the displayed identity with all lower
coefficients zero and any support monomial as \(V\).
Otherwise choose any surviving exponent \(\alpha\) of \(H\),
put \(q=p^s\), \(M=Q-q>0\), and observe that a true
representation gives
\[
 \alpha=Mv+\beta,\qquad
 \beta=(q-p^i)v+p^iu\geq0,
 \qquad |\beta|=qd\leq M.
\]
Cancellation deletes terms but creates no new exponent.
Consequently \(\lfloor\alpha/M\rfloor\), coordinatewise,
is either \(v\) or \(v+e_j\). The latter possibility
requires equality \(qd=M\). Test this quotient and each
vector obtained by subtracting one coordinate unit; keep only
nonnegative vectors of total degree \(d\). For each candidate
\(V\) and each nonzero \(\lambda\), solve
\eqref{c6sparse:coefficient-system} and verify the identity.
The true absent-support case is among these at most \(v_0+1\)
monomial candidates, where \(v_0\) is the number of active
coordinates of the input row. A positive coordinate of
the hidden exponent \(v\) must occur in \(\alpha\), since
\(M>0\); no missing coordinate identifier is searched.

Every block has at most \(T\) terms and is obtained by integer
exponent multiplication and a monomial shift. The linear system
has \(O(T(s+2))\) rows and \(s+1=O(\log D)\) columns.
All exponent bit lengths remain polynomial in the input length.
Sparse collection, Gaussian elimination and final verification
therefore have polynomial bit cost at fixed \(p\).
Equation~\eqref{c6sparse:section} proves the support bound.
Order passing candidates by their output degree, with fixed
tie conventions. The common iteration bound is proved below.
\end{proof}

\begin{corollary}[Two explicit prime-field relations]
\label{c6sparse:two-relations}
Under the same saturation and geometric-integrality hypotheses,
one can recognize, verify and replace \(F\) by \(U\) whenever
either identity
\[
 F=U^P+aV^{P-1}U,\qquad
 a\in\mathbb F_p\setminus\{0,-1\},
\]
or
\[
 F=U^{P^2}+V^{P^2-P}U^P-V^{P^2-1}U
\]
holds, where \(P=p^r\), \(r\geq1\), \(U\ne0\) has degree
\(1\leq d<P\), and \(V\) is a coefficient-one monomial of
degree \(d\). The hidden data are not supplied.
All the ideal, support, coordinate, minimum-degree and polynomial
iteration conclusions of Theorem~\ref{c6sparse:linearized} hold.
The degree decreases by \(P\) in the first case and \(P^2\)
in the second. The first has no permitted scalar at \(p=2\);
the second remains valid there.
\end{corollary}

\begin{proof}
For the first identity take \(Q=P\), \(s=0\), \(a_0=a\).
Then the gap is \(d+1\leq P\) and \(\lambda=1+a\ne0\).
For the second take \(Q=P^2\), \(s=r\), \(a_r=1\),
\(a_0=-1\) and all other coefficients zero. Again the gap
is \(d+1\leq P\), and \(\lambda=1\).
In the recognition algorithm impose these specified coefficient
values as additional linear constraints, enumerating the fixed
finite choices of \(a\) in the first case. Thus the algorithm
finds an identity of the requested type, not an unrestricted
replacement of some other type. Compare the output degrees of
all passing constrained candidates. The remaining conclusions
follow from the theorem and the common iteration argument.
\end{proof}

\begin{theorem}[An unknown affine relation]
\label{c6sparse:affine}
Under the same hypotheses on \(K\) and \(I\), suppose a
nonzero row has the hidden representation
\[
 F=U^Q+\sum_{i=0}^s a_iV^{Q-p^i}U^{p^i}+\beta V^Q,
 \qquad Q=p^e,\quad0\leq s<e,
\]
where \(U\) is homogeneous of degree \(d\geq1\), \(V\)
is a coefficient-one monomial of degree \(d\), and
\[
 (d+1)p^s\leq Q,
 \qquad1+\sum_i a_i=0,
 \qquad\beta\in\mathbb F_p^\times.
\]
A deterministic polynomial sparse-bit algorithm finds and verifies
such a representation whenever one exists, normalizes \(U\)
to omit \(V\), and replaces \(F\) by the nonzero rows among
\(U,V\). Zero normalized \(U\) is allowed.
The ideal sandwich and saturation are preserved; total output
support is at most that of \(F\); no coordinate is introduced;
and every output row has degree \(\deg F/Q\).
Minimum degree among passing candidates can be selected.
Repeated application with the preceding operations has polynomial
sparse-bit cost, including growth in the number of rows.
\end{theorem}

\begin{proof}
Replacing \(U\) by \(U-cV\), \(c\in\mathbb F_p\), leaves
the expression unchanged, since its change is
\(-c(1+\sum a_i)V^Q=0\). Remove the \(V\)-coefficient.
The gap calculation above now gives
\[
 E_Q(F)=U+\beta V,
\]
with disjoint supports. For each admissible \((e,s)\),
enumerate \(V\) from the support of this section. Its
coefficient is the only possible \(\beta\); removing that
term gives \(U\). Solve
\[
 \sum_i a_iV^{Q-p^i}U^{p^i}=F-U^Q-\beta V^Q,
 \qquad\sum_i a_i=-1,
\]
and verify the full relation. The true normalized representation
is included. If \(U=0\), the columns vanish and the equations
accept precisely \(F=\beta V^Q\); the scalar sum constraint
still has a solution. The same sparse matrix bounds prove
polynomial recognition and deterministic minimum-degree choice.

If \(V\ne0\) in \(S/I\), the fraction \(U/V\) is an
algebraic constant, hence is in \(\mathbb F_p\). Its relation
would read \((1+\sum a_i)(U/V)+\beta=\beta=0\), impossible.
Thus \(V\in I\), and then \(U^Q\in I\), so \(U\in I\).
The old row belongs to \((U,V)\). The ideal and saturation
claims follow. Disjointness of the section gives
\[
 |\operatorname{supp}U|+|\operatorname{supp}V|
 =|\operatorname{supp}E_Q(F)|\leq|\operatorname{supp}F|.
\]
The outputs use only divided exponents already present.

For the common iteration bound let \(T_0\) be total initial
support, \(D_0\) the maximum degree and \(v\) the total number
of occurring coordinates. Every nonzero intermediate list has
at most \(T_0\) rows. The potential
\[
 \Psi=\sum_{H\text{ a nonzero row}}
   |\operatorname{supp}H|\bigl(1+\log\deg H\bigr)
\]
is initially at most \(T_0(1+\log D_0)\).
A linearized, affine or whole-power step decreases it by at
least \(\log p\), because total support does not increase
and all output degrees are divided by at least \(p\).
A digit step decreases it by at least \(1/(v+2)\), using
Lemma~\ref{c6sparse:constants-digits} and
\(-\log(1-x)\geq x\).
Between such steps remove the maximal certified content in
each eligible coordinate of each row. At most \(v\) divisions
per row are needed in a batch: division in one coordinate
does not change another coordinate's minimum exponent.
Each valid division preserves the ideal sandwich by its
non-zero-divisor certificate. The number of batches and all
recognition scans are therefore polynomial in
\(T_0,v,\log(D_0+1)\). Exponent lengths, coefficient sizes
and supports remain bounded by the initial input parameters.
This proves the stated iteration cost without assuming a fixed
row count or enumerating numerical powers in unary.
\end{proof}

\section{Recovering Frobenius from saturated equations}
\label{sec:saturation}

All sparse lists record nonzero coefficients, coordinate labels and
exponents explicitly, with binary exponents. The prime \(p\),
codimension \(c\), and every stated excess bound are fixed.
Put \(S=k[x_0,\ldots,x_N]\), with its standard grading, and
\(\mathfrak m=(x_0,\ldots,x_N)\); \(S_a=0\) for \(a<0\).
Saturation means \(J^{\mathrm{sat}}=J:\mathfrak m^\infty\).

\begin{lemma}[The determinant annihilator and Cartier trace]
\label{c6sat:annihilator-trace}
Let \(J=(f_1,\ldots,f_c)\subseteq I=(g_1,\ldots,g_c)\)
be proper homogeneous ideals in \(S\), with all displayed degrees
positive, \(f_1,\ldots,f_c\) regular, and \(\dim S/J\geq1\).
Then \(I\) is a complete intersection of the same codimension. Write
\[
 f=Hg,\qquad
 D=\sum_i\deg f_i,\qquad
 D_0=\sum_i\deg g_i,\qquad e=D-D_0.
\]
Then \(e\geq0\), \(\Delta=\det H\) is homogeneous of degree
\(e\), and
\[
 J:I=J+(\Delta),\qquad J:\Delta=I,\qquad
 ((J:I)/J)_e=k\overline\Delta.
\]
If \(K^{\mathrm{sat}}=I\), then \(J:K=J:I\).
In particular, every \(q\in(J:K)_e\setminus J_e\) satisfies
\(J:q=I\).

Suppose further that \(D_0=N+1\), \(n=N-c\geq1\), and
\(k\) is perfect of characteristic \(p\). Define the
\(p^{-1}\)-linear map \(\mathcal T\) on monomials by
\[
 \mathcal T(a x^\nu)=
 \begin{cases}
 a^{1/p}x^{(\nu-(p-1)\mathbf1)/p},
   &\nu_i\equiv p-1\pmod p\text{ for every }i,\\
 0,&\text{otherwise}.
 \end{cases}
\]
For \(Y=\operatorname{Proj}(S/J)\), the Cartier operator on
\(H^n(Y,\mathcal O_Y)^\vee=(S/J)_e\) is
\[
 \mathcal C_Y(h)=
 \mathcal T\!\left(h\prod_i f_i^{p-1}\right)\pmod {J_e}.
\]
It preserves the determinant line. If \(k=\mathbb F_p\) and
\(X=\operatorname{Proj}(S/I)\) is smooth and geometrically
integral, its scalar on that line is the coherent Frobenius scalar
of \(X\).
\end{lemma}

\begin{proof}
The height theorem and \(J\subseteq I\) give
\(\operatorname{ht}I=c\). The Cohen--Macaulay dimension criterion
makes \(g_1,\ldots,g_c\) regular. Wiebe's two annihilator
identities, in the general form of
\cite[Theorem~11 and Corollary~12]{C6CoquandTete2018},
give \(J:I=J+(\Delta)\) and \(J:\Delta=I\).
The matrix entries may be chosen homogeneous, so every nonzero
determinant term has degree \(e\). Since \(I\ne S\), the
second identity implies \(\Delta\notin J\); hence
\(e\geq0\). Multiplication by \(\Delta\) identifies
\((S/I)(-e)\) with \((J:I)/J\), proving the degree-\(e\)
line statement. These are known annihilator identities; the
algorithm below does not compute \(g\) or \(H\).

The complete intersection \(S/J\) has positive depth at
the irrelevant ideal, and in particular \(J\) is saturated.
If \(vK\subseteq J\), choose \(b\) with
\(\mathfrak m^bI\subseteq K\). Then
\(\mathfrak m^b vI\subseteq J\), whence \(vI\subseteq J\).
This proves the remaining colon statements.

The top row of the projective Koszul complex identifies
\[
 H^n(Y,\mathcal O_Y)=
 \ker\!\left(
 H^N(\mathbb P^N,\mathcal O(-D))
 \longrightarrow
 \bigoplus_iH^N(\mathbb P^N,\mathcal O(-D+\deg f_i))
 \right).
\]
The Laurent coefficient pairing with \(S_{D-N-1}=S_e\)
annihilates precisely \(J_e\), proving the displayed dual
identification. The Frobenius lift on the Koszul complex multiplies
its top exterior generator by \(\prod_i f_i^{p-1}\) and raises
Laurent coefficients and exponents to their \(p\)th powers.
Pairing monomials shows that its inverse-Frobenius dual is exactly
the displayed \(\mathcal T\) expression. The output degree is
\[
 \frac{e+(p-1)D-(p-1)(N+1)}p=e.
\]
The expression descends modulo \(J_e\): a summand
\(h=f_i a\) gives a factor \(f_i^p\), and
\(\mathcal T(f_i^p b)=f_i\mathcal T(b)\).

The map of Koszul resolutions induced by \(f=Hg\) multiplies
the top exterior term by \(\Delta\). Dualizing the restriction
map \(H^n(Y,\mathcal O_Y)\to H^n(X,\mathcal O_X)\) therefore
identifies the dual of the latter one-dimensional space with the
determinant line. Naturality of Frobenius gives its invariance.
Over the prime field inverse Frobenius fixes scalar coefficients,
so its scalar is the asserted scalar of \(X\).
\end{proof}

\begin{theorem}[Recovery with a bounded degree gap]
\label{c6sat:bounded-gap}
Fix \(p\), \(c\geq2\), and \(e,B\geq0\). Suppose
\(K=(u_1,\ldots,u_m)\subset\mathbb F_p[x_0,\ldots,x_N]\)
has saturation \(I_X\), where \(X\) is a smooth geometrically
integral anticanonical global complete intersection of codimension
\(c\) and dimension \(N-c\geq1\). Give an indexed regular
sublist \(f_1,\ldots,f_c\), and assume
\[
 \sum_j\deg f_j=N+1+e,\qquad
 \deg u_i\leq\min_j\deg f_j+B.
\]
In deterministic polynomial sparse-bit time one computes the
coherent Frobenius scalar and a homogeneous \(q\in S_e\) with
\[
 q\notin J,\qquad J:q=I_X,\qquad J=(f_1,\ldots,f_c).
\]
The algorithm does not recover the minimal generators of \(I_X\).
Regularity of the indexed sublist is a separate promise.
\end{theorem}

\begin{proof}
Use variables for the coefficients of \(q\in S_e\) and, for
each \(i,j\), of
\[
 a_{ij}\in S_{e+\deg u_i-\deg f_j}.
\]
Solve the linear coefficient equations
\[
 q u_i=\sum_j a_{ij}f_j\qquad(1\leq i\leq m).
\]
Projection onto the \(q\)-coordinates gives exactly
\((J:K)_e\). Every auxiliary degree is at most \(e+B\),
so the number of variables is at most
\[
 \binom{N+e}{e}
 +mc\binom{N+e+B}{e+B}.
\]
The equations are assembled from products with the sparse input
rows, so they have polynomially many nonzero entries even though
their total degrees need not be bounded independently of \(N\).
Compute \(J_e\) by multiplying each \(f_j\) by all monomials
of degree \(e-\deg f_j\). Lemma~\ref{c6sat:annihilator-trace}
says that the quotient of the projected solution space by
\(J_e\) is one-dimensional. Choose a vector \(q\) outside
\(J_e\).

Compute
\[
 r=\mathcal T\!\left(q\prod_jf_j^{p-1}\right).
\]
The prime \(p\) and \(c\) are fixed, so direct enumeration has
at most \(\binom{N+e}{e}T^{c(p-1)}\) ordered term choices,
where \(T\) is the input term count. Exponent additions and
congruence tests use their binary representations. Reduce \(r\)
and \(q\) modulo the already computed \(J_e\); their scalar
ratio is the required Frobenius scalar.

For completeness, the ambient dimension is bounded by the written
sparse input length even if coordinate labels are binary. If a
coordinate were absent from the list, multiplication by it would be
injective on \(S/K\), which would imply \(K=K^{\mathrm{sat}}\).
The resulting variety would be a cone with that coordinate vertex.
Its tangent space at the vertex has dimension
\(N-\dim(I_X)_1\). Here \(\dim(I_X)_1\leq c-1\):
otherwise all \(c\) minimal defining equations would be linear,
contrary to their degree sum \(N+1\geq c+2\).
The vertex tangent dimension would exceed \(N-c\), contradicting
smoothness. Thus every coordinate occurs. All the displayed linear
algebra bounds are polynomial in the actual input length.
\end{proof}

\begin{theorem}[One small cofactor in a saturated hypersurface list]
\label{c6sat:small-cofactor}
Fix \(p\) and \(B\geq0\). Suppose homogeneous sparse forms
\(f_1,\ldots,f_s\) satisfy
\[
 (f_1,\ldots,f_s)^{\mathrm{sat}}=(g),
\]
where \(g\) defines a smooth geometrically integral hypersurface
of degree \(N+1\) and dimension \(N-1\geq1\).
If a nonzero row \(f_j\) has degree at most \(N+1+B\), its
cofactor \(f_j/g\), up to a ground-field unit, and the coherent
Frobenius scalar are computable in deterministic polynomial bit time.
All other row degrees may be arbitrary binary integers.
In particular, the scalar is computable in that time if every
cofactor \(f_i/g\) has individual degree at most \(B\).
These conclusions also hold after removal of all monomial content.
For the individual-degree conclusion it is enough that each resulting
input has individual degrees at most \(N+B\).
\end{theorem}

\begin{proof}
Write \(f_i=g h_i\), only for the proof, and
\(b=\deg f_j-(N+1)\leq B\). Saturation and cancellation in
the polynomial domain imply
\[
 \mathfrak m^a\subseteq(h_1,\ldots,h_s)
\]
for some \(a\). On \(x_0=1\), write \(F_i,G,H_i\) for the
dehomogenizations. The \(H_i\) generate the unit ideal.

Take an explicitly represented finite extension \(k/\mathbb F_p\)
with \(|k|>\deg f_j=:D\) and \(|k|\leq p(D+1)\).
Since \(p\) is fixed and its extension degree is \(O(\log(D+1))\),
exhaustive search for an irreducible polynomial, with the usual
Frobenius gcd irreducibility test, has polynomial cost here.
Choose \(D+1\) distinct elements. Successive specialization of
the variables, collecting sparse coefficients at each step, finds
\(a\in k^N\) with \(F_j(a)\ne0\): a nonzero coefficient
polynomial of degree at most \(D\) cannot vanish at all these
values. Both \(G(a)\) and \(H_j(a)\) are then nonzero.

For any \(z\in k^N\), restrict to the affine line
\(a+t(z-a)\). Put \(q_i(t)=F_i(a+t(z-a))\).
The unit-ideal identity of the \(H_i\) remains an identity on
this line, and \(G(a)\ne0\), so
\[
 \gcd_iq_i(t)\ \doteq\ G(a+t(z-a)).
\]
Here \(\doteq\) means equality up to a nonzero constant.
Compute \(q_j\), which has degree at most \(D\). Evaluate each
other \(q_i\) modulo \(q_j\) by binary powering of its linear
coordinate factors; its numerical degree is never expanded.
Ordinary univariate gcd computations then give the monic gcd
\(d_z\). The quotient \(Q_z=q_j/d_z\) satisfies
\[
 \frac{Q_z(1)}{Q_z(0)}
   =\frac{H_j(z)}{H_j(a)}.
\]
The denominator is nonzero. Thus these computations evaluate the
polynomial \(H_j/H_j(a)\) of total degree at most \(b\).

Choose distinct nodes \(\theta_0,\ldots,\theta_b\in k\)
and evaluate at
\[
 (\theta_{\nu_1},\ldots,\theta_{\nu_N}),
 \qquad |\nu|\leq b.
\]
The Newton basis
\[
 \prod_i\prod_{r<\mu_i}(z_i-\theta_r),\qquad |\mu|\leq b,
\]
has a triangular evaluation matrix with nonzero diagonal when
ordered by total degree. This recovers the polynomial with
\(\binom{N+b}{b}\) evaluations. Each Newton polynomial has
at most \(2^b\) terms, so conversion to the monomial list is
polynomial for fixed \(B\). Homogenize to the known degree
\(b\). Divide by any one nonzero coefficient. Since the true
cofactor is over \(\mathbb F_p\), all the resulting coefficient
ratios lie in \(\mathbb F_p\). We have recovered a homogeneous
form \(H\) that is a ground-field unit multiple of \(h_j\).
Consequently \(f_j=g'H\), with \(g'\) a ground-field unit
multiple of \(g\), and \(h_p(g')=h_p(g)\).

It remains to compute that coefficient without expanding \(g'\).
Set \(c=H(1,a)\ne0\). In
\(k[z_1,\ldots,z_N]/(z_1^p,\ldots,z_N^p)\),
\[
 H(1,a+z)^p=c^p,\qquad
 g'(1,a+z)^{p-1}
   =c^{-p}F_j(a+z)^{p-1}H(1,a+z).
\]
The coordinate shear \(x_i\mapsto x_i+a_ix_0\) has determinant
one, so it leaves the diagonal Hasse coefficient unchanged.
One direct verification is to work in
\(k[x_0,\ldots,x_N]/(x_0^p,\ldots,x_N^p)\):
the top degree line has character \(\det^{p-1}\), as is
checked on diagonal matrices, permutations and elementary shears.
Homogeneity therefore identifies the desired scalar with
\[
 c^{-p}[z_1^{p-1}\cdots z_N^{p-1}]
       F_j(a+z)^{p-1}H(1,a+z).
\]
Enumerate \(p-1\) terms of \(F_j\) and one term of \(H\).
If their combined exponent in coordinate \(i\) is \(E_i\),
their contribution after translation is multiplied by
\[
 \prod_{i=1}^N
   \binom{E_i}{p-1}a_i^{E_i-(p-1)},
\]
and it is zero when some \(E_i<p-1\).
This uses at most
\(t_j^{p-1}\binom{N+B}{B}\) choices. The fixed lower
binomial index and all binary powers are evaluated in polynomial
bit time. No expansion of a high-degree other input or of \(g'\)
is used.

Finally, if every \(h_i\) has individual degree at most \(B\),
the saturation inclusion implies that some \(h_j\) is nonzero
at a coordinate point. Its homogeneous expansion then contains
the pure coordinate power of degree \(\deg h_j\), so
\(\deg h_j\leq B\). Scanning the input degrees finds a
permitted row. For each coordinate \(x_i\), smoothness forces
\(\deg_{x_i}g\geq N\): otherwise the coordinate point \(e_i\)
lies on the hypersurface and every partial derivative vanishes there.
Indeed, the only monomials that could prevent those vanishings are
\(x_i^{N+1}\) and \(x_i^Nx_j\). Consequently
\(\deg_{x_i}(f_j/g)=\deg_{x_i}f_j-\deg_{x_i}g\), so the
input bound \(N+B\) implies the cofactor bound \(B\).
No coordinate divides the geometrically integral polynomial \(g\),
whose degree is at least three. Removing the full monomial content
of every row therefore preserves divisibility by \(g\). The original
ideal is contained in the resulting ideal, which is contained in
\((g)\); their saturations are equal. All numerical exponents in the
content are removed by one binary subtraction. This proves the
preprocessed versions as well. Finally, the same cone argument as in
Theorem~\ref{c6sat:bounded-gap} bounds \(N\) by the written
input length. This proves all complexity assertions.
\end{proof}

\subsection{The complete preprocessing and finite-fiber chain}

The results of this subsection use the determinant and trace
calculation of Lemma~\ref{c6sat:annihilator-trace}. The
additive-polynomial composition viewpoint behind the zero-sum step is
developed by Giesbrecht \cite[Section~6, Theorem~6.1]{C6Giesbrecht1998};
the sparse recognition and support estimates below are separate
arguments.

\begin{theorem}[Zero-sum recognition and its interleaving bound]
\label{c6sat:zero-sum}
Fix the prime \(p\). Suppose \(K^{\mathrm{sat}}=I\) and \(S/I\) is geometrically
integral over \(\mathbb F_p\). A hidden representation of a
nonzero row
\[
 F=U^Q+\sum_{i=0}^s a_iV^{Q-p^i}U^{p^i},
 \qquad Q=p^e>p,\quad 0\leq s<e,
\]
can be recognized and exactly verified in deterministic polynomial
sparse-bit time whenever \(U\) is homogeneous of degree \(d\geq1\),
\(V\) is a coefficient-one degree-\(d\) monomial,
\[
 (d+1)p^s\leq Q,\qquad
 a_i\in\mathbb F_p,\qquad 1+\sum_i a_i=0.
\]
Normalize \(U\) to omit \(V\). The nonzero replacement
\[
 G=U^p-V^{p-1}U
\]
satisfies \(K\subseteq K'\subseteq I\),
\((K')^{\mathrm{sat}}=I\), and
\(\deg G=p\deg(F)/Q<\deg F\). It adds no coordinate and
has at most twice the row's support. Minimum output degree may
be chosen deterministically. If the original total support is
\(T_0\) and maximum positive degree is \(D_0\), interleaving
with digit, linearized, affine and maximal certified
coordinate-content reductions has polynomial sparse-bit cost
and total support at most
\[
 16T_0\max\{1,\log_pD_0\}.
\]
\end{theorem}

\begin{proof}
Translation \(U\mapsto U-cV\), \(c\in\mathbb F_p\), leaves
the identity unchanged. Remove the \(V\)-coefficient; then
\(U\ne0\). As in Theorem~\ref{c6sparse:linearized}, the divided
coordinatewise \(Q\)-section is \(E_Q(F)=U\).
Enumerate the admissible pairs \((e,s)\), of which there are
\(O(\log^2(\deg F+1))\), and set \(R=F-U^Q\).
For a true normalized relation, \(R\ne0\): otherwise
\(U/V\) in the rational function field would satisfy
the nonzero polynomial \(\sum_i a_iT^{p^i}\), so would be in
\(\mathbb F_p\), contrary to normalization.

Put \(q=p^s\), \(M=Q-q\), and choose an exponent \(\gamma\)
in \(R\). Any contributing lower-block monomial satisfies
\[
 \gamma=Mv+\beta,\qquad
 \beta=(q-p^i)v+p^iu\geq0,\qquad |\beta|=qd\leq M,
\]
where \(v\) is the exponent of \(V\). Consequently
\(\lfloor\gamma/M\rfloor\) equals either \(v\) or
\(v+e_j\) for one coordinate. Enumerate these possibilities,
retaining only nonnegative degree-\(d\) vectors whose monomial
is absent from \(U\). This includes \(qd=M\).
Solve and then verify
\[
 R=\sum_{i=0}^s a_iV^{Q-p^i}U^{p^i},\qquad \sum_i a_i=-1.
\]
These are sparse linear equations with \(O(\log\deg F)\)
unknowns. Every column is obtained by a Frobenius power and a
monomial shift. All coordinates of \(V\) occur in \(\gamma\),
since \(M>0\). The true representation is included, and comparing
the verified output degrees gives the stated deterministic choice.

In \(S/I\), either \(V=0\) and then \(U=0\), or
\(U/V\) is an algebraic constant and hence belongs to
\(\mathbb F_p\), by Lemma~\ref{c6sparse:constants-digits}.
Thus \(G\in I\). Write
\[
 L(T)=\sum_{k=0}^e c_kT^{p^k},\quad c_e=1,\quad
 \sum_kc_k=0,\quad b_j=-\sum_{k=0}^jc_k.
\]
Comparing consecutive coefficients gives the exact identities
\[
 L(T)=\sum_{j=0}^{e-1}b_j(T^p-T)^{p^j},
 \qquad
 F=\sum_{j=0}^{e-1}b_jV^{Q-p^{j+1}}G^{p^j}.
\]
All exponents are nonnegative, so \(F\in(G)\). The same
constant-field argument in the ambient rational function field
shows \(G\ne0\). This proves safety, degree and support.

For iteration, put \(D=dQ\). The gap gives \(Q>d\), so
\[
 D_{\mathrm{new}}=pd<p\sqrt D,\qquad
 D_{\mathrm{new}}\leq D/p.
\]
Along a row lineage let \(z=\log_pD\). Each zero-sum step
satisfies \(z_{\mathrm{new}}<1+z/2\) and
\(z_{\mathrm{new}}\leq z-1\); other steps decrease degree.
Thus each lineage has at most
\[
 k_0=\left\lceil\log_2\max\{1,\log_pD_0\}\right\rceil+3
\]
zero-sum steps, and \(2^{k_0}\leq16\max\{1,\log_pD_0\}\).
Give each initial term a token. Across an operation that does not
increase total support, assign new terms injectively to old tokens,
including terms in different affine output rows. At a zero-sum
step each token has at most two children. Tokens may terminate.
Each initial token has at most \(2^{k_0}\) leaves, and the
current tokens form an antichain. This proves the support bound;
no coefficientwise matching of terms is asserted.

Let \(v\) be the number of initial coordinates. Suppress only
coordinate-content steps in this forest, retaining all unary
non-coordinate transitions. Each remaining operation decreases
every output degree by a factor at most
\(\rho=1-1/(v+2)\): this is the digit bound, and the other
rules divide degree by at least \(p\). Hence every path has
at most \((v+2)\log D_0\) transitions. A tree of height
\(h\) and at most \(L\) leaves has at most \(L(h+1)\)
vertices. Charge each successful row operation to a new token edge;
the number of such operations is
\[
 O\!\left(T_0(v+2)(1+\log D_0)^2\right).
\]
Between them remove coordinate content in maximal batches.
Each batch has at most \(v\) divisions per row: division in
one coordinate changes no other coordinate's minimum exponent.
Row count is at most total support. Thus these batches and all
recognition scans have polynomial cost, and exponent lengths do
not increase. The combinatorial proof also applies to speculative
positive-degree rows not known to belong to \(I\); a branch
producing a nonzero constant is rejected.
\end{proof}

\begin{lemma}[Finite projection with every fiber retained]
\label{c6sat:fibres}
Let \(f_1,\ldots,f_c\) be positive-degree homogeneous forms
in \(k[x_0,\ldots,x_N]\), \(c\leq N+1\), where \(k\)
is any field. Suppose an \((N+1)\times c\) matrix \(U\)
has the property that \(H_i(z)=f_i(Uz)\) have no common
nonzero geometric zero. Then the \(f_i\) form a regular
sequence. Complete the columns of \(U\) to \([U\ V]\),
write \(x=Uz+Vt\), and put
\[
 A=k[t_1,\ldots,t_{N+1-c}],\qquad
 \Delta=\prod_i\deg f_i,\qquad
 \rho=\sum_i(\deg f_i-1).
\]
There is a homogeneous basis \(\mathcal B\) of monomials in \(z\), of length
\(\Delta\) and degrees at most \(\rho\), for \(S/(f)\)
over \(A\). It survives every base change from \(A\),
including nonreduced fibers.
Over an explicitly represented finite field, bases and multiplication
matrices of a specified affine fiber are computable by linear algebra
in \(c\) variables of degrees at most \(\rho+1\), with
polynomial cost at fixed \(c\) in the numerical degrees, sparse
input size, field representation and projection data.
\end{lemma}

\begin{proof}
A nonzero vector in \(\ker U\) would be a common zero of the
positive-degree \(H_i\), so \(U\) has rank \(c\).
The quotient \(k[z]/(H)\) is Artinian. Thus \((f,t)\) is
a homogeneous system of parameters in the polynomial ring;
the Cohen--Macaulay dimension criterion makes it regular,
as are its indicated prefixes
\cite[Tags~02JN, 00N6, 00N7]{Stacks}.
The Hilbert series of the Artinian quotient is
\[
 \prod_i(1+T+\cdots+T^{\deg f_i-1}).
\]
Choose a monomial basis degree by degree. Graded Nakayama gives
a surjection from the free \(A\)-module on those homogeneous
monomials onto \(S/(f)\). Regularity of the parameters \(t\)
gives identical Hilbert series, so the kernel is zero in every
degree. Tensoring this actual free basis proves all base-change
claims.

At a specified fiber write
\(P_i(z)=f_i(Uz+Vt_{\mathrm{specified}})\).
Its leading homogeneous part is \(H_i\). Reduction of a
degree-\(s\) polynomial by the homogeneous \(H_i\), followed
by replacement with the same multiples of \(P_i\), leaves a
remainder of smaller degree. Descending in degree reduces every
polynomial of degree at most \(\rho+1\) to \(\mathcal B\).
Apply this to \(z_jb\), \(b\in\mathcal B\).
Uniqueness follows from the basis already proved. The coefficient
systems involve \(\binom{c+\rho+1}{c}\) monomials. Selected
forms are expanded only in these \(c\) variables, giving
the claimed cost.
\end{proof}

\begin{lemma}[The residual quotient and an exact interpolation grid]
\label{c6sat:residual-grid}
Let \(J=(f)\subseteq I=(g)\) be the complete intersections
of Lemma~\ref{c6sat:annihilator-trace}, with degree difference
\(e\geq0\), and let \(U\) be a good center as in
Lemma~\ref{c6sat:fibres}. Number its parameters
\(t=(t_0,\ldots,t_n)\), \(n=N-c\), and put \(Q=J:I\).
Then \(Q/J\) is a graded free direct summand of \(S/J\)
over \(A=k[t]\); the quotient \(S/Q\) has a homogeneous
free \(A\)-basis of nonnegative degrees. For every fiber
\(t=(1,a)\),
\[
 \operatorname{Ann}_{(S/J)_a}(I_a/J_a)=(Q/J)_a.
\]
If \(K^{\mathrm{sat}}=I\), then \(K_a=I_a\) on every
such fiber.
For \(e+1\) distinct nodes \(\theta_0,\ldots,\theta_e\),
the kernels of
\[
 S_e\longrightarrow (S/J)_a^{\,m},\qquad
 v\longmapsto(vu_1,\ldots,vu_m)_a
\]
intersect in precisely \((J:K)_e\) when \(a\) ranges over
\[
 \Gamma_e=
 \{(\theta_{\nu_1},\ldots,\theta_{\nu_n}):|\nu|\leq e\}.
\]
At fixed \(c,e\), that intersection is computed in polynomial
sparse-bit time from the good center; the other input degrees
enter only through binary powers in the finite fiber algebras.
\end{lemma}

\begin{proof}
Write \(f=Hg\), \(\delta=\det H\). The determinant
identities identify \(Q/J\) with \((S/I)(-e)\).
A good center for \(f\) is good for \(g\), so both \(S/J\)
and \(S/I\) are graded free over \(A\).
At \(t=0\), apply the same annihilator identities to the
Artinian complete intersections in \(k[z]\). Multiplication by
\(\delta(Uz)\) embeds \((S/I)/(t)(-e)\) in \((S/J)/(t)\).
Extend its homogeneous image basis to a basis of the latter quotient,
choosing added monomial classes. Lift the basis of \(S/I\),
multiply it by \(\delta\), and adjoin those monomials.
Graded Nakayama and the Hilbert series prove that these form an
actual free \(A\)-basis of \(S/J\). This gives the direct
summand and nonnegative basis degrees for the residual quotient.

The tuples remain regular on every affine fiber. Wiebe's identities
there give the displayed fiber annihilator. The proved direct
decomposition identifies it with base change of \(Q/J\);
arbitrary kernels need not commute with a nonflat base change.
Saturation gives \(\mathfrak m^bI\subseteq K\), so
\(t_0^bI\subseteq K\). Setting \(t_0=1\) proves
\(K_a=I_a\).

In a homogeneous free basis \(b_j\) of \(S/Q\), a degree-\(e\)
class has coefficients \(P_j(t)\) of degrees
\(e-\deg b_j\leq e\). Dehomogenization at \(t_0=1\) is
injective in every fixed homogeneous degree. The Newton polynomials
\[
 \prod_{i=1}^n\prod_{r<\mu_i}(t_i-\theta_r),\qquad|\mu|\leq e,
\]
have a triangular evaluation matrix with nonzero diagonal on
\(\Gamma_e\). Thus vanishing on the grid detects every \(P_j\).
The fiber annihilator identity gives the claimed intersection.

Construct full fiber multiplication matrices by
Lemma~\ref{c6sat:fibres}. Each original coordinate acts by a
linear combination of those matrices and the identity. Evaluate
every \(u_i\) by binary powering and multiply by the
\(\binom{N+e}{e}\) degree-\(e\) monomials. Intersect the
resulting kernels over \(\binom{n+e}{e}\) fibers. Their
algebra dimension is \(\prod_i\deg f_i\). The algorithm
needs no basis of the unknown residual quotient.
\end{proof}

\begin{proposition}[The colon line and scalar from a given good center]
\label{c6sat:fibre-scalar}
Fix \(p,c,E\), and retain the geometric saturation promise of
Theorem~\ref{c6sat:bounded-gap}. Supply a regular sublist over
\(\mathbb F_p\) of degree sum \(N+1+e\),
\(0\leq e\leq E\), and a good center over an explicitly
represented finite extension \(k/\mathbb F_p\).
Then the colon line and the original prime-field coherent Frobenius
scalar are computable deterministically in polynomial sparse-bit
time. There is no numerical-degree bound on the other input rows.
The exact kernel intersection and its
\(\binom{N-c+e}{e}\)-point grid are those of
Lemma~\ref{c6sat:residual-grid}.

That kernel statement also holds for a tuple defined over \(k\).
For such a tuple, the same scalar conclusion holds if
\(\gcd([k:\mathbb F_p],p-1)=1\).
\end{proposition}

\begin{proof}
If the field has fewer than \(e+1\) elements, enlarge it by
an extension of \(p\)-power degree until it contains that many.
This exceptional case has \(|k|\leq E\); since \(p,E\)
are fixed, the extension and a defining irreducible polynomial
can be found by a bounded finite search. Otherwise take any
\(e+1\) distinct represented elements of the given field.
This preserves coprimality with \(p-1\) when that hypothesis
is needed.

Compute the intersection of fiber kernels in
Lemma~\ref{c6sat:residual-grid}, and quotient it by \(J_e\).
Lemma~\ref{c6sat:annihilator-trace} identifies the quotient as
a one-dimensional line and shows that any nonzero represented
class \(q\) satisfies \(J:q=I_X\) after scalar extension.
This construction uses finite algebras of dimension
\(\prod_i\deg f_i\leq(N+1+E)^c\) and degree-\(e\)
coefficient spaces of polynomial dimension. Original large
exponents appear only in binary powers in those algebras.

First suppose the tuple is defined over \(\mathbb F_p\).
Choose a prime-field linear complement of \(J_e\) in \(S_e\),
project a nonzero recovered class into this complement, and
normalize one nonzero coordinate to one. The recovered line is
defined over \(\mathbb F_p\). Its Frobenius transform is therefore
the same line, and the normalization is unchanged by Frobenius.
Every coordinate of the normalized representative consequently
belongs to \(\mathbb F_p\). Apply the Cartier formula of
Lemma~\ref{c6sat:annihilator-trace} to this representative.
Its scalar is exactly the original coherent Frobenius scalar.
No restriction on the degree of the field supplying the center
is needed in this case.

For a tuple defined only over the working field, let its degree
over \(\mathbb F_p\) be \(h\). The computed Cartier operator
takes coefficientwise \(p\)-th roots. Relative to the image
\(q_0\) of a prime-field generator of the canonical line,
write \(q=\lambda q_0\). If the desired scalar is
\(\alpha\in\mathbb F_p\), the computed scalar \(\beta\) satisfies
\[
 \mathcal C_Y(q)=\beta q,\qquad
 \beta=\alpha\lambda^{1/p}/\lambda,
 \qquad \operatorname N_{k/\mathbb F_p}(\beta)=\alpha^h.
\]
The norm of the ratio is one because the norm is invariant
under the field Frobenius and its inverse. Return zero when
\(\beta=0\). Otherwise choose \(v\) with
\(hv\equiv1\pmod{p-1}\), and return
\(\operatorname N(\beta)^v\). For \(p=2\), return one
in the nonzero case. Field arithmetic, norm calculation and
coefficient extraction have polynomial bit cost. This proves
the deterministic assertion and both scalar-descent cases.
\end{proof}

\begin{lemma}[Deterministic candidates for each degree profile]
\label{c6sat:profiles}
Fix \(p,c,E\) and the geometric saturation promise of
Theorem~\ref{c6sat:bounded-gap}; put \(R=N+1+E\).
For every nondecreasing positive profile
\(d_1,\ldots,d_c\) with sum in \([N+1,R]\), one can
deterministically construct an explicitly sparse tuple in \(K\)
of those degrees over a common finite extension of polynomial
degree. Its degree over \(\mathbb F_p\) may be chosen
coprime to \(p-1\). If \(K_{\leq d}\) is generated by
the displayed rows of degree at most \(d\), every profile with
\[
 \operatorname{ht}K_{\leq d_j}\geq j
 \quad(1\leq j\leq c)
\]
gives a regular tuple. If \(K\) contains a regular \(c\)-tuple
of degree sum at most \(R\) after scalar extension, at least
one candidate is regular. Recognition of that candidate is not
asserted by this lemma.
\end{lemma}

\begin{proof}
A regular tuple in \(K\subseteq I_X\) has degree sum at
least \(N+1\), by the nonzero determinant in
Lemma~\ref{c6sat:annihilator-trace}. Its degrees may be sorted,
because the dimension criterion makes permutations regular.
Its first \(j\) members belong to \(K_{\leq d_j}\),
giving the indicated height condition.

For each profile form the degree-\(d_j\) list
\[
 \mathcal W_j=
 \{x_l^{d_j-\deg u_i}u_i:
       \deg u_i\leq d_j,\ 0\leq l\leq N\}.
\]
Its projective base locus equals that of \(K_{\leq d_j}\):
at every projective point some coordinate is nonzero.
Choose an integer prime
\(\ell>\max\{(N+1)m,R^{c-1},p\}\), put \(h=\ell^c\),
and construct \(L=\mathbb F_{p^h}\) by the deterministic
fixed-characteristic algorithm of
\cite[Theorem~3.2 and Sections~2--3]{C6Shoup1990}.
Frobenius kernels give its subfields
\(k_j=\mathbb F_{p^{\ell^j}}\). Choose
\(\gamma_j\in k_{j+1}\setminus k_j\) by linear algebra;
its degree over \(k_j\) is \(\ell\).
If \(\mathcal W_j=(W_{j1},\ldots,W_{js_j})\), put
\[
 f_j=\sum_{l=1}^{s_j}\gamma_{j-1}^{\,l-1}W_{jl}.
\]
An empty list gives the zero candidate.

Assume the height condition. A regular prefix of length \(j-1\)
has degree at most \(R^{j-1}<\ell\). Each of its geometric
components has field of definition of degree less than \(\ell\)
over \(k_{j-1}\), since its Galois orbit has at most that many
components. Because \(\ell\) is prime, adjoining \(\gamma_{j-1}\)
still has degree \(\ell\) over that constant field, and over
the component's function field, which is geometrically integral
over its field of constants. Some \(W_{jl}\) is nonzero on
the component: its codimension is \(j-1\), whereas their base
locus has codimension at least \(j\).
Trivialize the degree-\(d_j\) forms on a nonempty coordinate
chart. Since \(s_j<\ell\), linear independence of the powers
of \(\gamma_{j-1}\) proves that \(f_j\) is nonzero on
the component. A complete intersection has no embedded associated
primes, so it is a nonzerodivisor on the prefix quotient.
Induction proves regularity. All these cone components have
nonempty projectivization, since \(c\leq N-1\).

There are at most \(R^c\) profiles. A prime \(\ell\) of
polynomial size is found by trial division and Bertrand's bound;
larger polynomial thresholds may be imposed as needed.
The field degree \(\ell^c\), subfield linear algebra and sparse
combination sizes are polynomial. Since \(\ell>p\), one has
\(\gcd(h,p-1)=1\). These constructions use no random choice.
\end{proof}

\begin{theorem}[Recovery from bounded excess in the actual ideal]
\label{c6sat:bounded-excess}
Under the geometric saturation promise of
Theorem~\ref{c6sat:bounded-gap}, suppose that the actual ideal
\(K\), after finite scalar extension, contains a regular
\(c\)-sequence of degree sum at most \(N+1+E\).
The tuple, degrees and extension are not supplied.
For every \(a\geq1\), a polynomial-bit-cost algorithm returns
the prime-field coherent Frobenius scalar or failure, with failure
probability at most \(2^{-a}\), and never returns an incorrect
scalar on the promise. Only projection centers are random.
All other input degrees are unrestricted binary integers.
Repetition has expected polynomial cost.
\end{theorem}

\begin{proof}
Put \(R=N+1+E\) and \(\varepsilon=2^{-a}\).
In Lemma~\ref{c6sat:profiles}, enlarge the threshold for \(\ell\)
so that \(L=\mathbb F_{p^h}\) satisfies
\[
 |L|>\max\{E+1,4cR^c/\varepsilon\},
 \qquad \gcd(h,p-1)=1.
\]
This needs an additional threshold of order
\(\log_p(4cR^c/\varepsilon+E+2)\), polynomial in the
input length and \(a\). Enumerate the deterministic profile
candidates. At least one is regular.

For a candidate of degrees \(d_1,\ldots,d_c\), sample an
\((N+1)\times c\) matrix \(U\) over \(L\). Bounded-bit
sampling gives every field element probability at most \(2/|L|\):
reduce a uniformly sampled binary integer of length
\(\lceil\log_2|L|\rceil\) modulo \(|L|\).
Induction on the number of variables then gives zero probability
at most \(2b/|L|\) for any nonzero polynomial of total degree
\(b\) in independent sampled entries.

Set \(\rho=\sum_i(d_i-1)\) and test the exact equality
\[
 \sum_i f_i(Uz)L[z]_{\rho+1-d_i}=L[z]_{\rho+1}.
\]
It has polynomial size at fixed \(c\). It holds for a
good center by the Artinian complete-intersection Hilbert series.
Conversely a common nonzero geometric zero would annihilate the
left side but not all monomials on the right, so a passing test
certifies a good center and global regularity, by
Lemma~\ref{c6sat:fibres}. This remains true for candidates
that did not satisfy the profile height condition.

For one regular candidate, a general projective \((c-1)\)-plane
misses its \((N-c)\)-dimensional projective complete intersection.
Indeed, for a fixed point the planes containing it have codimension
\(N-c+1\) in the Grassmannian, so the incidence variety of a point
of the complete intersection and a plane containing it has dimension
strictly smaller than that Grassmannian. Thus some center makes the
displayed Macaulay matrix surjective. Choose a maximal minor
\(\Psi(U)\) that is nonzero there. Every entry of this matrix is
a polynomial of degree at most \(R\) in the entries of \(U\).
Its number of rows is
\[
 \dim L[z]_{\rho+1}
 =\binom{\rho+c}{c-1}\leq\binom R{c-1}\leq R^{c-1}.
\]
Consequently \(\Psi\) is a nonzero polynomial of degree at most
\(R^c\). Every rejected center makes this particular minor zero.
The algorithm uses the matrix rank test and does not have to select
or construct this minor.
The chance that this particular regular candidate fails is at
most \(2cR^c/|L|<\varepsilon\). An earlier passing candidate
is already usable, so no union bound over all profiles is needed.
If none passes, report failure.

For the accepted tuple put \(J=(f)\) and
\(e=\sum_i d_i-(N+1)\). Adjoin it to the input without
changing the ideal. Lemma~\ref{c6sat:residual-grid} computes
\((J:K_L)_e\), its quotient by \(J_e\), and a nonzero class
\(q\). Lemma~\ref{c6sat:annihilator-trace} gives \(J:q=I_{X_L}\).
All fibers are retained, including nilpotents. The Cartier
formula computes \(\mathcal C_Y(q)=\beta q\) modulo \(J_e\),
taking \(p\)th roots of coefficients in \(L\).

This displayed generator need not descend to the prime field.
If \(q=\lambda q_0\), where \(q_0\) is the image of the
prime-field canonical generator, naturality gives
\[
 \beta=\alpha\lambda^{1/p}/\lambda,\qquad
 \operatorname N_{L/\mathbb F_p}(\beta)=\alpha^h,
\]
where \(\alpha\in\mathbb F_p\) is the desired scalar.
If \(\beta=0\), return zero. Otherwise choose
\(v\) with \(hv\equiv1\pmod{p-1}\) and return
\(\operatorname N(\beta)^v\); in characteristic two return one.
This is exact semilinear descent.

The field degree, number and support of candidates, center tests,
finite-algebra dimensions, bounded-degree coefficient spaces and
interpolation grids are polynomial. Original large exponents appear
only in binary powers in these algebras. The trace calculation uses
at most \(\binom{N+e}{e}T'^{c(p-1)}\) ordered term choices.
Thus each bounded run has the stated cost. Repeating \(a=1\)
gives expected at most two runs. Every passing output is correct
even if the bounded-excess existence promise happens to fail;
that promise is used only for the success probability.
\end{proof}

\begin{corollary}[A designated tuple with unrestricted other degrees]
\label{c6sat:designated}
If an indexed regular tuple of degree sum \(N+1+e\),
\(0\leq e\leq E\), is supplied, the same randomized
polynomial algorithm also returns a prime-field
\(q\in S_e\setminus J_e\) with \(J:q=I_X\).
No numerical-degree bound is imposed on the other rows.
\end{corollary}

\begin{proof}
Use the tuple in the center test and exact fiber grid.
The recovered line modulo \(J_e\) is defined over
\(\mathbb F_p\). Choose a prime-field linear complement of
\(J_e\) in \(S_e\), project a nonzero generator to it, and
normalize one nonzero coordinate to one. All its coordinates
then lie in \(\mathbb F_p\). Apply the trace formula there.
The same maximal-minor probability bound proves the assertion.
\end{proof}

\begin{theorem}[Certified coordinate division before recovery]
\label{c6sat:certified-preprocessing}
Fix \(p,c,E\), \(c\geq2\). Suppose
\(K^{\mathrm{sat}}=I_X\) has the geometric promise above,
and define
\[
 H_X=\{j:x_j\in I_X\},\qquad K^\circ=\mathcal P_{H_X}(K).
\]
For a protected-coordinate set \(H\), the convention
\(\mathcal P_H\) is as follows. In each nonzero row remove
its full coordinate content outside \(H\), apply the largest
admissible rank-one digit reduction, and then choose a recognized
linearized, affine or zero-sum replacement of minimum output
degree, with fixed tie rules. Normalize each output row by its
first nonzero coefficient and repeat until no operation applies.
Zero rows are skipped; a speculative branch producing a nonzero
constant is rejected.

Assume that \(K^\circ\), after finite scalar extension, contains
a regular \(c\)-sequence of degree sum at most \(N+1+E\).
Neither \(H_X\) nor the sequence is supplied.
For every \(a\geq1\), an algorithm of polynomial bit cost in
the written input length and \(a\) returns the coherent Frobenius
scalar or failure, with failure probability at most \(2^{-a}\)
and no incorrect output on the promise. Repetition has expected
polynomial cost. Only projection centers are random.
Every coordinate division used for the final scalar is certified
from the original equations on a deterministic grid of at most
\(N+1\) affine fibers per tested tuple and center.
\end{theorem}

\begin{proof}
The tangent-space argument in Theorem~\ref{c6sat:bounded-gap}
gives \(\dim(I_X)_1\leq c-1\), so \(|H_X|\leq c-1\).
Enumerate all \(\sum_{j=0}^{c-1}\binom{N+1}{j}\) possible
protected sets. For the true set, coordinate division is valid
by primality, digit reduction by radicality, and the three relation
reductions by geometric integrality. Every old row belongs to
the ideal of its new rows, so
\(K\subseteq K^\circ\subseteq I_X\) and saturation is preserved.

The following certificate is valid even on an incorrect branch.
Let \(k/\mathbb F_p\) be finite, \(t_0\) linear, and \(B\)
a finite-dimensional quotient of
\[
 S_k/(K_k,t_0-1).
\]
If the image of \(x_j\) in \(B\) is nonzero, then
\(x_j\notin I_X\). Indeed, membership in the saturation
would give \(\mathfrak m^b x_j\subseteq K\), hence
\(t_0^b x_j\in K_k\), forcing zero after \(t_0=1\).
The certificate is a nonzero algebra element, not a nonzero
value on a reduced point; it may itself be nilpotent.

Run the specified preprocessing on every speculative branch,
rejecting constants. Form its deterministic candidate tuples of
degree sum in \([N+1,N+1+E]\) by
Lemma~\ref{c6sat:profiles}, and sample centers with the exact
Macaulay test above. The construction is defined even for branches
of incorrect saturation; a passing test still certifies global
regularity and a good center. For every passing tuple and center,
use coordinates \(x=Uz+V(t_0,\ldots,t_n)\), and on the grid
\[
 \Gamma_1=\{0,e_1,\ldots,e_n\}\subseteq k^n
\]
form the full fiber algebra
\[
 A_b=k[z]/(f_i(Uz+V(1,b)):1\leq i\leq c).
\]
It has dimension \(\Delta=\prod_i\deg f_i\leq(N+1+E)^c\).
Evaluate every original row in \(A_b\) by binary powering,
then quotient by the ideal generated by those values to obtain
\(B_b\). For an algebra basis \(v_1,\ldots,v_\Delta\),
that ideal is the linear span of all \(v_lu_i\), so this is
exact finite-dimensional linear algebra.
Collect in \(C\) the coordinate indices with a nonzero image in
some \(B_b\), over all tested branches.
Every such algebra is a quotient of the displayed original-equation
algebra, so each index in \(C\) is safe independently of
which branch supplied it.

For completeness, consider a regular candidate on the true branch
with a passing center. Its ideal \(J\) lies in \(I_X\).
The graded module \(M=S_k/I_{X_k}\) is finite free over
\(k[t]\), with a homogeneous basis of nonnegative degrees,
by Lemma~\ref{c6sat:fibres}. On \(t_0=1\), the original
ideals \(K_k\) and \(I_{X_k}\) agree by saturation.
Therefore \(B_b=M\otimes_{k[t]}k_{(1,b)}\).
In the free basis, the coefficient polynomials of a degree-one
coordinate have degrees at most one. A nonzero class \(x_j\)
has a nonzero such coefficient. Dehomogenization at \(t_0=1\)
is injective in its fixed degree, and \(0,e_1,\ldots,e_n\)
detect every affine linear polynomial over every field.
Thus this grid certifies every \(j\notin H_X\).
On this event \(C\) is exactly the complement of \(H_X\).

Reprocess the original list, dividing only by coordinates in \(C\)
and retaining the fixed digit and relation conventions. All operations
now preserve the original saturation, whether or not \(C\) is
complete. Run Theorem~\ref{c6sat:bounded-excess} on the safe
list. Every output is correct. If discovery succeeded on the
true branch, this list is exactly \(K^\circ\), so the
bounded-excess assumption applies.

Give discovery and final recovery failure budgets \(2^{-a-1}\)
each. Only one regular candidate of the true branch is needed for
discovery; other branches cannot give false coordinate certificates.
The same center-minor bound gives that stage its budget.
The union bound for the two stages gives \(2^{-a}\).
All trials are bounded, and failure is a distinguished output.
The grid has \(n+1\leq N+1\) fibers.

The interleaving bound of Theorem~\ref{c6sat:zero-sum} controls
all speculative lists before rejection, including affine row splits
and support increases. Maximal content is removed in batches.
The number of protected sets, profiles, fiber points, field dimensions
and systems is polynomial for fixed \(p,c,E\).
Original large exponents are only used in binary powers of
finite-algebra elements. This proves the bit bound and the assertion
that the only random data are projection centers.
\end{proof}

\subsection{Deterministic recovery from a processed linear prefix}

The following refinement of
Theorem~\ref{c6sat:certified-preprocessing} is deterministic.
Its extra ingredient is an efficient restriction test for a sparse
polynomial modulo a fixed number of linear forms.
The coefficient-space compression used below is the ordered-matrix
form of the linear-algebra principle underlying the branching-program
identity test of
Raz and Shpilka~\cite[Section 2.2, Claim 3 and Theorem 4]{C6RazShpilka2005}.
We give the complete specialized construction and proof.

\begin{lemma}[Sparse restriction modulo a fixed linear prefix]
\label{c6sat:linear-restriction}
Let \(r\) be fixed. Over an explicitly represented finite field \(k\),
let \(L_1,\ldots,L_r\) be independent linear forms in \(s+r\)
variables, and let \(G\) be a homogeneous sparse polynomial of
positive numerical degree \(\delta\) and support \(T\).
One can decide
\[
G\in(L_1,\ldots,L_r)
\]
deterministically with polynomially many field operations in
\(s,T,\delta\). If \(G\) does not belong to this ideal and an explicit
extension \(k'\) has more than \(\delta\) elements, one can
deterministically find
\[
w\in\ker(L_1,\ldots,L_r)(k'),
\qquad G(w)\ne0,
\]
with polynomially many operations in \(k'\).
\end{lemma}

\begin{proof}
Gaussian elimination, followed by a coordinate permutation, expresses
the pivot variables as
\[
y_j=\ell_j(z)=\sum_{i=1}^{s}a_{ji}z_i
\qquad(1\le j\le r).
\]
The substitution map \(k[y,z]\longrightarrow k[z]\) has kernel
\((L_1,\ldots,L_r)\). Each sparse term of \(G\) restricts to
\[
b z^\beta\prod_{j=1}^{r}\ell_j(z)^{\alpha_j},
\qquad |\alpha|+|\beta|=\delta.
\]
We represent this polynomial without expanding it densely in the
\(s\) free variables.

For this term use the state set
\[
\mathcal S_\alpha=\prod_{j=1}^{r}\{0,\ldots,\alpha_j\}.
\]
For each variable \(z_i\), let \(M_i(z_i)\) be the matrix on these
states whose entry from \(u\) to \(v\) is zero unless \(v\ge u\)
coordinatewise, and otherwise is
\begin{equation}
\label{c6sat:linear-transfer}
M_i(z_i)_{u,v}
 =
z_i^{\beta_i+|v-u|}
\prod_{j=1}^{r}
 \binom{\alpha_j-u_j}{v_j-u_j}a_{ji}^{v_j-u_j}.
\end{equation}
The binomial coefficients are ordinary integers mapped to \(k\);
no division in \(k\) is used.

The entry from state \(0\) to state \(\alpha\) of
\(M_1(z_1)\cdots M_s(z_s)\), multiplied by \(b\), is exactly the
restricted term. Indeed, a path distributes \(\alpha_j\) copies of
the \(j\)-th linear form among the \(s\) free variables.
For each \(j\), the product of successive residual binomial
coefficients is the multinomial coefficient of that distribution.
The fixed monomial contributes \(z_i^{\beta_i}\) at stage \(i\).
The path expansion therefore gives precisely the multinomial
expansion over the integers and hence in every characteristic.

Taking the block-diagonal sum over all \(T\) input terms yields
a row vector \(u\), a column vector \(v\), and univariate matrices
\(A_i(z_i)\) such that
\begin{equation}
\label{c6sat:linear-ordered-product}
\overline G(z)=G(\ell(z),z)
 =uA_1(z_1)\cdots A_s(z_s)v.
\end{equation}
The total matrix width satisfies
\[
w\le T(\delta+1)^r,
\]
and every entry has degree at most \(\delta\) in its one variable.
Thus the representation has polynomial size at fixed \(r\).

Write \(A_i(z_i)=\sum_{t=0}^{\delta}A_{i,t}z_i^t\).
Starting with \(U_0=\operatorname{span}_k\{u\}\), compute
\begin{equation}
\label{c6sat:linear-span}
U_i=
\operatorname{span}_k
\{aA_{i,t}:a\in U_{i-1},\ 0\le t\le\delta\}.
\end{equation}
Only a basis of \(U_{i-1}\), of size at most \(w\), is needed.
Gaussian elimination maintains a basis of \(U_i\).
Inductively, \(U_i\) is exactly the span of the coefficient vectors
of the row-vector polynomial \(uA_1(z_1)\cdots A_i(z_i)\).
The induction holds because a new variable occurs only at its own
stage. Consequently
\[
\overline G=0
\quad\Longleftrightarrow\quad
av=0\text{ for every vector }a\text{ in a basis of }U_s.
\]
This is a deterministic polynomial-time identity test.

For completeness, its relation to branching-program identity testing
is exact: replace \(z_i^t\) at layer \(i\) by a distinct formal
symbol \(X_{i,t}\). Ordered words
\(X_{1,t_1}\cdots X_{s,t_s}\) correspond bijectively to exponent
tuples \((t_1,\ldots,t_s)\). Formal vanishing is therefore preserved,
and \eqref{c6sat:linear-span} compresses the coefficient vectors of
the successive layers.

Now assume \(\overline G\ne0\). Fix \(\delta+1\) distinct elements
of \(k'\), and assign the \(z_i\) successively from this set.
For each proposed value, the assigned prefix in
\eqref{c6sat:linear-ordered-product} becomes a numerical row vector,
so the same identity test applies to the remaining suffix.
At least one proposed value leaves a nonzero polynomial:
otherwise each coefficient in the remaining variables would be
a polynomial of degree at most \(\delta\) vanishing at
\(\delta+1\) distinct elements, and would be zero.
This is the univariate Vandermonde criterion over \(k'\).
There are at most \(s(\delta+1)\) tests. The resulting free-coordinate
vector lifts to \(w\) in the common linear kernel with \(G(w)\ne0\).
It is nonzero because \(G\) is homogeneous of positive degree.
\end{proof}

\begin{corollary}[A deterministic processed linear prefix]
\label{c6sat:certified-linear}
Fix a prime \(p\), a codimension \(c\ge2\), and \(E\ge0\).
Let \(K\subset S=\mathbb F_p[x_0,\ldots,x_N]\) be given by a
homogeneous sparse list with binary exponents, and suppose
\[
K^{\mathrm{sat}}=I_X
\]
for a smooth geometrically integral anticanonical global complete
intersection \(X\subset\mathbb P^N_{\mathbb F_p}\) of dimension
\(n=N-c\ge1\). Put
\[
H_X=\{j:x_j\in I_X\},
\qquad K^\circ=\mathcal P_{H_X}(K),
\]
using the fixed preprocessing convention.
Suppose that, after some finite field extension, the actual ideal
\(K^\circ\) contains a homogeneous regular sequence of length \(c\)
and total degree at most \(N+1+E\). Neither the sequence, its degree
profile, its extension field nor \(H_X\) is supplied.
If
\[
\dim_{\mathbb F_p}(K^\circ)_1=c-1,
\]
the coherent Frobenius scalar on \(H^n(X,\mathcal O_X)\) is
computable deterministically in polynomial bit time in the written
sparse input length. All coordinate divisions accepted for saturation
recovery are certified from the original equations using at most
\(N+1\) fibers for each tested tuple and center.
\end{corollary}

\begin{proof}
Write \(L_{\mathrm{in}}\) for the complete input length and put
\[
r=c-1,\qquad d_0=N-c+2=n+2,\qquad R=d_0+E.
\]
All polynomial bounds below allow their constants and exponents to
depend on the fixed parameters \(p,c,E\).

\paragraph{The coordinate count and protected sets.}
The \(c\) positive minimal defining degrees of \(I_X\) sum to
\(N+1>c\). Hence
\begin{equation}
\label{c6sat:linear-I1}
\dim_{\mathbb F_p}(I_X)_1\le c-1=r,
\qquad |H_X|\le r.
\end{equation}
Every coordinate occurs in the original sparse list.
If \(x_j\) did not occur, its coordinate vertex would satisfy all
the original homogeneous equations and thus lie on \(X\).
On the chart \(x_j=1\), every original equation of degree at least
two has zero linear part there. The linear parts of the degree-one
equations have rank at most \(c-1\), by
\eqref{c6sat:linear-I1}. The tangent space at that vertex would
have dimension at least \(N-c+1=n+1\), contradicting smoothness.
Therefore
\[
N+1\le L_{\mathrm{in}}.
\]
A total implementation first checks this numerical bound before
allocating coordinate arrays.

Enumerate all \(H\subseteq\{0,\ldots,N\}\) with \(|H|\le r\).
There are \(O_c((N+1)^r)\) such sets, including \(H_X\).
Compute each speculative \(\mathcal P_H(K)\), rejecting a nonzero
constant. The established preprocessing bounds apply to every
positive-degree branch: support is at most
\(16T_0\max\{1,\log_p D_0\}\), and both the output length and bit cost
are polynomial in the written input. In particular,
\(\log D_0=O(L_{\mathrm{in}})\).
A speculative list is used only to propose coordinate certificates;
its containment in \(I_X\) is not presumed.

\paragraph{A bounded-degree row on the true branch.}
On the true branch put \(M=K^\circ\).
The linear-prefix promise and \eqref{c6sat:linear-I1} give
\[
M_1=(I_X)_1.
\]
Choose an \(\mathbb F_p\)-basis \(L_1,\ldots,L_r\), and let
\(W=(L_1,\ldots,L_r)\).
The minimal defining degrees of \(I_X\) are now \(r\) ones
and one remaining degree \(d_0\). Consequently \(S/W\) is a
polynomial ring on \(d_0\) variables and \(I_X/W\) is principal,
generated in degree \(d_0\). Every homogeneous element of
\(I_X\setminus W\) therefore has degree at least \(d_0\).

There is a displayed row \(G\) of \(M\) with
\begin{equation}
\label{c6sat:linear-row}
d_0\le\delta:=\deg G\le R,\qquad G\notin W.
\end{equation}
To see this using only the actual-ideal promise, let
\(a_1,\ldots,a_c\) be the promised regular sequence after extension.
They cannot all lie in the extended ideal \(W\), which has height
\(c-1\). A member outside it has degree at most
\[
(N+1+E)-(c-1)=R,
\]
because the other members have positive degree.
A homogeneous expression of that member in the displayed generators
uses only rows of at most this degree. If all those rows lay in
\(W\), so would the member. Thus one such row lies outside \(W\).
Membership in an \(\mathbb F_p\)-linear ideal is unchanged by
field extension, and the preceding lower bound proves
\eqref{c6sat:linear-row}.

On each speculative branch, compute the span of its degree-one rows.
Discard branches whose rank is not \(r\).
Apply Lemma~\ref{c6sat:linear-restriction} to its rows of degrees
in \([d_0,R]\), retaining the first row outside the linear ideal.
Discard the branch if no row passes. These tests are polynomial
because \(r\) is fixed and \(R=O_{c,E}(N)\). The true branch passes.

\paragraph{An explicit field and good center.}
Choose the smallest positive integer \(m\) satisfying
\[
p^m>R,\qquad m\equiv1\pmod{p-1},
\]
where the congruence is vacuous for \(p=2\), and let
\(k'=\mathbb F_{p^m}\). Then \(m=O_p(\log(R+2))\) and
\(|k'|=O_p(R+1)\). A representation of \(k'\) is found
deterministically by enumerating monic degree-\(m\) polynomials over
\(\mathbb F_p\), of which there are \(p^m=O_p(R+1)\).
A candidate is irreducible exactly when it has no irreducible factor
of degree at most \(m/2\); one may test this by
\[
\gcd(f,T^{p^j}-T)=1
\qquad(1\le j\le\lfloor m/2\rfloor).
\]
All powers are computed modulo \(f\).
A reducible degree-\(m\) polynomial has such a factor, whereas an
irreducible degree-\(m\) polynomial does not. The elementary
existence theorem for finite fields ensures that the enumeration
finds one. This has polynomial bit cost at fixed \(p\).

For each retained branch, Lemma~\ref{c6sat:linear-restriction} gives
\[
w\in V_0:=\ker(L_1,\ldots,L_r)(k'),
\qquad G(w)\ne0.
\]
Choose a vector-space complement \(U_0\) to \(V_0\), of dimension
\(r\). The tuple
\[
J=(L_1,\ldots,L_r,G)
\]
is regular, since \(S/W\) is a polynomial domain and \(G\notin W\).
The projective \((c-1)\)-plane
\begin{equation}
\label{c6sat:linear-centre}
\mathcal Z=\mathbb P(U_0\oplus k'w)
\end{equation}
is disjoint from \(V(J)\). Its intersection with
\(\mathbb P(V_0)\) is exactly \([w]\), where \(G\) is nonzero.
Equivalently, on this center the \(r\) restricted linear forms
force the first \(r\) center coordinates to zero, and the remaining
restriction of \(G\) is \(G(w)\) times the \(\delta\)-th power of
the last coordinate. This gives an exact, polynomial-time center
certificate, including on speculative branches.

Complete the center columns \(U\) to an invertible matrix
\([U\ V]\), and use coordinates
\[
x=Uz+Vt,\qquad t=(t_0,\ldots,t_n).
\]
The finite-projection construction of Lemma~\ref{c6sat:fibres}
has fiber length \(\delta\) and regularity bound \(\delta-1\).
Every specified fiber is computed in the fixed \(c\) center
variables, with polynomial cost. Substitution of the selected
degree-\(\delta\) row into those \(c\) affine variables has only
polynomially many monomials; the many-free-variable substitution
was already handled by the preceding matrix construction.

\paragraph{Coordinate certificates from the original equations.}
The fact that a speculative tuple is regular does not establish
\(J\subseteq I_X\). To obtain safe information, use
\[
\Gamma_1=\{0,e_1,\ldots,e_n\}\subset(k')^n.
\]
For each \(a=(a_1,\ldots,a_n)\in\Gamma_1\), compute the entire
finite algebra
\[
A_a=
S_{k'}/(J,t_0-1,t_1-a_1,\ldots,t_n-a_n).
\]
Evaluate every original row of \(K\) in \(A_a\), using binary
powering for all its exponents. Form the ideal generated by those
values by spanning their products with the basis of \(A_a\), and
take the quotient \(B_a\). Retain all nilpotents; no reduction
to the support of a fiber is made.
Let \(C\) be the coordinate indices whose classes are nonzero in
at least one \(B_a\).

Every such certificate is sound, without any containment hypothesis
on \(J\). If \(x_j\in I_X=K^{\mathrm{sat}}\), there is \(b\) with
\(\mathfrak m^b x_j\subseteq K\). Since \(t_0\) is a linear form,
\(t_0^b x_j\in K_{k'}\). Setting \(t_0=1\) makes the class of \(x_j\)
zero in every \(B_a\). Thus
\begin{equation}
\label{c6sat:linear-safe-set}
C\subseteq\{0,\ldots,N\}\setminus H_X.
\end{equation}

On the true branch, \(J\subseteq M\subseteq I_X\), so its good
center is disjoint from \(X\).
Lemma~\ref{c6sat:fibres}, applied to a minimal complete-intersection
presentation of \(I_X\), gives a graded free basis of \(S_{k'}/I_{X,k'}\)
over \(k'[t_0,\ldots,t_n]\), with nonnegative basis degrees.
The coefficients of a degree-one coordinate in this basis have
degrees at most one. After \(t_0=1\), they are affine-linear
functions of \(a\), and their values on \(\Gamma_1\) determine them.
The free basis survives every fiber, including a nonreduced fiber.
Moreover \(K\) and \(I_X\) agree on the chart \(t_0=1\), since a
saturation relation \(t_0^b f\in K_{k'}\) becomes \(f\in K_{k'}\)
there. Therefore the algebras \(B_a\) on this branch are exactly
the corresponding fibers of \(X\), and
\begin{equation}
\label{c6sat:linear-complete-set}
C=\{0,\ldots,N\}\setminus H_X.
\end{equation}
There are \(n+1\le N+1\) fibers in this coordinate certificate.

\paragraph{Safe reprocessing and a new final tuple.}
Reprocess the original input, allowing coordinate-content divisions
only at the indices in \(C\):
\[
K_{\mathrm{safe}}
=
\mathcal P_{\{0,\ldots,N\}\setminus C}(K).
\]
Every such coordinate is nonzero in the domain \(S/I_X\),
by \eqref{c6sat:linear-safe-set}. The established preprocessing
rules consequently give
\begin{equation}
\label{c6sat:linear-safe-ideal}
K\subseteq K_{\mathrm{safe}}\subseteq I_X,
\qquad K_{\mathrm{safe}}^{\mathrm{sat}}=I_X.
\end{equation}
On the true branch, the fixed convention and
\eqref{c6sat:linear-complete-set} give exactly
\(K_{\mathrm{safe}}=K^\circ\).

Compute the degree-one rank of this safe list and reject the branch
if it is not \(r\). If it is \(r\), its linear space equals
\((I_X)_1\), by \eqref{c6sat:linear-I1}.
Find a safe row of degree in \([d_0,R]\) outside that linear ideal
using Lemma~\ref{c6sat:linear-restriction}; reject if none exists.
Construct a new tuple
\[
J_{\mathrm{safe}}=(L_1,\ldots,L_r,G_{\mathrm{safe}})
 \subseteq K_{\mathrm{safe}}\subseteq I_X
\]
and a new good center by \eqref{c6sat:linear-centre}.
The original speculative tuple is not used as the final tuple.
All these steps succeed on the true branch by
\eqref{c6sat:linear-row} and
\eqref{c6sat:linear-complete-set}.

\paragraph{The residual line and Cartier scalar.}
Let \(\delta=\deg G_{\mathrm{safe}}\) and
\(e=\delta-d_0\), so that \(0\le e\le E\) and the total tuple
degree is \(N+1+e\). The residual simplex grid in
Lemma~\ref{c6sat:residual-grid}, computed with this safe tuple,
gives exactly
\[
U=(J_{\mathrm{safe}}:K_{\mathrm{safe}})_e.
\]
It has \(\binom{n+e}{e}\) fibers. The space \(S_e\) has dimension
\(\binom{N+e}{e}\); both numbers are polynomial at fixed \(E\).
Every high-degree safe row is evaluated on these fibers by binary
powering in their finite algebras.

Lemma~\ref{c6sat:annihilator-trace} gives
\[
\dim_{k'}U/(J_{\mathrm{safe}})_e=1.
\]
The space \((J_{\mathrm{safe}})_e\) is the span of
\(L_jS_{e-1}\), since \(e<\delta\); for \(e=0\) this span is zero.
Choose \(q\in U\) with nonzero class modulo that space.
Compute
\[
h=
\mathcal T\!\left(
q(L_1\cdots L_rG_{\mathrm{safe}})^{p-1}
\right),
\]
where \(\mathcal T\) keeps exponent residue
\((p-1,\ldots,p-1)\), subtracts that residue, divides the
exponents by \(p\), and takes \(p\)-th roots of coefficients.
The input degree is
\[
e+(p-1)(N+1+e)=pe+(p-1)(N+1),
\]
so \(h\) is homogeneous of degree \(e\).
The preserved line determines the unique \(\lambda\in k'\) with
\begin{equation}
\label{c6sat:linear-cartier}
h\equiv\lambda q\pmod{(J_{\mathrm{safe}})_e}.
\end{equation}
Both \(h\) and this scalar are computable by polynomially sized
sparse multiplication and Gaussian elimination:
\(p,c,E\) are fixed, each \(L_j\) has at most \(N+1\) terms,
the selected row has polynomial support, and
\(\operatorname{supp}(q)\le\binom{N+e}{e}\).

The tuple, safe ideal and determinant line are defined over
\(\mathbb F_p\), although the chosen \(q\) and center may be
defined over \(k'\). Let \(q_0\) be a nonzero prime-field
generator of the line, and let \(\alpha\in\mathbb F_p\)
be its scalar under the induced Cartier operation.
Lemma~\ref{c6sat:annihilator-trace} identifies \(\alpha\) with
the required coherent Frobenius scalar of \(X\).
Writing \(q=bq_0\) on the line, Cartier semilinearity gives
\[
\lambda=\alpha b^{1/p-1}.
\]
Its norm is
\[
\operatorname N_{k'/\mathbb F_p}(\lambda)=\alpha^m=\alpha.
\]
Indeed, the norm of \(b\) lies in \(\mathbb F_p^\times\),
where taking a \(p\)-th root is the identity, and
\(m\equiv1\pmod{p-1}\). The equality also holds for
\(\alpha=0\). Return this norm, computed by binary powering.

\paragraph{Soundness, completeness and bit cost.}
The algorithm tries the finitely many protected sets in a fixed order
and returns the first scalar produced by the safe recovery stage.
If a required rank or membership test fails, it continues to the
next branch. Every scalar it returns on the geometric promise
is correct: \eqref{c6sat:linear-safe-ideal} holds, the final tuple
is regular and belongs to the safe ideal, its center is good,
the residual grid is exact, and
\eqref{c6sat:linear-cartier} followed by the norm recovers
the prime-field scalar.

On the additional linear-prefix promise, the enumerated branch
\(H_X\) passes the row tests, certifies every safe coordinate,
reprocesses to \(K^\circ\), and completes the final recovery.
Thus the procedure cannot exhaust all branches without returning
a scalar.

There are polynomially many protected sets and each preprocessing
run has polynomial bit cost. The row degree is at most
\(R=O_{c,E}(N)\); the restriction matrices have width at most
\(T(R+1)^{c-1}\); their span computations and greedy
specializations are polynomial. The explicit extension has degree
\(O_p(\log(R+2))\). Each fiber has length \(\delta=O(N)\)
and is computed in \(c\) fixed variables. The coordinate grid has
\(n+1\) points and the residual grid has polynomial size at fixed
\(E\). Large binary exponents affect only the number of repeated
squarings in these polynomial-dimensional algebras.
Finally \(N+1\le L_{\mathrm{in}}\). These bounds prove the
claimed polynomial bit cost without bounding the other numerical
input degrees.

All loops and linear algebra have these fixed polynomial bounds
on speculative branches as well. A total implementation rejects
failed dimension tests rather than waiting for a geometric promise
to become true. The larger residual grid is used for the colon
line, not for coordinate-division certification; the latter always
uses at most \(N+1\) original-equation fibers.
\end{proof}

\paragraph{Combination with bounded-excess recovery.}
Run the deterministic search of
Corollary~\ref{c6sat:certified-linear} first, returning a failure
symbol if all its bounded branches reject. On the full geometric
promise every scalar it returns is correct. If it returns failure,
invoke Theorem~\ref{c6sat:certified-preprocessing} with confidence
parameter \(a\).
The resulting algorithm has polynomial bit cost in the sparse input
length and \(a\), returns a correct scalar or failure, and has failure
probability at most \(2^{-a}\).
Repetition has expected polynomial bit cost. Its only random choices
are the projection centers in that established theorem; all accepted
coordinate divisions retain the original-equation certificates.
The other input degrees remain unrestricted.
Under \(\dim(K^\circ)_1=c-1\), the preliminary phase succeeds
deterministically, before any random choice.
Thus the bounded-excess recovery theorem retains all its probability,
certification and bit-cost conclusions, and its linear-prefix case
is deterministic by the corollary above.

\section{Explicit cofactors and linear prefixes}
\label{sec:explicit-cofactors-linear-prefixes}

The principal saturation problem admits several different kinds of
recovery. A bound on every total cofactor degree gives a linear system
whose entire solution space is one line. A bound on one selected
cofactor gives an exact polynomial evaluation algorithm. A support
bound then makes that cofactor explicitly recoverable. Smoothness also
provides a rational evaluation algorithm without numerical degree
bounds. These distinctions matter when the displayed exponents are
written in binary.

Throughout the principal part of this section, put
\[
 S=\mathbb F_p[x_0,\ldots,x_N],\qquad
 \mathfrak m=(x_0,\ldots,x_N),\qquad \delta=N+1,
 \qquad K=(f_1,\ldots,f_s).
\]
The prime \(p\) is fixed. The nonzero homogeneous polynomial \(g\)
has degree \(\delta\), and its projective hypersurface is smooth,
geometrically integral and of positive dimension; thus \(N\geq2\).
The input is a sparse homogeneous list satisfying
\(K:\mathfrak m^\infty=(g)\). Zero rows can be removed and their
zero cofactors restored at the end. Write
\[
 f_i=gh_i,\qquad b_i=\deg f_i-\delta,
 \qquad t_i=\#\operatorname{supp}(f_i).
\]
The polynomial \(g\) and the cofactors \(h_i\) are unknown.
The quantity \(L\) denotes the complete sparse bit length, including
coefficients, variable indices and binary exponents. A polynomial bound
in a degree parameter means dependence on its numerical value.

The scalar to be recovered is the action of absolute Frobenius on the
one-dimensional space
\(H^{N-1}(V(g),\mathcal O_{V(g)})\) over \(\mathbb F_p\).
Katz's coefficient formula identifies it as
\begin{equation}
 \alpha=[(x_0\cdots x_N)^{p-1}]g^{p-1}.
 \label{eq:cofactor-frobenius-coefficient}
\end{equation}
This scalar is unchanged when \(g\) is multiplied by an element of
\(\mathbb F_p^*\).
The identification is Katz's Algorithm~(2.3.7.14) and Special
Case~(2.3.7.17) \cite[pp.~35--36]{C6Katz1972}.

\subsection{The common cofactor line and the Cartier coefficient}

\begin{lemma}[Consequences of principal saturation]
\label{lem:principal-cofactor-unit-ideal}
The ideal \((h_1,\ldots,h_s)\) contains a power of
\(\mathfrak m\). In particular its homogeneous generators have
greatest common divisor one. After dehomogenization at \(x_0=1\),
the polynomials
\[
 F_i(z)=f_i(1,z),\qquad G(z)=g(1,z),\qquad H_i(z)=h_i(1,z)
\]
satisfy \(F_i=GH_i\) and \((H_1,\ldots,H_s)=(1)\).
Moreover
\begin{equation}
 \deg_{x_j}g\geq N\quad(0\leq j\leq N),
 \qquad N+1\leq L.
 \label{eq:cofactor-coordinate-degree}
\end{equation}
\end{lemma}

\begin{proof}
Because \(g\in K:\mathfrak m^\infty\), some \(a\geq0\)
satisfies \(\mathfrak m^a g\subseteq K=g(h_1,\ldots,h_s)\).
Cancellation in the polynomial domain gives
\(\mathfrak m^a\subseteq(h_1,\ldots,h_s)\). A common divisor
of all the \(h_i\) divides both \(x_0^a\) and \(x_1^a\),
and is a unit. Dehomogenizing the membership of \(x_0^a\) gives
the asserted unit-ideal identity.

Let \(e_j\) be the \(j\)-th coordinate point. If
\(g(e_j)\ne0\), the monomial \(x_j^{N+1}\) occurs in \(g\).
If \(g(e_j)=0\), smoothness gives a nonzero partial derivative
at \(e_j\). The derivative with respect to \(x_j\) vanishes
there, since the coefficient of \(x_j^{N+1}\) is zero.
Consequently \(x_j^N x_k\) occurs for some \(k\ne j\).
This argument works in every characteristic. In either case
\(\deg_{x_j}g\geq N\). Degrees in one variable add in products
over a domain, so every nonzero \(f_i=gh_i\) involves every
coordinate. All \(N+1\) variable indices must therefore occur
in the sparse input, proving the last bound.
\end{proof}

\begin{lemma}[Coefficient extraction from one explicit cofactor]
\label{lem:cofactor-cartier-extraction}
Define the \(\mathbb F_p\)-linear operator on monomials by
\[
 \mathcal T(x^\nu)=
 \begin{cases}
 x^{(\nu-(p-1)\mathbf1)/p},&
       \nu_j\equiv p-1\pmod p\text{ for every }j,\\
 0,&\text{otherwise},
 \end{cases}
 \qquad \mathbf1=(1,\ldots,1).
\]
If \(v=\lambda h_j\) with \(\lambda\in\mathbb F_p^*\),
then
\begin{equation}
 \mathcal T(vf_j^{p-1})=\alpha v.
 \label{eq:cofactor-cartier-eigenvector}
\end{equation}
For any nonzero coefficient \(c=[x^\beta]v\), it follows that
\begin{equation}
 \alpha=
 \frac{[x^{p\beta+(p-1)\mathbf1}]\,v f_j^{p-1}}{c}.
 \label{eq:cofactor-sparse-scalar}
\end{equation}
If \(v\) is given as an explicit sparse list, the numerator uses
at most \(t_j^{p-1}\#\operatorname{supp}(v)\) ordered term choices.
\end{lemma}

\begin{proof}
The definition on monomials and the identity \(a^p=a\) in
\(\mathbb F_p\) give
\(\mathcal T(AB^p)=B\mathcal T(A)\). A monomial of
\(g^{p-1}\) which survives \(\mathcal T\) has each exponent
at least \(p-1\), while its total degree is
\((N+1)(p-1)\). Every exponent must therefore equal
\(p-1\), and \(\mathcal T(g^{p-1})=\alpha\).
Since \(vf_j^{p-1}=g^{p-1}v^p\), the operator identity proves
\eqref{eq:cofactor-cartier-eigenvector}. Reading the coefficient
at \(x^\beta\) gives \eqref{eq:cofactor-sparse-scalar}.
To evaluate its numerator, choose one term of \(v\) and an
ordered \((p-1)\)-tuple of terms of \(f_j\); retain precisely
the choices with the prescribed exponent sum. Exponent comparison
and addition use their binary representations.
\end{proof}

\begin{theorem}[All cofactors of bounded total degree]
\label{thm:bounded-total-cofactor-recovery}
Fix \(p\) and \(B\geq0\). If every nonzero input row satisfies
\(\delta\leq\deg f_i\leq\delta+B\), the entire cofactor tuple
\((h_i)\), up to a common nonzero \(\mathbb F_p\)-scalar, and
the coherent Frobenius scalar are computable in deterministic
polynomial bit time. More generally, tuple recovery has cost polynomial
in \(L\) and
\[
 U=\sum_{i=1}^s\binom{N+b_i}{b_i}.
\]
One component then computes the scalar by at most
\(t_j^{p-1}\binom{N+b_j}{b_j}\) term choices. The algorithm
does not expand \(g\).
\end{theorem}
Here the degree bounds concern the displayed input rows. For bounds that
hold only after preprocessing, see
Corollary~\ref{cor:residual-cofactor-recovery} and
Counterexample~\ref{ce:postprocessed-original-cofactor-output}.

\begin{proof}
For each \(i\), introduce the coefficients of an unknown homogeneous
form \(v_i\) of degree \(b_i\). Impose the polynomial identities
\[
 f_1v_i-f_iv_1=0\qquad(2\leq i\leq s).
\]
Their coefficients form a homogeneous linear system over
\(\mathbb F_p\) with \(U\) columns. Each product is obtained
by multiplying the known sparse list by the complete degree-\(b_i\)
monomial list and collecting equal binary exponent vectors. The total
number of contributions is at most
\[
 \sum_{i=2}^s
 \left(t_1\binom{N+b_i}{b_i}
       +t_i\binom{N+b_1}{b_1}\right).
\]
It is polynomial in \(L,U\), as are the bit lengths and Gaussian
elimination.

The true tuple is a nonzero solution. Every solution satisfies
\(v_i=q h_i\) in the fraction field, with \(q=v_1/h_1\).
Write \(q=a/b\) in lowest terms. Since every \(v_i\) is a
polynomial, \(b\) divides each \(h_i\). The preceding lemma
makes \(b\) a unit. Thus \(q\) is a polynomial; the prescribed
homogeneous degrees force it to be a scalar. This also covers a
zero solution, for which the scalar is zero. The kernel is exactly
one line. When \(s=1\), the unit-ideal conclusion already forces
\(h_1\) to be a nonzero constant, so the unconstrained coefficient
space in that case is likewise one-dimensional.

Select a nonzero kernel vector over \(\mathbb F_p\), for example
by normalizing its first nonzero coefficient to one. Its components
have one common scalar factor. Lemma~\ref{lem:cofactor-cartier-extraction}
then gives the scalar and its term bound. For fixed \(B\),
\(U\leq s\binom{N+B}{B}\) is polynomial in \(L\), by
\eqref{eq:cofactor-coordinate-degree}.
\end{proof}

\subsection{Polynomial and rational cofactor evaluation}

\begin{lemma}[An exact polynomial oracle from a selected low-degree row]
\label{lem:cofactor-line-gcd-oracle}
Suppose \(F_i=GH_i\in\mathbb F_p[z_1,\ldots,z_n]\), with
\((H_1,\ldots,H_s)=(1)\), and a selected nonzero sparse input
\(F_j\) has total degree at most \(D\). Over an explicitly
represented finite extension \(k/\mathbb F_p\) with \(|k|>D\),
one can find \(a\in k^n\) with \(F_j(a)\ne0\) and evaluate
exactly
\[
 P_j(z)=H_j(z)/H_j(a).
\]
The construction and each query have bit cost polynomial in \(D\),
the complete sparse input and query lengths, and the field
representation. There is no numerical degree bound on the other
inputs.
\end{lemma}

\begin{proof}
Specialize the variables of the known sparse polynomial \(F_j\)
one at a time. At each stage the current polynomial is nonzero and
has degree at most \(D\). View it as a polynomial in the remaining
variables whose coefficients are polynomials in the next variable.
One coefficient is a nonzero univariate polynomial of degree at most
\(D\), so at most \(D\) substitutions can make the whole current
polynomial zero. Testing any \(D+1\) distinct field elements and
collecting the specialized sparse list finds a successful value.
Specialization never increases support. Variables absent from \(F_j\)
can be assigned zero without a search. Thus this step produces the
required anchor \(a\) with the asserted cost, also when variable
indices are sparsely encoded.

For a query \(z\), use the affine line
\(\ell(t)=a+t(z-a)\) and put
\[
 M(t)=F_j(\ell(t)),\qquad
 G_\ell(t)=G(\ell(t)),\qquad H_{i,\ell}(t)=H_i(\ell(t)).
\]
The polynomial \(M\) is nonzero, has degree at most \(D\),
and satisfies \(M(0)\ne0\). It can be expanded as a univariate
polynomial of numerical degree at most \(D\). For each remaining
row compute only
\[
 R_i(t)=F_i(\ell(t))\bmod M(t).
\]
A sparse monomial contributes a product of binary powers of the
linear polynomials \(a_\nu+t(z_\nu-a_\nu)\) in the ring
\(k[t]/(M)\). All intermediate remainders have degree below
\(D\). In particular a very large input exponent is never expanded
as a univariate degree.

The unit-ideal relation for the \(H_i\) remains a unit-ideal
relation on this line. Hence
\[
 \gcd_i F_i(\ell(t))\sim G_\ell(t),
\]
where \(\sim\) means equality up to a nonzero constant. The
polynomial \(G_\ell\) is nonzero because \(M(0)\ne0\).
Compute the monic gcd
\(d=\gcd(M,R_1,\ldots,R_s)\) and put \(Q=M/d\).
Then \(Q\) is a nonzero constant multiple of \(H_{j,\ell}\),
and
\[
 Q(0)\ne0,\qquad \frac{Q(1)}{Q(0)}=\frac{H_j(z)}{H_j(a)}.
\]
This works when the query equals the anchor, when some restrictions
vanish, and when degrees drop. If \(M\) is constant, the monic
gcd is one and the same formula applies. Dense univariate arithmetic
of degree at most \(D\), Euclidean gcds and modular binary powers
all have the stated cost.
\end{proof}

\begin{lemma}[A rational cofactor oracle without degree bounds]
\label{lem:rational-cofactor-oracle}
Under the principal geometric hypotheses, one can evaluate
simultaneously
\(H_1/H_j,\ldots,H_s/H_j\) over any explicit finite extension,
with a pole symbol exactly at points where \(H_j=0\). Each query
has bit cost polynomial in \(L\) and the explicit field
representation. One can choose an index \(j\) for which
\(H_j(0)\ne0\). No cofactor degree or support bound is required.
\end{lemma}

\begin{proof}
At a query \(z\), first evaluate the vector \((F_i(z))_i\).
If it is nonzero, then \(G(z)\ne0\), and this vector is the
nonzero common scalar \(G(z)\) times \((H_i(z))_i\).
If it is zero, the unit-ideal identity for \((H_i)\) forces
\(G(z)=0\). The affine hypersurface \(G=0\) is smooth, so
some \(\partial_\nu G(z)\) is nonzero. Differentiating gives
\[
 \partial_\nu F_i(z)=H_i(z)\partial_\nu G(z)
 \quad\text{when }G(z)=0.
\]
At least one derivative column
\((\partial_\nu F_i(z))_i\) is therefore nonzero. Find such
a column by testing them. In either case one has an explicitly
computed nonzero vector \(A\) which is a common nonzero scalar
multiple of \((H_i(z))_i\). Return a pole precisely when
\(A_j=0\), and otherwise return all ratios \(A_i/A_j\).
Applying the same procedure at zero and choosing a nonzero component
selects the claimed index.

For completeness, affine smoothness here has no restriction
\(p\nmid\deg g\). If \(G(z)=0\) and its affine partials
all vanish, the homogeneous Euler identity at \((1,z)\) forces
the remaining partial \(\partial_0g(1,z)\) to vanish too,
contradicting projective smoothness. Evaluating a sparse first
derivative requires only reduction of its binary exponent modulo
\(p\), one exponent subtraction, and binary powering. Its support
does not increase. The number of derivative columns is bounded by
\(N\leq L\), proving the cost statement.
\end{proof}

\subsection{A finite sparse interpolation procedure}

\begin{lemma}[Sparse interpolation in every characteristic]
\label{lem:finite-sparse-interpolation}
Let \(P\in k[z_1,\ldots,z_n]\) have total degree at most \(b\)
and at most \(R\) nonzero terms. Given exact evaluations over a
sufficiently large explicit extension of \(k\), one can recover
the sparse list of \(P\) deterministically with
\(\operatorname{poly}(n,b,R)\) field operations and evaluations.
The required field cardinality is polynomial in these numerical
parameters. The assertion holds in every characteristic.

The procedure can be given fixed polynomial loop bounds even without
the support promise: it then returns either a polynomial of degree at
most \(b\) with at most \(R\) terms, or a failure symbol.
Correctness of that returned polynomial is asserted only under the
support promise.
\end{lemma}
The method is the sparse substitution of Klivans and Spielman
\cite[Sections~3 and~6, especially~6.3]{C7KlivansSpielman2001}. Here a
separate variable records each exponent, so that the exponent recovery
works over every finite field. The finite family in the proof also
supplies an explicit verification set for differences with at most
\(2R\) terms.

\begin{proof}
The cases \(n=0\) or \(b=0\) require one constant evaluation;
when \(R=0\), return zero under the zero-support promise.
Assume \(n,b,R\geq1\). Put
\[
 B=b+1,\qquad \ell_0=\lceil\log_2(b+1)\rceil,\qquad
 M=\binom{2R}{2}n\ell_0,\qquad Q=16(M+1)^2.
\]
There are at least \(M+1\) ordinary integer primes at most \(Q\).
Here is an elementary bound sufficient for this assertion. Writing
\(Q=2m\), the central binomial coefficient satisfies
\[
 \binom{2m}{m}\geq\frac{2^Q}{Q+1}.
\]
For each prime \(\ell\leq Q\), its valuation in this binomial
coefficient is at most the number of powers \(\ell^a\leq Q\):
each summand
\(\lfloor2m/\ell^a\rfloor-2\lfloor m/\ell^a\rfloor\)
is zero or one. Thus its entire prime-power contribution is at most
\(Q\), and
\[
 \frac{2^Q}{Q+1}\leq Q^{\pi(Q)},\qquad
 \pi(Q)\geq\frac{Q-\log_2(Q+1)}{\log_2 Q}.
\]
With \(u=M+1\geq1\), the inequalities
\(\log_2u\leq u-1\) and
\(\log_2(16u^2+1)\leq5+2\log_2u\) show that the last
quantity is at least \(u\). One may therefore enumerate integers
up to \(Q\), test their divisors, and retain \(M+1\) primes.
This requires polynomial work in \(M\).

For an exponent vector \(\alpha\) with \(|\alpha|\leq b\),
define its integer encoding
\[
 E(\alpha)=\sum_{i=1}^n\alpha_iB^{i-1},\qquad
 0\leq E(\alpha)<B^n.
\]
This map is injective. For any collection of at most \(2R\)
distinct such vectors, the product of its nonzero pairwise encoding
differences has absolute value less than
\(2^{\binom{2R}{2}n\ell_0}=2^M\).
It has fewer than \(M\) distinct prime divisors. Consequently
one of the selected primes \(\ell\) divides no such difference.
For that prime put
\[
 w_i(\ell)=B^{i-1}\bmod\ell\in\{0,\ldots,\ell-1\}.
\]
The integer labels \(\sum_i\alpha_iw_i(\ell)\) are pairwise
distinct on the collection, because their residues modulo \(\ell\)
are distinct. These auxiliary primes have no relation to the
characteristic of \(k\).

For every selected prime let
\(d_\ell=b(\ell-1)\), and set \(d_*=b(Q-1)\).
Work over a field with more than \(d_*\) elements. The univariate
image
\[
 A_\ell(t)=P(t^{w_1(\ell)},\ldots,t^{w_n(\ell)})
\]
has degree at most \(d_\ell\) and is recovered by ordinary
interpolation at \(d_\ell+1\) distinct values. The union of these
evaluation sets is a hitting set for all nonzero polynomials of total
degree at most \(b\) with at most \(2R\) terms. Indeed, one of
the primes separates that polynomial's support, producing a nonzero
univariate image, which cannot vanish at all its interpolation nodes.

For each prime and each \(i\), interpolate also
\[
 B_{\ell,i}(t,s)=
 P(t^{w_1},\ldots,t^{w_{i-1}},s t^{w_i},
                         t^{w_{i+1}},\ldots,t^{w_n}).
\]
Its separate degrees are at most \(d_\ell\) and \(b\),
so a rectangular interpolation grid has polynomial size. Attempt
to form a candidate as follows. Require \(A_\ell\) to have at
most \(R\) nonzero coefficients. For every label \(e\) in its
support, with coefficient \(c_e\), require the coefficient of
\(t^e\) in every \(B_{\ell,i}\) to be a single monomial
\(c_e s^{a_{e,i}}\). Require no additional \(t\)-labels in
these bivariate polynomials. Check that the vectors
\((a_{e,1},\ldots,a_{e,n})\) are distinct, nonnegative, have
total degree at most \(b\), and have integer weighted label
\(e\). If these conditions hold, form the corresponding sparse
candidate with coefficients \(c_e\); otherwise try the next prime.

For a prime separating the true support, all these tests succeed and
the candidate is exactly \(P\). Verify any candidate against the
oracle on the entire hitting set just constructed. Under the support
promise its difference from \(P\) has at most \(2R\) terms,
so passing this test proves equality. A correct candidate is obtained
for at least one prime, including the zero candidate when \(P=0\).
The number of primes, their sizes, all interpolation degrees, and the
numbers of evaluations are polynomial in \(n,b,R\). The same
finite loops and rejection tests have that bound without the support
promise, and every candidate returned still has the stated degree
and support bounds. The hitting set alone is not claimed to certify
such an off-promise candidate.

In the applications with fixed \(p\), choose the least \(h\)
such that \(p^h\) exceeds all required numerical bounds. Then
\(p^h\) itself is polynomially bounded. Enumerate monic
degree-\(h\) polynomials over \(\mathbb F_p\). Such a
polynomial is irreducible precisely when
\[
 \gcd(f,T^{p^a}-T)=1
 \quad\text{for all }1\leq a\leq\lfloor h/2\rfloor.
\]
Every reducible polynomial has an irreducible factor of degree at
most \(h/2\), which proves the criterion, including repeated
factors. The powers are computed modulo \(f\) by repeated
Frobenius powers. The degree-one case requires no tests. Existence
of finite fields ensures that the enumeration succeeds. Its
\(p^h\) candidates and all arithmetic have polynomial bit cost.
For an existing field \(k\), the interpolation assertion is a
field-operation statement over the specified explicit extension.
\end{proof}

\subsection{Sparse recovery from one or several rows}

\begin{theorem}[A designated sparse cofactor]
\label{thm:designated-sparse-cofactor}
Under the principal geometric hypotheses, designate a nonzero row
\(f_j\) and supply a valid bound \(R\) on the support of
\(h_j=f_j/g\). Put \(b=\deg f_j-(N+1)\).
The cofactor \(h_j\), up to a nonzero \(\mathbb F_p\)-scalar,
and the coherent Frobenius scalar are computable deterministically
in \(\operatorname{poly}_p(L,N+b,R)\) bit operations. The other
degrees can be arbitrary binary integers. The selected degree and
support promise refer to this same row. The dependence is on
\(b,R\), not their logarithms.
\end{theorem}
The statement uses the original selected degree \(b\) and a support bound
for that same original cofactor. If only a processed cofactor satisfies
the support promise, the output is the processed cofactor, as in
Corollary~\ref{cor:residual-cofactor-recovery};
Counterexample~\ref{ce:postprocessed-original-cofactor-output} shows that
the original degree parameter alone does not allow the original cofactor
as output.

\begin{proof}
Dehomogenization of a homogeneous polynomial of fixed degree \(b\)
is injective on its monomials: the missing exponent is
\(b-\sum_{i=1}^N\alpha_i\). Hence \(H_j=h_j(1,z)\)
has total degree at most \(b\) and support at most \(R\).
Choose one explicit field large enough for both
Lemma~\ref{lem:finite-sparse-interpolation} and the degree
\(D=N+1+b\). Lemma~\ref{lem:cofactor-line-gcd-oracle}
constructs the exact oracle for \(P=H_j/H_j(a)\); the interpolation
lemma recovers its sparse list in the claimed time. This also handles
\(b=0\) by a constant evaluation.

Choose a nonzero coefficient \(\gamma\) of \(P\). If the
corresponding coefficient of \(H_j\) is \(c\), then
\(c\in\mathbb F_p^*\), \(\gamma=c/H_j(a)\), and
\(P/\gamma=H_j/c\) has all its coefficients in the prime field.
Homogenizing to degree \(b\) gives \(v=h_j/c\) explicitly.
Lemma~\ref{lem:cofactor-cartier-extraction} computes \(\alpha\)
from at most \(R t_j^{p-1}\) term choices. The field size,
all interpolation and oracle costs, and the final binary exponent
operations are polynomial in \(L,N+b,R\) for fixed \(p\).
\end{proof}

\begin{corollary}[One common normalization for a sparse tuple]
\label{cor:sparse-cofactor-tuple}
If valid total degree and support bounds \(b,R\) apply to every
cofactor, the full tuple is recoverable, up to a common nonzero
\(\mathbb F_p\)-scalar, in
\(\operatorname{poly}_p(L,N+b,R)\) bit time.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{thm:designated-sparse-cofactor} separately to
every nonzero row, obtaining \(v_i=\lambda_i h_i\), with
\(\lambda_i\in\mathbb F_p^*\). Fix one row \(j\).
The sparse products \(f_jv_i\) and \(f_iv_j\) are nonzero
and proportional. Read their proportionality constant from any
nonzero coefficient and verify it on their collected sparse lists.
Rescale \(v_i\) so that \(f_jv_i=f_iv_j\). The rescaled
tuple then equals \((\lambda_jh_i)_i\). Each product has at
most \(t_jR\) or \(t_iR\) term contributions, so all
comparisons have polynomial cost. Restore zero rows as zero.
\end{proof}

\begin{theorem}[An unspecified sparse cofactor]
\label{thm:unspecified-sparse-cofactor}
Suppose that some nonzero cofactor, whose index is not supplied,
has total degree at most \(b\) and support at most \(R\).
Given these valid bounds and \(0<\varepsilon<1\), a Monte Carlo
algorithm returns the coherent scalar correctly with probability
at least \(1-\varepsilon\). Every run, including an unsuccessful
one, has bit cost
\[
 \operatorname{poly}_p(L,N+b,R,\log(1/\varepsilon)).
\]
All other cofactor degrees may be arbitrary binary integers.
\end{theorem}
The probability estimate below includes the finite random-bit
implementation.

\begin{proof}
Discard zero rows. The eligible rows are those with
\(0\leq b_i=\deg f_i-(N+1)\leq b\); at least one is a
promised row. If \(b=0\), every eligible cofactor is constant
and Theorem~\ref{thm:designated-sparse-cofactor} is deterministic.
Otherwise choose a common explicit field of size \(q\), large
enough for the interpolation and line-gcd procedures, and also with
\(q>4b\). Its size remains polynomial in the displayed parameters.
For every eligible row, construct the exact oracle
\[
 P_i(z)=H_i(z)/H_i(a_i),\qquad F_i(a_i)\ne0.
\]
This polynomial has total degree at most \(b_i\) whether or not
it satisfies the support promise.

Run the bounded interpolation procedure with parameters \(b_i,R\).
Reject failure, the zero candidate, or any candidate \(C_i\) not
satisfying \(C_i(a_i)=1\). The procedure already bounds its
degree and support. Normalize a nonzero coefficient, and require
every resulting coefficient to lie in \(\mathbb F_p\).
These are deterministic tests; every promised row passes them and
returns its exact polynomial. Construct all the surviving candidates
before drawing random points.

Let \(s\) be the number of nonzero input rows and put
\[
 k=\left\lceil\log_2(s/\varepsilon)\right\rceil.
\]
For each candidate compare \(C_i\) with its exact oracle at
\(k\) fresh independent points. To choose one coordinate, take
\(\lceil\log_2 q\rceil\) random bits, reduce the resulting
integer modulo \(q\), and use a fixed bijection from
\(\{0,\ldots,q-1\}\) to the represented field. Every field
element then has probability at most \(2/q\). All coordinates
and all tests use independent bits.

A nonzero polynomial of total degree at most \(b\), evaluated
with independent coordinates whose maximum point probability is
\(\mu\), vanishes with probability at most \(b\mu\).
To prove this, write it as a polynomial of degree \(d\) in the
last variable. The leading coefficient is a nonzero polynomial
of total degree at most \(b-d\). By induction, its vanishing
has probability at most \((b-d)\mu\); outside that event,
there are at most \(d\) roots in the last variable, with total
probability at most \(d\mu\). The one-variable case is the
ordinary root bound. Apply this to \(C_i-P_i\). An incorrect
candidate passes one test with probability at most
\(2b/q<1/2\), hence all tests with probability at most
\(2^{-k}\). A union bound over the at most \(s\) candidates
bounds any false acceptance by \(\varepsilon\).

Return the scalar from the first accepted candidate, after
homogenizing its prime-field normalization to degree \(b_i\)
and applying Lemma~\ref{lem:cofactor-cartier-extraction}.
A promised candidate is exact and always passes, so an accepted
candidate exists. Outside the false-acceptance event it is a true
normalized cofactor, and the scalar is correct. The finite loops,
oracle queries and random-bit count satisfy the asserted bound
on every run; no rejection sampling is used.
\end{proof}

\subsection{Individual degrees force polynomial support}

\begin{lemma}[Sparse division by a linear polynomial]
\label{lem:linear-division-support-bound}
Let \(v=\ell u\) in a polynomial ring in \(N\geq1\)
variables over a field, where \(\ell\ne0\) has degree at
most one. Suppose every individual degree of \(u\) is at
most \(b\). Then
\[
 \#\operatorname{supp}(u)
 \leq (b+1)(N+1)^b\#\operatorname{supp}(v).
\]
\end{lemma}

\begin{proof}
If \(\ell\) is constant, division does not change support.
Otherwise choose a variable \(y\) with nonzero coefficient and
write \(\ell=a y+\ell_0\), with \(a\ne0\) and
\(\ell_0\) independent of \(y\). Put
\(u=\sum_{j=0}^m u_jy^j\), where \(m\leq b\).
Descending coefficient comparison gives
\[
 u_j=a^{-1}v_{j+1}-a^{-1}\ell_0u_{j+1}
 \quad(0\leq j\leq m),\qquad u_{m+1}=0,
\]
where \(v_j\) denotes the coefficient of \(y^j\) in
\(v\). Thus each monomial of a coefficient \(v_{j+1}\)
can contribute only through multiplication by powers
\(\ell_0^r\), \(0\leq r\leq b\), to at most
\(b+1\) of the output coefficients. The affine linear
polynomial \(\ell_0\) has at most \(N\) terms, so
\(\ell_0^r\) has at most \((N+1)^b\) terms for these
values of \(r\), including \(r=0\). Counting contributions
before any cancellation proves the bound.
\end{proof}

\begin{proposition}[A support bound for every bounded-individual-degree cofactor]
\label{prop:individual-cofactor-support-bound}
Under the principal geometric hypotheses, suppose
\(\deg_{x_j}h_i\leq b\) for all \(i,j\). Define
\[
 A=(b+1)(N+1)^b,\qquad
 C=\binom{N+b+1}{b+1}.
\]
For every nonzero input row,
\begin{equation}
 \#\operatorname{supp}(h_i)
 \leq t_i(1+AC)^{b+1}.
 \label{eq:individual-cofactor-support-bound}
\end{equation}
For fixed \(b\), this is polynomial in \(N,t_i\).
\end{proposition}

\begin{proof}
Fix a row and write it as \(f=gh\). Regard these as polynomials
in \(x_0\) over \(k[x_1,\ldots,x_N]\), and put
\[
 d=\deg_{x_0}g\in\{N,N+1\},\qquad
 m=\deg_{x_0}h\leq b,
\]
using \eqref{eq:cofactor-coordinate-degree}. Write
\(g=\sum g_\nu x_0^\nu\),
\(h=\sum u_\nu x_0^\nu\) and
\(f=\sum v_\nu x_0^\nu\). The leading coefficient
\(g_d\) is a nonzero constant or a homogeneous linear
polynomial: its degree in the remaining variables is
\(N+1-d\in\{0,1\}\). This is the special geometric
feature needed for the estimate.

For \(0\leq a\leq m\), coefficient comparison at
\(x_0^{d+m-a}\) gives
\begin{equation}
 g_d u_{m-a}
 =v_{d+m-a}-\sum_{\nu=1}^a g_{d-\nu}u_{m-a+\nu},
 \label{eq:individual-cofactor-recursion}
\end{equation}
with missing coefficients interpreted as zero. Each
\(g_{d-\nu}\) appearing here has total degree
\(N+1-d+\nu\leq b+1\) in \(N\) variables, so its support
has size at most \(C\). Each \(u_j\) has every individual
degree at most \(b\). Put
\[
 s_a=\#\operatorname{supp}(u_{m-a}),\qquad
 S_a=\sum_{j=0}^a s_j,\qquad S_{-1}=0,
 \qquad t=\#\operatorname{supp}(f).
\]
The right side of \eqref{eq:individual-cofactor-recursion}
has support at most \(t+C S_{a-1}\). Applying
Lemma~\ref{lem:linear-division-support-bound} to division by
\(g_d\) yields
\[
 s_a\leq A(t+C S_{a-1}),\qquad
 S_a\leq At+(1+AC)S_{a-1}.
\]
Iteration gives
\[
 S_m\leq\frac{t}{C}\bigl((1+AC)^{m+1}-1\bigr)
 \leq t(1+AC)^{b+1}.
\]
The distinct powers of \(x_0\) have disjoint support, so
\(S_m=\#\operatorname{supp}(h)\). This proves the estimate.
The coefficients of \(g\) in this proof are used only to
establish a bound; the recovery algorithm need not compute them.
\end{proof}

\begin{theorem}[Recovery with bounded individual cofactor degrees]
\label{thm:individual-degree-cofactor-recovery}
Fix \(p\) and \(b\geq0\). Under the principal geometric
hypotheses, assume \(\deg_{x_j}h_i\leq b\) for all \(i,j\).
The full cofactor tuple, up to one common nonzero
\(\mathbb F_p\)-scalar, and the coherent scalar are computable
deterministically in polynomial sparse-bit time. In particular
the weaker bound
\[
 \exp\bigl(O_{p,b}((\log(L+2))^2)\bigr)
\]
holds. No support bound on the unknown cofactors is supplied,
and \(g\) is not expanded. The hypotheses hold in particular
if the displayed rows satisfy
\(\deg_{x_j}f_i\leq N+b\) for every \(i,j\).
\end{theorem}
The polynomial bound follows from the support estimate of
Proposition~\ref{prop:individual-cofactor-support-bound}. The
individual-degree bounds concern the original cofactors; for bounds that
hold only after preprocessing, see
Corollary~\ref{cor:residual-cofactor-recovery} and
Counterexample~\ref{ce:postprocessed-original-cofactor-output}.

\begin{proof}
Every cofactor has total degree at most \(b(N+1)\). By
Proposition~\ref{prop:individual-cofactor-support-bound}, a valid
common support bound is
\[
 R=\max_i t_i(1+AC)^{b+1}.
\]
For fixed \(b\), both this bound and \(b(N+1)\) are
polynomial in \(L\), since \(N+1\leq L\).
Apply Corollary~\ref{cor:sparse-cofactor-tuple} with these
numerical bounds and then
Lemma~\ref{lem:cofactor-cartier-extraction}. All field sizes,
interpolation loops and explicit outputs have polynomial size.
Finally, degrees in \(x_j\) add in the product \(gh_i\),
and \(\deg_{x_j}g\geq N\); hence the displayed input
condition implies \(\deg_{x_j}h_i\leq b\).
\end{proof}

\begin{remark}[The original and processed cofactor lists]
\label{rem:residual-cofactor-output}
Keep \(f_i\) for the original input rows. Write \(\widetilde f_i\)
for the rows obtained by the allowed monomial-content, whole-power
and rank-one digit operations, and put
\[
 \widetilde h_i=\widetilde f_i/g,\qquad
 \widetilde b_i=\deg\widetilde f_i-(N+1).
\]
The two named cofactor lists need not have comparable explicit
support sizes. The operations preserve the saturated hypersurface,
so both lists have the same coherent scalar. The following
corollary specifies the valid recovery guarantees with separate
symbols for the two outputs.

For a coordinate-content division alone, the original cofactors
can also be restored without increasing support. Indeed no
coordinate divides the geometrically integral polynomial \(g\)
of degree greater than one. If \(f_i=m_i f'_i\) with
\(m_i\) a monomial, then \(f'_i=g h'_i\) and
\(h_i=m_i h'_i\). Multiplication by \(m_i\) is a translation
of exponent vectors. Moreover the new row ideal contains the
old one and remains contained in \((g)\); its saturation is
therefore still \((g)\).

For a whole-power operation \(f_i=a_i^{p^r}\), the primeness
of \((g)\) implies \(a_i\in(g)\). Replacing the row by
\(a_i\) again enlarges the row ideal inside \((g)\), so
preserves its saturation. Sparse Frobenius roots over
\(\mathbb F_p\) divide every exponent by \(p^r\) and do
not increase support. More generally, the rank-one digit operation
of Lemma~\ref{c6sparse:constants-digits} replaces a row
\(UV^{p^r}\) by \(UV\). It preserves the same saturation:
\((UV)^{p^r}=U^{p^r-1}(UV^{p^r})\in(g)\) and
radicality give \(UV\in(g)\), while the old row is a multiple
of the new one. That lemma proves homogeneity, nonincrease of
support and polynomial sparse-bit iteration for the full operation.
Thus all the preprocessing operations used in this paper
are included, and the processed list has length polynomial in the
original sparse input length \(L\).
\end{remark}

\begin{corollary}[Recovery guarantees after preprocessing]
\label{cor:residual-cofactor-recovery}
Use the notation of Remark~\ref{rem:residual-cofactor-output}.
The following deterministic statements hold.
\begin{enumerate}[label=(\roman*)]
\item For fixed \(p,B\), if every \(\widetilde b_i\leq B\),
the processed cofactor tuple \((\widetilde h_i)\), up to a common
nonzero prime-field scalar, and the coherent scalar are computable
in polynomial bit time in \(L\).
\item For fixed \(p\), designate a nonzero processed row
\(\widetilde f_j\), and supply a valid support bound \(R\)
for \(\widetilde h_j\). The processed cofactor
\(\widetilde h_j\), up to a nonzero prime-field scalar, and
the coherent scalar are computable in
\(\operatorname{poly}_p(L,N+\widetilde b_j,R)\) bit operations.
The selected row, its degree and the support promise refer to
this same processed cofactor.
\item For fixed \(p,b\), if every individual degree of every
\(\widetilde h_i\) is at most \(b\), the processed tuple,
up to one common nonzero prime-field scalar, and the coherent
scalar are computable in polynomial bit time in \(L\).
\end{enumerate}
If the preprocessing used only monomial-content division, the
corresponding original cofactors can also be restored with the
same bounds. For unrestricted whole-power preprocessing, no
original-output guarantee is asserted by these residual promises.
\end{corollary}
The unprocessed statements remain
Theorems~\ref{thm:bounded-total-cofactor-recovery},
\ref{thm:designated-sparse-cofactor} and
\ref{thm:individual-degree-cofactor-recovery}.

\begin{proof}
The preceding remark proves that the processed list satisfies
the same geometric principal-saturation promise and is obtained
in polynomial sparse-bit time. Apply the respective unprocessed
theorem to that list, using its own degree and support parameters.
The list length is polynomial in \(L\), so all displayed bounds
follow. The scalar is unchanged because \(g\) is unchanged.
Under monomial-content division alone, the retained identity
\(h_i=m_i\widetilde h_i\) restores original outputs by a
translation of binary exponent vectors, with no increase of
support. If \(R\) instead bounds an original selected cofactor
and \(b=\deg f_j-(N+1)\) is its original degree, one can
apply Theorem~\ref{thm:designated-sparse-cofactor} directly to
the original list; that separate original-output statement also
remains valid.
\end{proof}

\begin{counterexample}[Residual bounds do not control original cofactor output]
\label{ce:postprocessed-original-cofactor-output}
\label{cx:whole-power-original-cofactor-size}
The processed outputs of Corollary~\ref{cor:residual-cofactor-recovery}
cannot in general be replaced by the original cofactors.
\begin{enumerate}[label=(\roman*)]
\item A fixed total-degree bound on every processed cofactor
does not give polynomial-time explicit recovery of the original
tuple. A fixed individual-degree bound on every processed
cofactor does not give
\(\exp(O((\log(L+2))^2))\)-time explicit recovery of that tuple.
Both failures occur with fixed \(p=2,N=2\) and constant
processed cofactors.
\item A support bound \(R\) on a designated processed
cofactor does not give
\(\operatorname{poly}_p(L,N+b,R)\)-time explicit recovery
of its named original cofactor, even when
\(b=\deg f_j-(N+1)\) is retained as the original numerical
degree excess. This failure occurs with \(p=2\), \(R=1\),
and original \(b\) polynomially bounded in \(L\).
\end{enumerate}
\end{counterexample}

\begin{proof}
\par\medskip\noindent\textbf{Fixed dimension: the two tuple-output clauses.}
Over \(\mathbb F_2\), let
\[
 g=x_0^3+x_1^3+x_2^3,
 \qquad
 (f_1,f_2,f_3,f_4)=
 (g^{2^r},x_0g,x_1g,x_2g),\qquad r\geq1.
\]
The three partial derivatives of \(g\) are
\(x_0^2,x_1^2,x_2^2\), so its projective plane cubic is
geometrically smooth. A reducible plane cubic over an algebraically
closed field has intersecting positive-degree components and is
singular at an intersection; hence this cubic is geometrically
integral. Since \(g^{2^r-1}\in\mathfrak m\), the row ideal
is \(g\mathfrak m\), whose saturation is \((g)\).

The first input has only three monomials, and its binary exponents
have length \(O(r)\); the remaining rows have fixed size.
Coordinate division sends the last three rows to \(g\), and
whole-power division sends the first row to \(g\). All residual
cofactors are constants. The original first cofactor is nevertheless
\[
 g^{2^r-1}=
 \prod_{\ell=0}^{r-1}
 \bigl(x_0^{3\cdot2^\ell}+x_1^{3\cdot2^\ell}
                         +x_2^{3\cdot2^\ell}\bigr).
\]
Each of the \(r\) factors offers three choices. The resulting
exponent triples are distinct: after dividing each exponent by
three, their binary digits record which coordinate received each
index \(\ell\). Thus the support has exactly \(3^r\)
monomials. Here \(L=O(r)\), while every processed cofactor
has total degree and individual degrees zero. Explicitly
printing even the first original cofactor takes at least
\(3^r\) output symbols. This exceeds every polynomial in
\(L\) and every bound
\(\exp(O((\log(L+2))^2))\). A nonzero scalar normalization
does not change support. This proves both failures in (i),
already at the residual bounds \(B=b=0\).

\par\medskip\noindent\textbf{Varying dimension: retaining the original degree does not suffice.}
The preceding fixed-dimensional family is not by itself a
contradiction to a bound polynomial in the original numerical
degree: its first original excess is exponential in \(r\).
For (ii), instead put
\[
 Q=2^r,\qquad N=Q,\qquad n=Q+1,\qquad
 g=\sum_{j=0}^{Q}x_j^{Q+1},\qquad r\geq1,
\]
and supply the two original rows
\[
 f_1=g^Q,\qquad f_2=g,
\]
with selected index \(j=1\). Their ideal is already \((g)\).
The homogeneous degree of \(g\) is \(Q+1=N+1\), and in
characteristic two its partial derivatives are \(x_j^Q\).
They have no common projective zero, proving geometric smoothness.
Because \(N\geq2\), any factorization into positive-degree
homogeneous factors would give intersecting projective components
and hence a singular point. Thus the hypersurface is geometrically
integral and has positive dimension.

The Frobenius identity gives
\[
 f_1=\sum_{j=0}^{Q}x_j^{(Q+1)Q}.
\]
Each of the two rows has \(Q+1\) terms. The variable
indices and nonzero exponents have \(O(r)\) bits. Even if
one writes a complete exponent vector for every term, the
total input length is \(L=O(rQ^2)\); with sparse coordinate
indices it is smaller. Conversely, the input contains
\(Q+1\) distinct terms, so \(L\geq Q+1\). The original
degree parameter is
\[
 b=\deg f_1-(N+1)=(Q+1)(Q-1)=Q^2-1,
 \qquad N+b=Q^2+Q-1.
\]
In particular \(b\leq L^2\).

Whole-power preprocessing replaces \(f_1\) by \(g\)
and leaves the second row \(g\). The processed selected
cofactor is one, with support bound \(R=1\) and degree
excess \(\widetilde b_1=0\). The named original selected
cofactor is
\[
 h_1=g^{Q-1}
 =\prod_{\ell=0}^{r-1}
   \left(\sum_{j=0}^{Q}x_j^{(Q+1)2^\ell}\right).
\]
There are \((Q+1)^r\) term selections in this product,
and they give distinct exponent vectors. To see this, divide
every resulting exponent by \(Q+1\). Its binary digits
specify exactly which indices \(\ell\) were assigned to
that variable. These digit sets are disjoint and partition
\(\{0,\ldots,r-1\}\), so the exponent vector recovers
the term selection uniquely. Every coefficient is therefore
one, with no cancellation, and
\[
 \#\operatorname{supp}(h_1)=(Q+1)^r\geq2^{r^2}.
\]
For any fixed polynomial bound in \(L,N+b,R\), the
preceding parameter estimates give a bound of the form
\(r^{O(1)}2^{O(r)}\), since \(R=1\). It is eventually
smaller than \(2^{r^2}\). Such a running-time bound cannot
even write the required sparse list. This refutes the
original-output extension while retaining the original
numerical \(b\). It also refutes that extension if one
rebinds \(b\) to the still smaller processed degree.

Both examples concern explicit sparse-list output. They do
not assert that a short factored expression for an original
cofactor is impossible. They also leave intact the original
support-promised theorem, whose \(R\) must bound the
original cofactor itself, and the scalar-only conclusion:
the saturated equation remains \(g\) throughout.
\end{proof}

\subsection{Actual and supplied linear prefixes}

Related earlier methods are those of Saha, Saptharishi and Saxena
\citep[Theorem~6.3, p.~23; Theorem~6.5, p.~26, author version]{C7SahaSaptharishiSaxena2013};
the proofs below use the Raz--Shpilka restriction construction of
Lemma~\ref{c6sat:linear-restriction}
\citep[\S2.2, Claim~3 and Theorem~4]{C6RazShpilka2005}.

For the remaining statements, let
\(S=\mathbb F_p[x_0,\ldots,x_N]\), and let
\(K=(u_1,\ldots,u_m)\) be a sparse homogeneous ideal with
\(K:\mathfrak m^\infty=I_X\). The scheme
\(X\subset\mathbb P^N_{\mathbb F_p}\) is smooth,
geometrically integral, and a global complete intersection of
codimension \(c\), with positive minimal defining degrees
summing to \(N+1\). Its dimension \(n=N-c\) is positive.
These are the geometric saturation hypotheses of
Theorem~\ref{c6sat:bounded-gap}. The parameters \(p,c,E\)
are fixed, with \(c\geq2\), \(E\geq0\).

\begin{corollary}[A linear prefix in the actual ideal]
\label{cor:actual-ideal-linear-prefix}
Suppose
\[
 \dim_{\mathbb F_p}K_1=c-1,
\]
and, after some finite scalar extension, the actual ideal \(K\)
contains a homogeneous regular sequence of length \(c\) and
degree sum at most \(N+1+E\). Then the coherent Frobenius
scalar is computable in deterministic polynomial sparse-bit time.
No regular tuple, projection centre or protected coordinate set
is supplied. The linear forms may involve every coordinate,
and the other input degrees may be arbitrary binary integers.
\end{corollary}
This is the actual-ideal consequence of
Corollary~\ref{c6sat:certified-linear}: its hypotheses concern \(K\)
itself, whereas that corollary permits the corresponding processed ideal.

\begin{proof}
The degree-one part of \(I_X\) has dimension at most \(c-1\).
Indeed a minimal homogeneous complete-intersection generating
sequence has length \(c\). If all its members had degree one,
their degree sum would be \(c\), contrary to
\(N+1>c\). Its degree-one generators span \((I_X)_1\).
Since \(K_1\subseteq(I_X)_1\) already has dimension \(c-1\),
it follows that
\[
 K_1=(I_X)_1.
\]
Let \(K^\circ\) be the correctly protected processed ideal in
Corollary~\ref{c6sat:certified-linear}. The safety assertion for
the true protected set gives
\[
 K\subseteq K^\circ\subseteq I_X,
 \qquad (K^\circ:\mathfrak m^\infty)=I_X.
\]
Consequently \((K^\circ)_1=K_1=(I_X)_1\), of dimension
\(c-1\). The promised regular sequence in \(K\) remains
in \(K^\circ\) after the same scalar extension, and keeps
its degree sum. Every hypothesis of
Corollary~\ref{c6sat:certified-linear} therefore holds for the
true protected set. That corollary constructs and certifies the
necessary data without a protected set, and returns
the original prime-field scalar with the stated bit bound.
The implication uses inclusion of the actual ideal into the
processed ideal; it does not identify their regular-sequence
promises in the reverse direction.
\end{proof}

\begin{theorem}[A given factored linear prefix]
\label{thm:supplied-factored-linear-prefix}
Suppose distinct supplied indices designate original input rows
\(f_1,\ldots,f_c\) forming a homogeneous regular sequence with
\[
 \sum_{i=1}^c d_i=N+1+e,\qquad d_i=\deg f_i,
 \qquad 0\leq e\leq E.
\]
For every \(i<c\), also supply a promised exact factorization
\[
 f_i=a_i\prod_{t=1}^{s_i}L_{it}^{m_{it}},
 \qquad a_i\in\mathbb F_p^*,\qquad m_{it}\geq1,
\]
where each nonzero homogeneous linear form is given by its
coefficient vector over \(\mathbb F_p\), and multiplicities
are given in binary. Repeated factors are allowed. Then the
coherent Frobenius scalar is computable in deterministic
polynomial sparse-bit time, including the given data in the
input length. No centre, colon generator, or linear form
belonging to \(K\) is supplied. No factorization algorithm or
verification of the promised factorization identities is required.
All other input degrees may be arbitrary binary integers.
\end{theorem}
The proof uses the restriction test of
Lemma~\ref{c6sat:linear-restriction}, after
\cite[Section~2.2, Claim~3 and Theorem~4]{C6RazShpilka2005}, and the
determinant line of Lemma~\ref{c6sat:annihilator-trace}, which rests on
Wiebe's determinant theorem in the form of
\cite[Theorem~11 and Corollary~12]{C6CoquandTete2018} and on Katz's
coefficient calculation \cite[pp.~35--36]{C6Katz1972}.

\begin{proof}
Put \(r=c-1\) and \(\delta=d_c\). Choose one listed
linear factor from each of the first \(r\) rows. Let
\(\eta\) run through these choices, retaining duplicates,
and denote the corresponding forms by
\(L_{\eta,1},\ldots,L_{\eta,r}\). The number of choices is
\[
 M=\prod_{i=1}^r s_i
 \leq\prod_{i=1}^r d_i\leq(N+1+E)^r.
\]
For every \(\eta\), the selected forms are independent.
Their ideal contains the regular prefix
\((f_1,\ldots,f_r)\), of height \(r\), and itself has
height at most \(r\). Its height and linear rank are therefore
exactly \(r\). Moreover \(f_c\) is not in this linear ideal:
otherwise the full regular tuple would lie in an ideal of
height \(r<c\). Thus
\[
 W_\eta=\bigcap_{i=1}^r\ker L_{\eta,i},\qquad
 f_c|_{W_\eta}\ne0.
\]
None of the individual factors is asserted to belong to \(K\).

Choose an explicit field \(k/\mathbb F_p\) with
\begin{equation}
 q=|k|>\max\{Mc\delta,E\}.
 \label{eq:factored-prefix-common-field}
\end{equation}
The least suitable power of \(p\) is polynomial in the input
length at fixed \(p,c,E\), and can be constructed by the
irreducible-polynomial search described in
Lemma~\ref{lem:finite-sparse-interpolation}. This field has
enough elements for both the centre searches and the final
\((e+1)\)-node residual interpolation grid. No congruence
condition on \([k:\mathbb F_p]\) will be needed.

\par\medskip\noindent\textbf{A separate good centre for each component.}
Lemma~\ref{c6sat:linear-restriction}, applied to the fixed
\(r\) independent linear forms and the explicit sparse
polynomial \(f_c\) of degree \(\delta\), finds
\(w_\eta\in W_\eta(k)\) with \(f_c(w_\eta)\ne0\).
Its constructive assertion applies because \(q>\delta\).
To recall why its cost is numerical only in \(\delta\),
row reduction expresses \(r\) pivot coordinates as linear
forms in free coordinates. Each restricted input term becomes
a coordinate monomial times at most \(r\) linear powers.
The ordered coefficient-matrix representation has width at most
\(t_c(\delta+1)^r\); coefficient-row spaces determine
nonzeroness by Gaussian elimination. Successive specialization
among \(\delta+1\) values preserves a nonzero restriction.
This is the complete characteristic-independent procedure proved
in that lemma, and no unrestricted-degree row enters it.

Choose vectors \(v_{\eta,1},\ldots,v_{\eta,r}\) such that
\(L_{\eta,i}(v_{\eta,j})=\delta_{ij}\), and put
\[
 U_\eta=[v_{\eta,1}\ \cdots\ v_{\eta,r}\ w_\eta].
\]
These columns are independent. In the corresponding \(c\)
variables the selected linear forms become the first \(r\)
coordinate functions, and the final polynomial restricts on
their common zero to a nonzero multiple of the last coordinate
to power \(\delta\).

\par\medskip\noindent\textbf{Homogeneous certificates and a common centre.}
For a variable \((N+1)\times c\) matrix \(U\), let
\(A_\eta(U)\) be the \(r\times c\) matrix obtained by
applying the selected linear forms to its columns. Let
\(\kappa_\eta(U)\) be its alternating maximal-minor vector.
Laplace expansion gives
\(A_\eta(U)\kappa_\eta(U)=0\). Define
\[
 B_\eta(U)=f_c\bigl(U\kappa_\eta(U)\bigr).
\]
Every entry of \(\kappa_\eta\) is homogeneous of degree
\(r\) in the entries of \(U\), so \(B_\eta\) is
homogeneous of degree \(c\delta\). At \(U_\eta\),
the matrix \(A_\eta\) is \([I_r\ 0]\); consequently
\(B_\eta(U_\eta)\) is a nonzero scalar multiple of
\(f_c(w_\eta)\). The certificate is a nonzero polynomial.
It is evaluated by small determinants and the original sparse
\(f_c\); its dense expansion is never formed.

Order the choices as \(1,\ldots,M\). Start with \(U=U_1\).
Suppose \(B_i(U)\ne0\) for \(i<j\), and consider
\(U(t)=U+tU_j\). For every \(i<j\), the polynomial
\(B_i(U(t))\) has a nonzero constant term. The new
polynomial \(B_j(U(t))\) has nonzero leading coefficient
\(B_j(U_j)\), by homogeneity. Their product is therefore
a nonzero univariate polynomial of degree at most
\(jc\delta\). Testing \(jc\delta+1\) distinct field
elements finds a value for which all \(j\) certificates
are nonzero. This is possible by
\eqref{eq:factored-prefix-common-field}. Induction constructs
one matrix \(U\) with every \(B_\eta(U)\ne0\), in a
polynomial number of evaluations and field operations.

For each \(\eta\), nonvanishing implies
\(\kappa_\eta(U)\ne0\), hence
\(\operatorname{rank}A_\eta(U)=r\). It also implies
\(\operatorname{rank}U=c\). Indeed, if the latter rank
were \(r\), its kernel and that of \(A_\eta(U)\) would
both be the same one-dimensional subspace; then
\(U\kappa_\eta(U)=0\), a contradiction. Rank below
\(r\) is already excluded. Thus the restrictions of
\(L_{\eta,1},\ldots,L_{\eta,r},f_c\) to the column
space of \(U\) have no nonzero common zero even over the
algebraic closure: a vector killed by the first \(r\)
forms is a scalar multiple of \(\kappa_\eta(U)\),
on which the last form is nonzero unless that scalar is zero.

At a common geometric zero of the original first \(r\)
restricted equations, one listed factor from each product
vanishes. It gives one of these choices \(\eta\).
The last paragraph therefore shows that
\(f_1(Uz),\ldots,f_c(Uz)\) have no nonzero common zero.
This is a good centre for the original tuple. Repeated factors
and their multiplicities have been ignored only in this
set-theoretic centre argument; all subsequent algebras use the
original equations and multiplicities.

\par\medskip\noindent\textbf{The residual line and the prime-field scalar.}
Put \(J=(f_1,\ldots,f_c)\). Complete \(U\) to an
invertible coordinate matrix \([U\ V]\), with
\(x=Uz+Vt\), where \(t\) has \(n+1\) coordinates.
Lemma~\ref{c6sat:fibres} makes \(S_k/J\) a graded free
\(k[t]\)-module of rank
\[
 \Delta=\prod_{i=1}^c d_i\leq(N+1+E)^c,
\]
with a computable basis and multiplication matrices. The same
statement holds on each affine fibre, including nonreduced
fibres. Choose \(e+1\) distinct field elements
\(\theta_0,\ldots,\theta_e\), and use the points
\[
 t=(1,\theta_{\nu_1},\ldots,\theta_{\nu_n}),
 \qquad \nu_i\geq0,\quad \sum_i\nu_i\leq e.
\]
There are \(\binom{n+e}{e}\) such points. The numerical
bound in \eqref{eq:factored-prefix-common-field} guarantees
that the nodes exist.

Lemma~\ref{c6sat:residual-grid} says that the intersection
of the linear kernels expressing annihilation of all the
original rows in these finite fibre algebras is exactly
\[
 (J:K)_e\subseteq S_e.
\]
Its proof uses the degree-\(e\) Newton interpolation grid
in the free residual module; it is valid with nilpotents in
the fibres. There are \(\binom{N+e}{e}\) coefficient
unknowns. Every other original row acts in a fibre only by
binary powers of its coordinate multiplication matrices, so
its possibly enormous numerical degree is not used as a
dimension bound. The determinant-colon identity gives
\[
 J:K=J:I_X,\qquad ((J:K)/J)_e\text{ is a line}.
\]

All of \(J,K\) are defined over \(\mathbb F_p\).
Choose over \(\mathbb F_p\) a linear complement of
\(J_e\) in \(S_e\). Project a nonzero recovered class
to that complement and normalize one nonzero coordinate
to one. The line is defined over the prime field, so its
Frobenius transform is the same line. Uniqueness of this
normalization forces every coordinate of the representative
\(q_0\) to be fixed by Frobenius and thus to belong to
\(\mathbb F_p\). In equivalent computational terms,
one may expand the extension-field kernel equations in a
prime-field basis, solve with unknown coefficients in
\(\mathbb F_p\), and select a vector outside \(J_e\).

Finally the Cartier formula of
Lemma~\ref{c6sat:annihilator-trace} gives
\[
 \mathcal T\left(q_0\prod_{i=1}^c f_i^{p-1}\right)
 \equiv\alpha q_0\pmod{J_e}.
\]
The operator is the prime-field Cartier operator, and
\(q_0\) represents the canonical determinant line;
therefore \(\alpha\) is the original coherent
Frobenius scalar. No norm or extension-degree ambiguity
remains. Compute the displayed operator by enumerating
terms of the degree-\(e\) representative and fixed
\((p-1)\)-tuples from the \(c\) supplied sparse rows,
then reducing modulo \(J_e\) by linear algebra.

All steps have polynomial sparse-bit cost. The number
\(M\) of components, the numerical degrees
\(\delta\leq N-c+2+E\), the certificate search,
the field size, the fibre dimensions, the grid and the
degree-\(e\) coefficient space are polynomial for fixed
\(p,c,E\). Every coordinate occurs in the original sparse
list: if one were absent, its coordinate vertex would belong
to \(X\), and only the degree-one rows could have nonzero
linear parts there. Their rank is at most \(c-1\), because
the minimal complete-intersection degrees sum to \(N+1>c\).
The tangent dimension would then be at least \(N-c+1\),
contradicting smoothness. Thus \(N+1\) is bounded by the
total input length even with sparse coordinate indexing. Unrestricted
binary degrees enter only through modular powering in
the finite algebras. This proves the assertion.
\end{proof}

\section{Recovery from a bounded cofactor or complete-intersection excess}
\label{sec:bounded-excess-saturation-recovery}

We retain the sparse input convention used for saturation recovery:
coefficients, occurring coordinate labels, and exponent vectors are
explicit, with binary exponents.  The prime is fixed.  The integer
\(L\) denotes the complete written input length, including any
supplied sparse tuple and factorization data.  Write
\[
 D=N+1,\qquad S=\mathbb F_p[x_0,\ldots,x_N],\qquad
 \mathfrak m=(x_0,\ldots,x_N),\qquad
 K^{\mathrm{sat}}=K:\mathfrak m^\infty.
\]
The space \(K_1\) is the degree-one component of the actual input
ideal.  For homogeneous input it is the span of the displayed
degree-one rows.  Zero rows may be discarded.

The following construction will give the maximum-degree case without
a search for a projection center.  Its finite field is represented by
a tower of explicit degree-\(p\) equations.  Arithmetic costs depend
on the degree of that representation, not on the number of field
elements.

\begin{lemma}[An explicit regular tuple of equal degree]
\label{lem:equal-degree-regular-tuple}
Fix a prime \(p\) and an integer \(c\ge1\).  Let
\(K=(u_1,\ldots,u_m)\subset\mathbb F_p[x_0,\ldots,x_{D-1}]\)
be a proper homogeneous ideal of height \(c<D\), with all listed
rows nonzero and of positive degree.  Put
\[
 \delta=\max_j\deg u_j,\qquad
 T=\sum_j\#\operatorname{supp}(u_j),\qquad M=Dm.
\]
There is a deterministic algorithm, polynomial in the sparse input
length and the numerical parameters \(D,\delta\), that constructs
an explicit finite field \(k/\mathbb F_p\) and a regular sequence
\(f_1,\ldots,f_c\in Kk[x]\), all of degree \(\delta\).
The field degree \(a=[k:\mathbb F_p]\) is a power of \(p\), and
\begin{equation}
 a\le p^c(M-1)^c\delta^{c(c-1)/2},\qquad
 \#\operatorname{supp}(f_i)\le DT.
 \label{eq:equal-degree-extension-bound}
\end{equation}
Polynomial-size expressions of the \(f_i\) in the original rows
are also produced.  Regularity is guaranteed by the construction.
\end{lemma}

The complete-intersection facts used in the proof are the Cohen--Macaulay
property and the absence of embedded associated primes; see the Stacks
Project, Tags~00SB and~0BUS \cite{Stacks}. The finite-field equations are
the classical Artin--Schreier equations, recorded in Tag~09I7.

\begin{proof}
Form the degree-\(\delta\) list
\begin{equation}
 B_{j,\ell}=x_\ell^{\delta-\deg u_j}u_j,
 \qquad 1\le j\le m,\quad 0\le\ell<D,
 \label{eq:equal-degree-saturation-list}
\end{equation}
and enumerate it as \(B_0,\ldots,B_{M-1}\), retaining duplicates
if desired.  Its total support is at most \(DT\).  Put
\(\mathfrak B=(B_h)\).  If \(d=\delta-\deg u_j>0\), every
monomial of degree \(D(d-1)+1\) is divisible by some
\(x_\ell^d\).  Hence
\[
 \mathfrak m^{D(d-1)+1}u_j\subseteq\mathfrak B.
\]
If \(d=0\), the row \(u_j\) itself occurs.  It follows that
\(\mathfrak B^{\mathrm{sat}}=K^{\mathrm{sat}}\), and
\(\operatorname{ht}\mathfrak B=c\): saturation can affect only
support at \(\mathfrak m\), whose height \(D\) is larger than
\(c\).

Suppose that a current explicit finite field \(F\) and a regular
prefix \(f_1,\ldots,f_{r-1}\) of degree \(\delta\) have been
constructed, where \(1\le r\le c\).  Over an algebraic closure
of \(F\), the quotient by the prefix is a homogeneous complete
intersection.  It is Cohen--Macaulay and has no embedded associated
primes.  Its Hilbert series is
\[
 \frac{(1-z^\delta)^{r-1}}{(1-z)^D},
\]
so its degree is \(\delta^{r-1}\).  A prime filtration, or
equivalently the usual decomposition of the leading Hilbert
coefficient, expresses this degree as a sum of positive
multiplicities times the degrees of its geometric components.
Thus it has at most \(\delta^{r-1}\) geometric associated primes,
each of height \(r-1\).  For \(r=1\), the empty prefix gives
the zero ideal, with one component and degree one.

Consider
\[
 G(Z)=\sum_{h=0}^{M-1}Z^hB_h.
\]
Modulo any one of these associated primes, \(G(Z)\) is a nonzero
polynomial of degree at most \(M-1\).  Otherwise that prime would
contain every \(B_h\), contradicting
\(\operatorname{ht}\mathfrak B=c>r-1\).  Passing to its
fraction field shows that at most \(M-1\) constants can make this
polynomial zero.  Since zero divisors are the union of associated
primes, the exceptional set
\[
 \mathcal E_r={t:\ G(t)\text{ is a zero divisor modulo the prefix}}
\]
has size at most
\begin{equation}
 |\mathcal E_r|\le (M-1)\delta^{r-1}=:A_r.
 \label{eq:equal-degree-bad-parameters}
\end{equation}
All constants here belong to the algebraic closure of \(F\).

The prefix ideal is defined over \(F\), and every \(B_h\) is
defined over \(\mathbb F_p\).  Therefore \(\mathcal E_r\) is
stable under Frobenius over \(F\).  A constant of degree \(b\)
over \(F\) has an orbit of exactly \(b\) elements.  Consequently
every constant of degree greater than \(A_r\) avoids
\(\mathcal E_r\).  This criterion uses the degree of the selected
element itself; choosing an arbitrary element of a large field
would not suffice.

Here is an explicit construction of the required element.  In a
finite field \(F'\) of absolute degree \(b\), the map
\[
 \operatorname{Tr}_{F'/\mathbb F_p}(x)
 =x+x^p+\cdots+x^{p^{b-1}}
\]
is a nonzero \(\mathbb F_p\)-linear map.  Its defining
polynomial is nonzero and has degree smaller than \(|F'|\).
Evaluate the trace on an explicit prime-field basis.  A basis
element of nonzero trace exists; rescaling it gives an
\(\alpha\) of trace one.  The equation
\[
 Z^p-Z=\alpha
\]
defines an extension of degree exactly \(p\).  Indeed, if \(z\)
is a root, iteration gives \(z^{|F'|}=z+1\).  Its orbit under
Frobenius over \(F'\) has exactly \(p\) elements, proving
irreducibility of the displayed polynomial.

Choose the least power \(p^{h_r}>A_r\), and apply this construction
\(h_r\) times starting from \(F\).  Let \(t_r\) be the
generator of the last extension.  Its degree over the starting
field is exactly \(p^{h_r}\).  To see the full-degree assertion,
the total extension is a finite-field extension of degree
\(p^{h_r}\), and every proper intermediate field lies in its
unique subfield of degree \(p^{h_r-1}\).  That subfield is the
field before the last step.  Since \(t_r\) does not belong to it,
\(t_r\) generates the entire extension over \(F\).
Set \(f_r=G(t_r)\).  By \eqref{eq:equal-degree-bad-parameters},
this is a nonzerodivisor modulo the prefix.  Its positive degree
keeps the extended ideal proper.  Later field extensions preserve
regularity by faithful flatness.

The list has \(M\ge2\), and \(A_r\ge1\).  Minimality of
\(h_r\) gives \(p^{h_r}\le pA_r\).  Hence the final absolute
field degree satisfies
\[
 a=\prod_{r=1}^c p^{h_r}
 \le p^c(M-1)^c\delta^{c(c-1)/2}.
\]
It is a power of \(p\).  Every \(f_r\) is a linear combination
of the same list, so its support is at most \(DT\).  The explicit
expression
\[
 f_r=\sum_{j=1}^m
       \left(\sum_{\ell=0}^{D-1}
        t_r^{h(j,\ell)}x_\ell^{\delta-\deg u_j}\right)u_j
\]
uses at most \(D\) multiplier terms for each original row,
where \(h(j,\ell)\) is the enumeration index of
\(B_{j,\ell}\).

The tower has an explicit prime-field basis of size \(a\).
Multiplication by repeated reduction through its degree-\(p\)
equations, inversion by linear algebra for multiplication by a
nonzero element, and trace evaluation on the basis all have
polynomial bit cost in \(a\).  There are \(\log_p a\) tower
steps.  The powers \(1,t_r,\ldots,t_r^{M-1}\) are accumulated
successively.  For fixed \(p,c\), the bound on \(a\), the term
counts, and every exponent bit length are polynomial in the
parameters asserted in the lemma.  No associated-prime calculation,
field-element enumeration, or regularity recognition is performed.
\end{proof}

\begin{theorem}[Recovery with a bounded cofactor or bounded excess]
\label{thm:bounded-excess-saturation-recovery}
Fix a prime \(p\) and nonnegative integers \(B,E\).  Let
\(K\subset S\) be given by a homogeneous sparse list.
\begin{enumerate}
\item Suppose that \(K^{\mathrm{sat}}=(g)\), where \(g\)
defines a smooth geometrically integral hypersurface of degree
\(D=N+1\) and positive dimension.  If some nonzero input row has
degree at most \(D+B\), its cofactor by \(g\), up to a nonzero
prime-field unit, and the coherent Frobenius scalar are computable
deterministically in polynomial sparse-bit time.  Other row degrees
may be arbitrary binary integers.

More generally, designate a nonzero row \(f_j\), put
\(b=\deg f_j-D\), and supply a valid support bound \(R\) for
the cofactor of that same row.  The cofactor and the scalar are
computable in \(\operatorname{poly}_p(L,N+b,R)\) bit operations.
In particular this is polynomial sparse-bit time when the
numerical parameters \(b,R\) are polynomially bounded in \(L\).
\item Fix \(c\ge2\).  Suppose that
\(K^{\mathrm{sat}}=I_X\), where
\(X\subset\mathbb P^N_{\mathbb F_p}\) is a smooth geometrically
integral anticanonical global complete intersection of codimension
\(c\), with \(N-c\ge1\).  If the actual ideal \(K\), after a
finite scalar extension, contains a homogeneous regular sequence
of length \(c\) and degree sum at most \(D+E\), then its coherent
Frobenius scalar has a Las Vegas algorithm of expected polynomial
sparse-bit cost.  The tuple, its degree profile, and its extension
field need not be supplied.  Other input degrees are unrestricted.
\item In the second setting the algorithm is deterministic if
\(\dim_{\mathbb F_p}K_1=c-1\), or if the maximum degree
\(\delta\) of a nonzero input row satisfies
\[
 0\le c\delta-D\le E.
\]
It is also deterministic for a designated explicitly sparse
regular tuple of degree sum at most \(D+E\), with supplied exact
factorizations of its first \(c-1\) forms as products of nonzero
prime-field linear forms.  The factorization coefficients and
binary multiplicities form part of the input.  Repeated factors
are permitted, and the factorization identities are promises.
\end{enumerate}
The bounded-excess promise in the second assertion may instead
hold for the prescribed certified processed ideal
\(K^\circ=\mathcal P_{H_X}(K)\), with
\(H_X=\{j:x_j\in I_X\}\), as in
Theorem~\ref{c6sat:certified-preprocessing}.  The protected set is
not supplied.  The certified reductions preserve saturation and
have polynomial sparse-bit cost.  When
\(\dim(K^\circ)_1=c-1\), the corresponding processed guarantee
is deterministic by Corollary~\ref{c6sat:certified-linear}.
\end{theorem}

The theorem collects algorithms of Sections~\ref{sec:saturation}
and~\ref{sec:explicit-cofactors-linear-prefixes}, used through the
references in the proof. The determinant annihilator identity is Wiebe's
theorem in the form proved by Coquand and T\^ete
\cite[Theorem~11]{C6CoquandTete2018}; its graded Cartier formulation is
Lemma~\ref{c6sat:annihilator-trace}. The protected-coordinate and
final-certificate conditions of
Theorem~\ref{c6sat:certified-preprocessing} give the precise meaning of
the preprocessing clause.

\begin{proof}
Under either geometric promise, \(D\) is bounded by the complete
sparse input length even if coordinate labels are binary.  If a
coordinate were absent from all rows, multiplication by that
coordinate would be injective modulo \(K\), so \(K\) would
already be saturated.  The corresponding coordinate point would
belong to \(X\).  At that point all nonlinear equations have
zero differential, so smoothness would require \(c\) independent
linear equations.  A codimension-\(c\) complete-intersection
ideal with that many independent linear forms is a linear-space
ideal.  Its generator degrees sum to \(c\), contradicting the
anticanonical sum \(D\) and \(D-1-c\ge1\).  The hypersurface
case is the same cone argument with \(c=1\).  Thus every ambient
coordinate occurs in the input.

\par\medskip\noindent\textbf{The principal case.}
Theorem~\ref{c6sat:small-cofactor} applies to any nonzero input
row of degree at most \(D+B\).  Such a row is found by reading
the sparse degrees; the hypothesis need not supply its index.
For the designated sparse cofactor, apply
Theorem~\ref{thm:designated-sparse-cofactor}, with the selected
degree and support bound referring to that same row.  The oracle
in Lemma~\ref{lem:cofactor-line-gcd-oracle} evaluates the other
rows by binary powering modulo a small univariate polynomial;
their numerical degrees therefore remain unrestricted.  The
recovered cofactor is normalized over \(\mathbb F_p\), and its
unit ambiguity disappears in the \((p-1)\)-st-power coefficient
formula for the coherent scalar.  These results prove every
assertion in the first part, with the displayed numerical-parameter
dependence.

\par\medskip\noindent\textbf{Unknown bounded-excess tuples.}
Theorem~\ref{c6sat:bounded-excess} has exactly the actual-ideal
promise in the second assertion.  For each \(a\ge1\), it returns
the correct scalar or a failure symbol in polynomial bit time in
\(L,a\), and the failure probability is at most \(2^{-a}\).
No returned scalar is incorrect on the promise.  Run it with
\(a=1\), using fresh randomness after each failure.  The
probability of needing more than \(r\) runs is at most
\(2^{-r}\), so the expected number of runs is at most two.
This gives the Las Vegas algorithm.  The theorem's profile and
finite-algebra construction already account for the absent tuple,
degree profile and extension field.

\par\medskip\noindent\textbf{A maximum input degree.}
Assume \(e=c\delta-D\in[0,E]\).  The saturation promise gives
\(\operatorname{ht}K=c\).  Apply
Lemma~\ref{lem:equal-degree-regular-tuple} to construct a regular
degree-\(\delta\) tuple over \(k=\mathbb F_{p^a}\), with
\(a\) a power of \(p\).  Since
\(\delta\le(D+E)/c\), the lemma has polynomial bit cost in
\(L\).  Let \(S_k=k[x_0,\ldots,x_N]\), \(K_k=KS_k\),
and \(J=(f_1,\ldots,f_c)\subset K_k\).

Compute the degree-\(e\) colon space directly.  For an unknown
\(q\in(S_k)_e\), the condition \(q u_j\in J\) is equivalent
to the existence of homogeneous multipliers satisfying
\begin{equation}
 q u_j=\sum_{i=1}^c b_{ij}f_i,
 \qquad
 b_{ij}\in(S_k)_{e+\deg u_j-\delta}.
 \label{eq:maximum-degree-colon-system}
\end{equation}
We set a negative-degree coefficient space equal to zero.  Every
multiplier degree is at most \(e\le E\).  Taking all monomials
of these degrees as coefficient unknowns gives at most
\[
 (1+cm)\binom{D+E}{E}
\]
unknowns, where \(m\) is the number of original nonzero rows.
Construct the equations only from monomials occurring in these
bounded-degree monomials times the explicitly sparse rows and
tuple forms.  The coefficient matrix therefore has polynomial
size, without a dense expansion in degree \(\delta+e\).
Its solution space projected to the \(q\)-coordinates is exactly
\((J:K_k)_e\).

Compute \(J_e\) in the same way, using multipliers of degree
\(e-\delta\), or use zero if that degree is negative.
Lemma~\ref{c6sat:annihilator-trace} gives
\[
 \dim_k\bigl((J:K_k)_e/J_e\bigr)=1.
\]
Choose \(q\in(J:K_k)_e\setminus J_e\).  In particular,
\(J:q=I_{X_k}\); neither the minimal generators of \(I_X\)
nor a coefficient matrix expressing the tuple in those generators
has been computed.

For a monomial over the perfect field \(k\), define
\[
 \mathcal T(vx^\nu)=
 \begin{cases}
 v^{1/p}x^{(\nu-(p-1)\mathbf1)/p},
     &\nu_i\equiv p-1\pmod p\text{ for every }i,\\
 0,&\text{otherwise}.
 \end{cases}
\]
The cited lemma identifies the Cartier operator on the dual top
coherent cohomology of \(Y=\operatorname{Proj}(S_k/J)\) with
\begin{equation}
 \mathcal C_Y(q)=
 \mathcal T\left(q\prod_{i=1}^c f_i^{p-1}\right)
 \pmod {J_e}.
 \label{eq:maximum-degree-cartier-line}
\end{equation}
This has at most
\[
 \binom{D+e-1}{e}(DT)^{c(p-1)}
\]
ordered term choices, using the lemma's support bound.  The number
of factors \(c(p-1)\) is fixed.  Before \(\mathcal T\) the
total degree is \(D(p-1)+pe\), so every surviving monomial has
degree \(e\).  Coefficient inverse Frobenius is computable as
\(v^{1/p}=v^{p^{a-1}}\).  All these operations have polynomial
bit cost in \(L\) and the polynomial field degree \(a\).

The determinant line is invariant.  Solve by linear algebra for
the unique \(\kappa\in k\) such that
\(\mathcal C_Y(q)=\kappa q\pmod {J_e}\).  The line is the
image of
\[
 H^{N-c}(X_k,\mathcal O_{X_k})^\vee
 \longrightarrow H^{N-c}(Y,\mathcal O_Y)^\vee,
\]
the dual of restriction.  Its identification with the determinant
line is the top exterior part of the Koszul comparison in
Lemma~\ref{c6sat:annihilator-trace}.  Naturality of Frobenius
therefore compares this semilinear eigenvalue with the scalar
\(\lambda\in\mathbb F_p\) of \(X\).  Iterating the
\(p^{-1}\)-linear map \(a\) times gives
\begin{equation}
 \operatorname{Norm}_{k/\mathbb F_p}(\kappa)
 =\kappa\kappa^{1/p}\cdots\kappa^{1/p^{a-1}}
 =\lambda^a.
 \label{eq:maximum-degree-norm-descent}
\end{equation}
Our field degree \(a\) is a power of \(p\), so
\(\lambda^a=\lambda\).  Compute the norm to obtain the desired
prime-field scalar, including zero and characteristic two.
This proves the maximum-degree alternative completely.

\par\medskip\noindent\textbf{The linear-prefix alternatives.}
Gaussian elimination on the degree-one input rows computes
\(K_1\).  If its dimension is \(c-1\), apply
Corollary~\ref{cor:actual-ideal-linear-prefix}.  Its hypotheses
use the actual ideal and retain unrestricted other-row degrees.
For the factored tuple, apply
Theorem~\ref{thm:supplied-factored-linear-prefix}.  If an explicitly
sparse tuple is supplied separately and is promised to lie in
\(K\), append its rows; this leaves \(K\) unchanged and charges
their written sizes to \(L\).  The exact factorizations
then meet that theorem's input convention.  No expansion from an
unstated factor-only encoding is used.

\par\medskip\noindent\textbf{Certified preprocessing.}
Use the prescribed operator and certificates of
Theorem~\ref{c6sat:certified-preprocessing}.  On the correct
protected-coordinate branch they give
\[
 K\subseteq K^\circ\subseteq I_X,
 \qquad (K^\circ)^{\mathrm{sat}}=I_X.
\]
The degree, support and bit bounds of that theorem permit recovery
from the bounded-excess promise on \(K^\circ\).  Its output is
again correct or failure, so repetition gives the expected
polynomial bound already proved.  Corollary~\ref{c6sat:certified-linear}
supplies the stated deterministic processed-linear case.
Equality of saturation preserves the projective scheme and hence
its coherent scalar.  This proves the final assertion with its
full certification conditions.
\end{proof}

\begin{remark}[The input and preprocessing scopes]
\label{rem:bounded-excess-preprocessing-scope}
The linear-space hypothesis concerns \(K_1\), not
\((K^{\mathrm{sat}})_1\).  The designated tuple is explicitly
sparse and its factorizations are part of the promised
input.  The processed theorem uses \(\mathcal P_{H_X}\), its
rejection rules, and its final certificates from the original
equations.  For a row \(f=mh\), division by a coordinate
monomial \(m\) is valid when \(m\notin I_X\): primality then
gives \(h\in I_X\), and the old row remains a multiple of the
new one.  This is the reason for protecting coordinates belonging
to \(I_X\).  For a digit step \(UV^P\mapsto UV\), radicality
gives \((UV)^P=U^{P-1}(UV^P)\in I_X\), hence \(UV\in I_X\).
The recognized prime-field relation steps have their own stated
conditions.  These are the concrete saturation-preserving
operations invoked by the theorem.  Its postprocessing assertion
concerns the scalar and the bounded-excess promise; cofactor output
promises refer to the same original or processed row to which the
degree and support bounds are attached.
\end{remark}

\section*{Authorship and license}
GPT-6 Astra (OpenAI), ChatGPT Pro mode, found the results of this paper
and their proofs and wrote the text, as part of a longer work. Claude
Opus~5.5 (Anthropic) at effort max made this paper from that text: it
chose and ordered the sections, replaced references to unpublished records
by citations of published work, cited \cite{Hex261200470} for the smooth
stabilization and the coefficient forms of every finite height instead of
proving them again, added the comparison with earlier work, and wrote the
title, the abstract, the introduction and this section. It read every
statement and proof. This work grew out of the study, in the language of
the semiring of \cite{Hex261100993}, of how the number of satisfying
assignments of a Boolean formula is read off from common zeros of
polynomial tests over finite fields, where cancellation modulo the
characteristic is the central difficulty; no statement of that paper is
used here. No human has checked this paper, and none of it is formalized.
A program that checks, by exact computation, the examples and finite
identities used in Section~\ref{sec:explicit-cofactors-linear-prefixes} is
deposited in the workbench \url{https://github.com/KokunoYumeto/algebraic-cycles-and-motives-workbench}.
The text and the program are dedicated to the public domain under
CC0~1.0.

\end{document}